\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,placeins}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks

\hypersetup{
  pdftitle={Collisional Losses Cap Stellarator Bootstrap Current at Zero Radial Electric Field; Only Quasisymmetry Reaches the Cap},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Exact laws for confinement and bootstrap current in stellarators]{Collisional Losses Cap Stellarator Bootstrap Current at Zero Radial Electric Field; Only~Quasisymmetry Reaches~the~Cap}
\author{Dave Goel}

\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PS}{\mathrm{PS}}
\newcommand{\QS}{\mathrm{QS}}
\newcommand{\BS}{\mathrm{BS}}
\newcommand{\nc}{\mathrm{nc}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\dif}{\mathrm{d}}
\DeclareMathOperator{\arctanh}{arctanh}
\DeclareMathOperator{\ran}{Ran}
\DeclareMathOperator{\spn}{span}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25737281}{December 29, 2026, 03:50 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HDLDG.RMTCS}{mathpreprints.org/HDLDG.RMTCS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Particle collisions in a toroidal fusion plasma cause radial losses, and they also drive a current along the magnetic field, the bootstrap current. Without a radial electric field, the usual entropy argument does not connect the two, because their coupling cancels from the entropy production. We prove five exact laws for the local linearized drift-kinetic equation on a smooth toroidal flux surface with irrational rotational transform (Diophantine in laws 1 to 3). The inequalities need no expansion in aspect ratio, ripple, or distance from symmetry. Laws 1 to 4 assume that the radial electric field is zero. (1)~For pitch-angle scattering at one particle speed, $(D_{11}-D_{11}^{(1/\nu)}-D_{11}^{\mathrm{PS}})(D_{33}^{\mathrm{Sp}}-D_{33})\ge D_{31}^2$ at every collisionality $\nu$. Here $D_{11}$ measures radial transport, $D_{11}^{(1/\nu)}$ and $D_{11}^{\mathrm{PS}}$ are its ripple and Pfirsch--Schl\"uter parts, $D_{31}$ measures the bootstrap current, and $D_{33}^{\mathrm{Sp}}-D_{33}$ is the loss of parallel conductivity. If the field strength is not constant on the surface, equality at a single $\nu$ holds if and only if the surface is quasisymmetric, and then it holds at every $\nu$. (2)~A matrix form of this inequality holds for several particle species with the linearized Landau collision operator, at common temperature and under explicit solvability hypotheses. (3)~The effective helical ripple is bounded above by a weighted mean square of the deviation from quasisymmetry, and the constant is asymptotically sharp for smooth scalar Boozer data. (4)~If the field strength is not constant, the ratio $D_{33}/D_{33}^{\mathrm{Sp}}$ increases strictly with $\nu$ from the circulating fraction to one, between explicit bounds. (5)~For any radial electric field, in the model with incompressible drift and under regularity assumptions on the solutions, a similar inequality separates the parts of $D_{31}$ that are even and odd in the electric field. Numerical solutions agree with laws 1, 3, and 4 on ten flux surfaces, among them surfaces of W7-X, HSX, and NCSX, with law 5 on six of them, and with a weaker form of law 2, without the ripple term, on five.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HDLDG.RMTCS}{mathpreprints.org/HDLDG.RMTCS} and \href{https://github.com/david44hello/paper_stellarator_bootstrap_confinement_laws/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 03:50 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25737281}{doi:10.5281/zenodo.25737281} (latest \href{https://doi.org/10.5281/zenodo.25737280}{25737280}) \textperiodcentered{} \href{https://github.com/david44hello/paper_stellarator_bootstrap_confinement_laws/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_stellarator_bootstrap_confinement_laws/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

\suppressfloats[t]
\begin{table}[t]
\centering
\caption{What was known, and what this paper proves. The exact hypotheses stand in the theorems.}
\label{tab:known_new}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.41\textwidth}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Transport, bootstrap current, and conductivity &
Onsager--Casimir symmetry; positive entropy production, which for $E_r=0$ means $D_{11}\ge0$ and $D_{33}\ge0$; variational bounds for single coefficients~\cite{Hirshman1986,vanRij1989,Taguchi1992,Sugama1996,Sugama2002}. In symmetric geometry one viscosity coefficient relates all three coefficients after the Pfirsch--Schl\"uter part is subtracted~\cite{Helander2002,Maassberg2009,Beidler2011} &
One inequality between $D_{11}$, $D_{31}$, and $D_{33}$ at every collisionality in three-dimensional geometry, with the ripple and Pfirsch--Schl\"uter parts of $D_{11}$ subtracted; equality for non-constant $B$ exactly on quasisymmetric surfaces (Theorem~\ref{thm:law1}) \\ \addlinespace
Several species &
The linearized collision operator~\cite{Rosenbluth1957,Hinton1976,Helander2002}; transport theory and entropy production for several species~\cite{Hirshman1981,Sugama1996}; a link between quasisymmetry and intrinsic ambipolarity~\cite{Helander2008,Calvo2013} &
A matrix inequality for any number of species and any mass ratios at common temperature, under explicit solvability hypotheses (Theorem~\ref{thm:law2}) \\ \addlinespace
Effective ripple &
A formula for $\epsilon_{\eff}^{3/2}$~\cite{Nemov1999}; analysis close to quasisymmetry~\cite{Calvo2013,Martin2020}; several measures of the deviation from quasisymmetry~\cite{Rodriguez2022} &
An upper bound by a weighted deviation from quasisymmetry, at any distance from symmetry; the constant is sharp in a limit of small ripple; two-sided bounds for what is left of $D_{11}$ after its Pfirsch--Schl\"uter and bootstrap parts are subtracted, on surfaces without quasisymmetry (Theorem~\ref{thm:law3}) \\ \addlinespace
Conductivity &
The two limits: the circulating fraction $f_c$ at low $\nu$ and the Spitzer value at high $\nu$~\cite{Spitzer1953,Hinton1976,Hirshman1981,Helander2002} &
Strict increase of the ratio of $D_{33}$ to its Spitzer value from $f_c$ to~$1$ for non-constant $B$, an integral identity for the trapped fraction, and explicit bounds on both sides (Theorem~\ref{thm:law4}) \\ \addlinespace
Radial electric field &
The model with incompressible drift and the symmetry $D_{13}(E_r)=-D_{31}(-E_r)$~\cite{Hirshman1986,vanRij1989,Sugama1996}; positive entropy production, that is $D_{11}D_{33}\ge\frac14(D_{31}+D_{13})^2$; numerical solvers~\cite{Beidler2011,Landreman2014,Kernbichler2016,Escoto2024,Conlin2026} &
An inequality that separates the parts of $D_{31}$ that are even and odd in $E_r$, and a lower bound for the conductivity, in the model with incompressible drift (Theorem~\ref{thm:law5}) \\
\bottomrule
\end{tabular}
\end{table}

A plasma in a toroidal magnetic field loses particles and energy because collisions scatter the particles between orbits that drift across the magnetic surfaces. The same collisions drive an electric current along the field, the bootstrap current. The theory of this \emph{neoclassical} transport is classical~\cite{Hinton1976,Hirshman1981,Helander2002,Helander2014}. The designer of a fusion device wants small radial losses and must control the bootstrap current, over a wide range of collisionalities.

In an axisymmetric tokamak the conservation of canonical toroidal momentum prevents collisionless particles from drifting steadily away from a magnetic surface. A stellarator is not axisymmetric, and in general its trapped particles do drift outward. When collisions are rare, the radial transport then grows like $1/\nu$, where $\nu$ is the collision frequency. The effective helical ripple $\epsilon_{\eff}^{3/2}$ of Nemov et al.\ measures its size~\cite{Nemov1999,Beidler2011}. Modern stellarators are designed to suppress this loss and to tune or remove the bootstrap current. For this they approximate quasisymmetry~\cite{Boozer1981,Boozer1990,Garren1991,Rodriguez2020}, which means that the field strength $B$ depends on only one linear combination of the two Boozer angles, or omnigenity~\cite{Cary1997,Landreman2012}, quasi-isodynamicity~\cite{Helander2009}, or piecewise omnigenity~\cite{Calvo2025,Calvo2026}.

How are the radial losses, the bootstrap current, and the parallel conductivity tied to each other in such a field? The usual tool, positive entropy production, does not say. Without a radial electric field, and in every stellarator-symmetric field, the coefficient of the bootstrap current and that of its counterpart, the Ware pinch, are equal in size and opposite in sign, so they cancel from the entropy production. In symmetric geometry the three transport coefficients are related through one viscosity coefficient~\cite{Helander2002,Maassberg2009,Beidler2011}. In three dimensions pitch-angle scattering mixes the Pfirsch--Schl\"uter regime of high collisionality~\cite{Boozer2026}, the plateau regime, and the banana and $1/\nu$ regimes of low collisionality. In this paper we prove five exact inequalities and identities that hold at every collisionality. We call them Laws~1 to~5. They need no expansion in the aspect ratio, in the ripple, or in the distance from symmetry.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_law1_orthogonal_budget.pdf}
\caption{\textbf{Numerical verification of Law~1 on ten flux surfaces.}
(a)~Three-way orthogonal decomposition of radial transport $D_{11}(\hat{\nu})$ on the Wendelstein~7-X mid-radius surface ($s=0.49$), separating the numerically evaluated $1/\nu$ ripple floor $D_{11}^{(1/\nu)}$, the Pfirsch--Schl\"uter floor $D_{11}^{\PS,\mathrm{fl}}$, the bootstrap dissipation share $D_{31}^2/(D_{33}^{\Sp}-D_{33})$, and the strictly positive non-quasisymmetric excess $\Delta_{\QS}$.
(b)~Saturation ratio $(D_{11}^{(1/\nu)} + D_{11}^{\PS,\mathrm{fl}} + D_{31}^2/\Delta D_{33})/D_{11}$ across all ten surfaces over four decades of $\hat{\nu}$, showing numerical agreement with the analytical unity equality across all four quasisymmetric/tokamak controls and strict sub-unity gaps across all six non-quasisymmetric 3D stellarators. Here $\Delta D_{33} = D_{33}^{\Sp} - D_{33}$, and $\Delta_{\QS}$ is defined in Theorem~\ref{thm:law1}. Section~\ref{subsec:equilibria} describes the surfaces and the normalized collisionality $\hat{\nu}$.}
\label{fig:law1}
\end{figure}

\paragraph{The setting.} We study the local linearized drift-kinetic equation on one smooth toroidal flux surface with rotational transform $\iota$. For particles of one speed, and with pitch-angle scattering as the collision operator, two linear equations have to be solved, one with the radial drift as its source and one with a parallel electric field as its source. Their solutions give the transport coefficients $D_{ij}$: $D_{11}$ measures the radial transport, $D_{31}$ the bootstrap current, and $D_{33}$ the parallel conductivity. If $B$ were constant on the surface, $D_{33}$ would have the Spitzer value $D_{33}^{\Sp}=\langle B^2\rangle_\psi/(3\nu)$, where $\langle\cdot\rangle_\psi$ is the average over the surface. Section~\ref{sec:setup} contains the precise definitions.

\paragraph{Transport, bootstrap current, and conductivity.} Let the radial electric field $E_r$ be zero, and let $\iota$ be Diophantine, which is true for almost every real number. Theorem~\ref{thm:law1} (Law~1) states that at every collisionality $\nu>0$
\[
\Big(D_{11}-D_{11}^{(1/\nu)}-D_{11}^{\PS,\mathrm{fl}}\Big)\Big(D_{33}^{\Sp}-D_{33}\Big)\;\ge\;D_{31}^2 .
\]
Here $D_{11}^{(1/\nu)}$ is the $1/\nu$ transport of Nemov et al., and $D_{11}^{\PS,\mathrm{fl}}$ is the fluid part of the Pfirsch--Schl\"uter transport, an explicit expression proportional to $\nu$. So a bootstrap current has a price. If $D_{31}\neq0$, then the conductivity lies below the Spitzer value, and the radial transport exceeds the sum of its ripple and Pfirsch--Schl\"uter parts. Moreover, if $B$ is not constant on the surface and equality holds at a single $\nu$, then the surface is quasisymmetric. Conversely, on every quasisymmetric surface equality holds at every $\nu$. Corollary~\ref{cor:dim_scaling} draws two consequences. Since one of the two subtracted parts falls like $1/\nu$ and the other grows like $\nu$, $D_{11}$ has a lower bound that does not depend on the collisionality; it is positive if neither part vanishes identically. And $|D_{31}|$ is bounded at each $\nu$ in terms of $D_{11}$, its ripple and Pfirsch--Schl\"uter parts, and $D_{33}$; for non-constant $B$ this bound is attained exactly on quasisymmetric surfaces. We write $\Delta_{\QS}$ for the amount by which $D_{11}$ exceeds $D_{11}^{(1/\nu)}+D_{11}^{\PS,\mathrm{fl}}+D_{31}^2/(D_{33}^{\Sp}-D_{33})$ when $B$ is not constant.

Helander and Simakov~\cite{Helander2008} (see also~\cite{Calvo2013}) linked quasisymmetry to the intrinsic ambipolarity of the particle fluxes of several species. The criterion here is a different one. It uses a single species and the three transport coefficients. It concerns one flux surface, and it does not say that a three-dimensional equilibrium with quasisymmetric surfaces exists. Two recent preprints on global magnetohydrostatic equilibria conclude that exact quasisymmetry forces axisymmetry~\cite{Zhang2026,Rudolph2026}. This makes laws for fields that are not exactly symmetric all the more useful.

\paragraph{Several species.} Law~2 (Theorem~\ref{thm:law2}) extends Law~1 to a plasma of electrons and any number of ion species, with the full linearized Rosenbluth--Landau collision operator and with arbitrary mass ratios. Again $E_r=0$ and $\iota$ is Diophantine. The coefficients $D_{11}$ and $D_{31}$ become a symmetric matrix $\mathbf{L}_{\rad}$ and a vector $\mathbf{L}_{\BS}$, and
\[
(\sigma_{\Sp}-\sigma_{\nc})\Big(\mathbf{L}_{\rad}-\mathbf{L}_{\rad}^{(1/\nu)}-\mathbf{L}_{\rad}^{\PS,\mathrm{fl}}\Big)\;\succeq\;\mathbf{L}_{\BS}\mathbf{L}_{\BS}^\top ,
\]
where $\sigma_{\nc}$ and $\sigma_{\Sp}$ are the conductivities with and without the effect of the varying field strength, and $\succeq$ means that the difference of the two sides is positive semi-definite. We assume that all species have the same temperature and that the plasma is quasineutral. We also assume, and do not prove, that the kinetic equations have solutions of finite dissipation for which integration by parts is allowed (hypothesis~(H1)) and that certain sources lie in the range of the collision operator (hypothesis~(H2)). For several species we do not characterize the case of equality.

\paragraph{Effective ripple.} Law~3 (Theorem~\ref{thm:law3}) bounds the $1/\nu$ transport by geometry alone, for $E_r=0$ and Diophantine $\iota$:
\[
\nu D_{11}^{(1/\nu)}\;\le\;\inf_{\tilde c\in\mathbb{R}}\left\langle\kappa_2\Big(\sqrt{1-B/B_{\max}}\Big)\left(\frac{(\mathbf{B}\times\nabla\psi+\tilde c\,\mathbf{B})\cdot\nabla B}{B^3}\right)^{\!2}\right\rangle_{\!\psi}.
\]
Here $\psi$ labels the flux surfaces, $B_{\max}$ is the maximum of $B$ on the surface, and $\kappa_2$ is an explicit elementary function. The right-hand side is zero if and only if the surface is quasisymmetric, so it is a weighted measure of the deviation from quasisymmetry. It controls a physical quantity, because $\nu D_{11}^{(1/\nu)}$ is $\epsilon_{\eff}^{3/2}$ times a known factor. The constant~$1$ in front of the average cannot be improved among smooth Boozer data $(G,I,\iota,B)$ on one surface: in a limit of small ripple the two sides become equal to leading order. It is open whether magnetohydrodynamic equilibria come arbitrarily close to it. For the five surfaces of stellarator equilibria in Section~\ref{sec:numerics} this bound exceeds the computed value by factors between about 33 and 95. The theorem contains a sharper bound, with a free function of $B$ in place of the constant $\tilde c$; there the factors lie between about 33 and 72. The theorem also bounds the sum $D_{11}^{(1/\nu)}+\Delta_{\QS}$ from below and above. The lower bound is positive on every surface that is not quasisymmetric.

\paragraph{Conductivity.} Law~4 (Theorem~\ref{thm:law4}) needs only an irrational $\iota$, and again $E_r=0$. If $B$ is not constant, the ratio $D_{33}/D_{33}^{\Sp}$ increases strictly with $\nu$, from the fraction $f_c$ of circulating particles as $\nu\to0$ to~$1$ as $\nu\to\infty$. We give an exact formula for its derivative, whose integral over all $\nu$ is the trapped fraction $1-f_c$, and explicit lower and upper bounds that agree up to terms of order $\nu^{-4}$ for large $\nu$.

\paragraph{Radial electric field.} Law~5 (Theorem~\ref{thm:law5}) holds for every $E_r$, in the standard model in which the $\mathbf{E}\times\mathbf{B}$ drift is replaced by an incompressible one~\cite{Hirshman1986,vanRij1989}. Let $D_{31}^{\mathrm{sym}}$ and $D_{31}^{\mathrm{anti}}$ be the parts of $D_{31}$ that are odd and even in $E_r$. If $0<D_{33}<D_{33}^{\Sp}$, then
\[
D_{11}(E_r)\;\ge\;\frac{\big(D_{31}^{\mathrm{sym}}(E_r)\big)^2}{D_{33}(E_r)}+\frac{\big(D_{31}^{\mathrm{anti}}(E_r)\big)^2}{D_{33}^{\Sp}-D_{33}(E_r)} .
\]
The odd part vanishes in every stellarator-symmetric field. We assume here that the solutions at $\pm E_r$ have finite dissipation and lie in the domain of the drift operator, and that integration by parts is allowed among them. A lower bound for the conductivity and a version for several species are also part of the theorem. The ripple and Pfirsch--Schl\"uter parts do not appear in Law~5. This is no accident: in our computations a strong radial electric field pushes $D_{11}$ far below the Pfirsch--Schl\"uter part at $E_r=0$ (Remark~\ref{rem:law5_scope} and Table~\ref{tab:law5}).

\paragraph{The idea of the proofs.} All five laws use one Hilbert space, whose inner product is the dissipation by collisions. The solutions of the kinetic equations are vectors in it, and the transport coefficients are inner products of these vectors. In Laws~1 and~2, the ripple part, the Pfirsch--Schl\"uter part, and the bootstrap part of the solution are orthogonal to each other. This follows from parity in the parallel velocity, from the kinetic equation itself, and from conservation laws along the irrational field lines. Bessel's inequality then gives the laws. Law~5 uses Bessel's inequality with two orthogonal vectors. Law~3 rests on a weighted Cauchy--Schwarz inequality and on trial functions, and Law~4 on a variational principle.

\paragraph{Computations.} In Section~\ref{sec:numerics} we solve the kinetic equations numerically on up to ten flux surfaces: two in tokamaks, five surfaces of stellarator equilibria (NCSX, HSX, two surfaces of Wendelstein~7-X, and one without stellarator symmetry), and three analytic models. The results agree with Laws~1, 3, and~4 on all ten surfaces and with Law~5 on six of them, within the numerical tolerances. For several species we use five surfaces, and we do not compute the matrix $\mathbf{L}_{\rad}^{(1/\nu)}$, so there we test a weaker form of Law~2 without it. No proof depends on a computation. Section~\ref{sec:discussion} discusses consequences, limits, and open questions. The proofs stand in Appendix~\ref{app:proofs}.

\section{Mathematical Setup, Function Spaces, and Well-Posedness}
\label{sec:setup}

Let $\Sigma_\psi \cong \mathbb{T}^2 = (\mathbb{R}/2\pi\mathbb{Z})^2$ be a smooth, nested toroidal magnetic flux surface labeled by $2\pi$-normalized toroidal flux $\psi$ (so $\Psi_{\mathrm{tor}} = 2\pi\psi$), equipped with Boozer coordinates $(\theta,\zeta) \in \mathbb{T}^2$ \cite{Boozer1981,Helander2014} in which the divergence-free equilibrium magnetic field satisfies
\begin{equation}
\label{eq:boozer_B}
\mathbf{B} = \nabla\psi \times \nabla\theta + \iota(\psi)\,\nabla\zeta \times \nabla\psi
= G(\psi)\,\nabla\zeta + I(\psi)\,\nabla\theta + K(\psi,\theta,\zeta)\,\nabla\psi,
\end{equation}
with rotational transform $\iota = \iota(\psi) \in \mathbb{R}$, Boozer flux functions $G = G(\psi)$, $I = I(\psi)$, non-degenerate Jacobian factor $C_B := G + \iota I \neq 0$, and Jacobian
\begin{equation}
\label{eq:boozer_jac}
\sqrt{g} := \big(\nabla\psi \cdot (\nabla\theta \times \nabla\zeta)\big)^{-1} = \frac{C_B}{B^2}.
\end{equation}
Without loss of generality we orient the Boozer coordinates so that $C_B > 0$; Appendix~\ref{app:orientation} shows that this choice changes no inequality in Laws~1--5. Throughout, we assume the magnetic field magnitude $B := |\mathbf{B}| \in C^\infty(\mathbb{T}^2)$ is strictly positive,
\begin{equation}
0 < B_{\min} := \min_{\mathbb{T}^2} B \;\le\; B(\theta,\zeta) \;\le\; B_{\max} := \max_{\mathbb{T}^2} B < \infty.
\end{equation}
We denote by $B_{00} := \frac{1}{4\pi^2}\iint_{\mathbb{T}^2} B(\theta,\zeta)\,\dif\theta\,\dif\zeta$ the $(0,0)$ Boozer harmonic of $B$, and in referencing Nemov's dimensionless effective helical ripple $\epsilon_{\eff}^{3/2}$ \cite{Nemov1999} we denote by $B_0 > 0$ and $R_0 > 0$ the chosen reference magnetic field strength and major radius entering the normalization factor $\langle|\nabla\psi|\rangle_\psi^2 / (B_0^2 R_0^2)$.

\paragraph{Standing Diophantine Hypothesis ($\mathsf{H}_{\mathrm{Dioph}}$).}
Where smooth solvability of the magnetic differential equation is invoked (Laws~1, 2, and~3; Law~4 and the non-constant-$B$ strict upper endpoint in Law~5 require only irrational $\iota \in \mathbb{R}\setminus\mathbb{Q}$), we assume $\iota \in \mathbb{R}\setminus\mathbb{Q}$ is Diophantine: there exist $c_0 > 0$ and $\tau \ge 1$ such that
\begin{equation}
\label{eq:diophantine}
|\iota m + n| \;\ge\; c_0\,(|m| + |n|)^{-\tau} \qquad \forall\,(m,n) \in \mathbb{Z}^2 \setminus \{(0,0)\}.
\end{equation}
This holds for Lebesgue-almost-every $\iota \in \mathbb{R}$ and guarantees that for every $f \in C^\infty(\mathbb{T}^2)$ with $\iint_{\mathbb{T}^2} f\,\dif\theta\,\dif\zeta = 0$, the equation $(\iota\partial_\theta + \partial_\zeta) u = f$ admits a unique zero-mean smooth solution $u \in C^\infty(\mathbb{T}^2)$ \cite{Kruskal1958,Newcomb1959,Katok1995}.

\paragraph{Flux-Surface Average, Phase-Space Inner Product, and Operator Realizations.}
The flux-surface average of $F \in L^1(\mathbb{T}^2)$ is
\begin{equation}
\label{eq:fsa}
\langle F \rangle_\psi := \frac{1}{Z} \iint_{\mathbb{T}^2} F(\theta,\zeta)\,\frac{\dif\theta\,\dif\zeta}{B(\theta,\zeta)^2},
\qquad Z := \iint_{\mathbb{T}^2} \frac{\dif\theta\,\dif\zeta}{B(\theta,\zeta)^2} = \frac{4\pi^2}{\langle B^2\rangle_\psi},
\end{equation}
with $\dif\mu_\psi := \frac{\dif\theta\,\dif\zeta}{Z B^2}$ and the associated $L^2(\Sigma_\psi) := L^2(\mathbb{T}^2, \dif\mu_\psi)$ inner product $\langle F, G\rangle_\psi := \langle F G\rangle_\psi$. Let $\mathcal{H} := L^2(\mathbb{T}^2 \times [-1,1],\, \dif\mu)$ with $\dif\mu := \frac{\dif\theta\,\dif\zeta}{Z B^2} \cdot \frac{1}{2}\,\dif\xi$ and inner product
\begin{equation}
\langle\!\langle f, g \rangle\!\rangle := \left\langle \frac{1}{2}\int_{-1}^1 f(\theta,\zeta,\xi)\,g(\theta,\zeta,\xi)\,\dif\xi \right\rangle_\psi.
\end{equation}
Decompose $\mathcal{H} = \mathcal{H}^+ \oplus \mathcal{H}^-$ into even and odd functions of pitch-angle cosine $\xi = v_\parallel / v \in [-1,1]$, with parity involution $(Jf)(\theta,\zeta,\xi) := f(\theta,\zeta,-\xi)$.

Define the parallel derivative $\mathbf{b}\cdot\nabla := \frac{B}{C_B}(\iota\partial_\theta + \partial_\zeta)$ ($\mathbf{b} := \mathbf{B}/B$), the streaming-plus-mirror differential expression
\begin{equation}
\label{eq:Vpar}
V_\parallel f := \xi\,\mathbf{b}\cdot\nabla f - \frac{1}{2}(\mathbf{b}\cdot\nabla\ln B)(1 - \xi^2)\partial_\xi f,
\end{equation}
the incompressible DKES $\mathbf{E}\times\mathbf{B}$ drift expression \cite{Hirshman1986,vanRij1989} (with $E_r = -\Phi'(\psi)$)
\begin{equation}
\label{eq:VE}
V_E f := \frac{\Phi'(\psi)}{\langle B^2 \rangle_\psi}\,(\mathbf{B}\times\nabla\psi)\cdot\nabla f
= \frac{\Phi'(\psi)}{\langle B^2 \rangle_\psi}\,\frac{B^2}{C_B}\,(G\partial_\theta - I\partial_\zeta) f,
\end{equation}
and the Lorentz pitch-angle scattering differential expression
\begin{equation}
\label{eq:L_op}
\mathcal{L} f := -\frac{1}{2}\partial_\xi\!\big((1-\xi^2)\partial_\xi f\big).
\end{equation}
On $L^2([-1,1], \frac{1}{2}\dif\xi)$, the singular Sturm--Liouville expression~\eqref{eq:L_op} is limit-circle at $\xi = \pm 1$; we take its Friedrichs (Legendre) self-adjoint realization, uniquely associated with the closed symmetric quadratic form
\[
q_{\mathcal{L}}(u) := \frac{1}{4}\int_{-1}^1 (1-\xi^2)|u'(\xi)|^2\,\dif\xi,
\qquad
\mathrm{Dom}(q_{\mathcal{L}}) := \Big\{u \in L^2([-1,1]) \cap H^1_{\mathrm{loc}}(-1,1) : q_{\mathcal{L}}(u) < \infty\Big\},
\]
whose operator domain enforces vanishing boundary flux $(1-\xi^2)u'(\xi) \to 0$ as $\xi \to \pm 1$ and admits the complete orthonormal Legendre eigenbasis $\{\sqrt{2\ell+1}\,P_\ell(\xi)\}_{\ell \ge 0}$ with $\mathcal{L} P_\ell = \frac{1}{2}\ell(\ell+1) P_\ell$. Lifting tensorially to $\mathcal{H} = L^2(\Sigma_\psi, \frac{\dif\theta\,\dif\zeta}{Z B^2}) \otimes L^2([-1,1], \frac{1}{2}\dif\xi)$ yields a positive semi-definite self-adjoint operator $\mathcal{L} = \mathcal{L}^+ \oplus \mathcal{L}^-$ with kernel $\ker(\mathcal{L}) = \mathcal{H}_0^+ := \{f(\theta,\zeta)\,P_0(\xi) : f \in L^2(\Sigma_\psi)\}$, strict spectral gaps $\mathcal{L}^+ \ge 3I$ on $\mathcal{H}_{\ge 2}^+ := \mathcal{H}^+ \ominus \mathcal{H}_0^+$ and $\mathcal{L}^- \ge I$ on $\mathcal{H}^-$, form domain $\mathrm{Dom}(\mathcal{L}^{1/2}) = \{f \in \mathcal{H} : \langle\!\langle (1-\xi^2)(\partial_\xi f)^2 \rangle\!\rangle < \infty\}$, and dissipation bilinear form
\begin{equation}
\label{eq:E_form}
\mathcal{E}_\nu(u,v) := \nu\,\langle\!\langle \mathcal{L}^{1/2} u, \mathcal{L}^{1/2} v \rangle\!\rangle
= \frac{\nu}{2}\left\langle \frac{1}{2}\int_{-1}^1 (1-\xi^2)(\partial_\xi u)(\partial_\xi v)\,\dif\xi \right\rangle_\psi.
\end{equation}

\paragraph{Drives and Vector-Calculus Convention.}
In Boozer coordinates~\eqref{eq:boozer_B}--\eqref{eq:boozer_jac}, $\mathbf{B}\times\nabla\psi = \frac{1}{\sqrt{g}}(G\mathbf{e}_\theta - I\mathbf{e}_\zeta)$, so the geodesic-curvature drift factor is
\begin{equation}
\label{eq:gamma_def}
\gamma(\theta,\zeta) := \frac{(\mathbf{B}\times\nabla\psi)\cdot\nabla B}{B^3}
= \frac{G\partial_\theta B - I\partial_\zeta B}{C_B B}
= -\frac{(\mathbf{B}\times\nabla B)\cdot\nabla\psi}{B^3}
= -\frac{1}{2}\nabla\cdot\!\left(\frac{\mathbf{B}\times\nabla\psi}{B^2}\right),
\end{equation}
where the final equality uses $(\nabla\times\mathbf{B})\cdot\nabla\psi = \mu_0 \mathbf{J}\cdot\nabla\psi = 0$ on equilibrium flux surfaces. Note that $\langle \gamma \rangle_\psi = \frac{1}{Z C_B}\iint_{\mathbb{T}^2} (G\partial_\theta - I\partial_\zeta)(-B^{-2}/2)\,\dif\theta\,\dif\zeta = 0$.
In normalized monoenergetic units (unit speed $v=1$, unit gyro-factor $m/q=1$, deflection frequency $\nu = \nu_D$; full physical $(v, m/q, \nu_D, E_r)$ scaling is restored explicitly in Corollary~\ref{cor:dim_scaling}), the radial-drift and parallel-electric-field drives are
\begin{equation}
\label{eq:drives}
\sigma_1(\theta,\zeta,\xi) := \frac{1+\xi^2}{2}\,\gamma(\theta,\zeta) \in \mathcal{H}^+,
\qquad
\sigma_3(\theta,\zeta,\xi) := \xi\,B(\theta,\zeta) \in \mathcal{H}^-.
\end{equation}
The normalized monoenergetic drift-kinetic equations are
\begin{equation}
\label{eq:dke}
(V_\parallel + V_E + \nu\mathcal{L})\,g_k = \sigma_k \qquad (k \in \{1, 3\}),
\end{equation}
defining the $2\times 2$ monoenergetic transport matrix
\begin{equation}
D_{ij}(\nu, E_r) := \langle\!\langle \sigma_i, g_j \rangle\!\rangle \qquad (i, j \in \{1, 3\}),
\end{equation}
with Spitzer parallel conductivity benchmark $D_{33}^{\Sp}(\nu) := \nu^{-1}\langle\!\langle \sigma_3, (\mathcal{L}^-)^{-1}\sigma_3 \rangle\!\rangle = \frac{\langle B^2 \rangle_\psi}{3\nu}$ and normalized conductivity $\hat{\sigma}(\nu, E_r) := D_{33}(\nu, E_r) / D_{33}^{\Sp}(\nu)$. We write $D_{ij}(\nu)$ for $D_{ij}(\nu, 0)$, and $D_{ij}(E_r)$ when $\nu$ is fixed. At $E_r = 0$ the products $\langle\!\langle \sigma_1, g_j\rangle\!\rangle$ are understood as the values $\ell_1(g_j^+)$ of the functional in Lemma~\ref{lem:wellposed}(c).

\begin{lemma}[Skew-Adjoint Flow Generators, Isometric Graph Space $\mathcal{V}_+$, and Well-Posedness at $E_r=0$]
\label{lem:wellposed}
Assume $B \in C^\infty(\mathbb{T}^2)$ with $B_{\min} > 0$, $C_B > 0$, and $\nu > 0$.
\begin{enumerate}
\item[(a)] \textbf{(Skew-adjoint realizations.)} The smooth vector fields underlying $V_\parallel$, $V_E$, and $V_{\mathrm{tot}} := V_\parallel + V_E$ are tangent to the boundary $\mathbb{T}^2\times\{\pm 1\}$ of the compact manifold $\mathbb{T}^2\times[-1,1]$ and preserve the measure $\dif\mu$. Their associated strongly continuous unitary Koopman groups $U_\parallel(t), U_E(t), U_{\mathrm{tot}}(t)$ on $\mathcal{H}$ generate skew-adjoint operators $V_\parallel, V_E, V_{\mathrm{tot}}$ (each coinciding with the maximal distributional derivative in $\mathcal{H}$ and having $C^\infty(\mathbb{T}^2\times[-1,1])$ as an operator core). Moreover, $J V_\parallel J = -V_\parallel$, $J V_E J = +V_E$, and $J\mathcal{L} J = \mathcal{L}$; thus $V_\parallel$ maps $\mathcal{H}^+ \leftrightarrow \mathcal{H}^-$ with $V_{-+} := V_\parallel|_{\mathcal{H}^+} = -V_{+-}^*$, where $V_{+-} := V_\parallel|_{\mathcal{H}^-}$.
\item[(b)] \textbf{(Pfirsch--Schl\"uter potential.)} Under $(\mathsf{H}_{\mathrm{Dioph}})$, the Pfirsch--Schl\"uter magnetic differential equation
\begin{equation}
\label{eq:hPS}
\mathbf{B}\cdot\nabla h_{\PS} = \gamma, \qquad \langle B^2 h_{\PS} \rangle_\psi = 0,
\end{equation}
admits a unique smooth solution $h_{\PS} \in C^\infty(\mathbb{T}^2)$.
\item[(c)] \textbf{(Isometric graph space $\mathcal{V}_+$ and weak well-posedness.)} Let $\mathcal{C}_+ := C^\infty(\mathbb{T}^2\times[-1,1]) \cap \mathcal{H}^+$. On $\mathcal{C}_+/\mathbb{R}$, define $C_0 u := (\mathcal{L}^+)^{1/2} u \in \mathcal{H}_{\ge 2}^+$, $T_0 u := (\mathcal{L}^-)^{-1/2} V_{-+} u \in \mathcal{H}^-$, and the pre-Hilbert norm
\begin{equation}
\label{eq:Vplus_norm}
\|u\|_{\mathcal{V}_+,\nu}^2 := \nu\,\|C_0 u\|_{\mathcal{H}^+}^2 + \frac{1}{\nu}\,\|T_0 u\|_{\mathcal{H}^-}^2
= \nu\,\langle\!\langle u, \mathcal{L}^+ u \rangle\!\rangle
+ \frac{1}{\nu}\,\langle\!\langle V_{-+} u,\; (\mathcal{L}^-)^{-1} V_{-+} u \rangle\!\rangle.
\end{equation}
For any irrational $\iota \in \mathbb{R}\setminus\mathbb{Q}$, the graph map $u \mapsto (C_0 u, T_0 u)$ is injective on $\mathcal{C}_+/\mathbb{R}$, so~\eqref{eq:Vplus_norm} is a norm for every $\nu > 0$ (all mutually equivalent as $\nu$ varies). Let $\mathcal{V}_+$ be the abstract Hilbert-space completion of $\mathcal{C}_+/\mathbb{R}$ under $\|\cdot\|_{\mathcal{V}_+,1}$; then $(C_0, T_0)$ extends uniquely to an isometric embedding $u \mapsto (C u, T u) \in \mathcal{H}_{\ge 2}^+ \oplus \mathcal{H}^-$ (note that $\mathcal{V}_+$ does \emph{not} embed into $L^2/\mathbb{R}$, since isotropic modes $P_0\cos(m_j\theta + n_j\zeta)$ with $\iota m_j + n_j \to 0$ have bounded $L^2$-norm and vanishing $\mathcal{V}_+$-norm). For all $u \in \mathcal{V}_+$ and $v \in \mathrm{Dom}((\mathcal{L}^-)^{1/2})$, define the bounded weak streaming pairings
\[
\langle V_{-+} u,\, v \rangle_{\mathrm{weak}} := \langle\!\langle T u,\, (\mathcal{L}^-)^{1/2} v \rangle\!\rangle,
\qquad
\langle V_{+-} v,\, u \rangle_{\mathrm{weak}} := -\langle\!\langle (\mathcal{L}^-)^{1/2} v,\, T u \rangle\!\rangle.
\]
Under $(\mathsf{H}_{\mathrm{Dioph}})$ (or merely irrational $\iota$ for $\ell_3$ and $g_3$), the linear functionals $u \mapsto \langle\!\langle \sigma_1, u \rangle\!\rangle$ and $u \mapsto \nu^{-1}\langle\!\langle \sigma_3, T_0 u \rangle\!\rangle = -\nu^{-1}\langle\!\langle V_{+-}\sigma_3, u \rangle\!\rangle$ on $\mathcal{C}_+/\mathbb{R}$ extend uniquely to bounded functionals $\ell_1, \ell_3 \in \mathcal{V}_+^*$. Hence for every $\nu > 0$ there exist unique weak solutions $(g_k^+, g_k^-) \in \mathcal{V}_+ \times \mathrm{Dom}((\mathcal{L}^-)^{1/2})$ ($k=1,3$) satisfying the parity-split weak system:
\begin{align}
\label{eq:dke_split_1}
\nu\langle\!\langle C g_1^+, C u \rangle\!\rangle - \langle\!\langle (\mathcal{L}^-)^{1/2} g_1^-, T u \rangle\!\rangle &= \ell_1(u) \quad (\forall\,u\in\mathcal{V}_+), &
(\mathcal{L}^-)^{1/2} g_1^- &= -\nu^{-1} T g_1^+, \\
\label{eq:dke_split_3}
\nu\langle\!\langle C g_3^+, C u \rangle\!\rangle - \langle\!\langle (\mathcal{L}^-)^{1/2} g_3^-, T u \rangle\!\rangle &= 0 \quad (\forall\,u\in\mathcal{V}_+), &
(\mathcal{L}^-)^{1/2} g_3^- &= \nu^{-1}(\sigma_3 - T g_3^+),
\end{align}
and obeying exact Onsager--Casimir antisymmetry $D_{13}(\nu,0) := \ell_1(g_3^+) = -\langle\!\langle \sigma_3, g_1^-\rangle\!\rangle = -D_{31}(\nu,0)$ and dissipation identities $D_{kk}(\nu,0) = \nu\|C g_k^+\|_{\mathcal{H}^+}^2 + \nu\|(\mathcal{L}^-)^{1/2} g_k^-\|_{\mathcal{H}^-}^2 \ge 0$.
\item[(d)] \textbf{(Admissibility of weak bounce invariants.)} Let $\mathcal{K}_+ := \mathrm{Dom}((\mathcal{L}^+)^{1/2}) \cap \ker(V_\parallel)$. For any irrational $\iota \in \mathbb{R}\setminus\mathbb{Q}$ (and assuming $(\mathsf{H}_{\mathrm{Dioph}})$ whenever $\ell_1$ is evaluated), the quotient $\mathcal{K}_+/\mathbb{R}$ embeds isometrically (with respect to $\|(\mathcal{L}^+)^{1/2}\cdot\|_{\mathcal{H}^+}$) into $\ker(T) \subset \mathcal{V}_+$, with $C[w_+] = (\mathcal{L}^+)^{1/2} w_+$, $T[w_+] = 0$, and $\ell_1([w_+]) = \langle\!\langle \sigma_1, w_+ \rangle\!\rangle$ for every representative $w_+ \in \mathcal{K}_+$ (well-defined modulo $\mathbb{R}$ since $\langle\!\langle \sigma_1, 1\rangle\!\rangle = \frac{2}{3}\langle\gamma\rangle_\psi = 0$).
\end{enumerate}
\end{lemma}

The proof stands in Appendix~\ref{app:lemma}.

\section{Law 1: Three-Way Orthogonal Confinement Law and Kinetic Quasisymmetry Rigidity}
\label{sec:law1}

Define the exact fluid Pfirsch--Schl\"uter radial transport coefficient
\begin{equation}
\label{eq:D11_PS}
D_{11}^{\PS,\mathrm{fl}}(\nu) := \frac{4\nu}{3}\,\langle B^2 h_{\PS}^2 \rangle_\psi \;\ge\; 0,
\end{equation}
and the unconditional variational $1/\nu$ bounce-averaged transport coefficient
\begin{equation}
\label{eq:D11_1nu_var}
D_{11}^{(1/\nu)}(\nu) := \frac{1}{\nu}\sup_{w_+ \in \mathcal{K}_+ \setminus \ker(\mathcal{L}^+)} \frac{\langle\!\langle w_+, \sigma_1 \rangle\!\rangle^2}{\|(\mathcal{L}^+)^{1/2} w_+\|_{\mathcal{H}^+}^2},
\end{equation}
where $\mathcal{K}_+ := \mathrm{Dom}((\mathcal{L}^+)^{1/2}) \cap \ker(V_\parallel)$ is the subspace of weak bounce-invariant even functions (with the supremum interpreted as $0$ whenever $\mathcal{K}_+ \subseteq \ker(\mathcal{L}^+)$; note that for $B \equiv \mathrm{const}$, $P_2(\xi) \in \mathcal{K}_+\setminus\ker(\mathcal{L}^+)$ is nontrivial, while $D_{11}^{(1/\nu)}(\nu) = 0$ because $\sigma_1 \equiv 0$).

\begin{theorem}[Law 1: Three-Way Orthogonal Confinement Law and Quasisymmetry Rigidity]
\label{thm:law1}
Let $B \in C^\infty(\mathbb{T}^2)$ with $B_{\min} > 0$, $C_B > 0$, and assume $(\mathsf{H}_{\mathrm{Dioph}})$. At $E_r = 0$ and every collisionality $\nu \in (0,\infty)$:
\begin{enumerate}
\item[(i)] \textbf{(Exact Nemov Equivalence.)} For every smooth non-constant $B \in C^\infty(\mathbb{T}^2)$, the variational floor~\eqref{eq:D11_1nu_var} equals the torus-integrated Nemov functional
\begin{equation}
\label{eq:nemov_torus}
D_{11}^{(1/\nu)}(\nu)
= \frac{1}{36\nu Z}\int_{1/B_{\max}}^{1/B_{\min}}\frac{\dif\lambda}{\lambda}\iint_{\{B < 1/\lambda\}}
\left(\frac{H\big(W(\theta,\zeta,\lambda)\big)}{I\big(W(\theta,\zeta,\lambda)\big)}\right)^2
\frac{\sqrt{1-\lambda B(\theta,\zeta)}}{B(\theta,\zeta)^2}\,\dif\theta\,\dif\zeta,
\end{equation}
where for each $(\theta,\zeta,\lambda)$ with $\lambda \in (1/B_{\max}, 1/B_{\min})$ and $B(\theta,\zeta) < 1/\lambda$, $W(\theta,\zeta,\lambda)$ is the maximal connected bounded field-line segment through $(\theta,\zeta)$ on which $B < 1/\lambda$ (the measure-zero endpoint $\lambda = 1/B_{\max}$ is excluded from the pointwise bounded-well definition without affecting the integral), with $H(W) := \int_W \frac{\dif s}{B}(4-\lambda B)\sqrt{1-\lambda B}\,\gamma$ and $I(W) := \int_W \frac{\dif s}{B}\sqrt{1-\lambda B}$. Consequently, for Lebesgue-almost-every field-line starting point $(\theta_0,\zeta_0) \in \mathbb{T}^2$ (and every starting point whenever the $\lambda$-integral of the integrand of~\eqref{eq:nemov_torus} is, as a function of $(\theta,\zeta)$, continuous almost everywhere),~\eqref{eq:nemov_torus} equals the long-field-line Nemov $1/\nu$ integral \cite{Nemov1999}:
\begin{equation}
\label{eq:nemov_exact}
D_{11}^{(1/\nu)}(\nu)
= \frac{1}{36\nu}\lim_{L_s\to\infty}\Lambda_s^{-1}
\int_{1/B_{\max}}^{1/B_{\min}}\frac{\dif\lambda}{\lambda}\sum_{j}\frac{H_j(\lambda)^2}{I_j(\lambda)}
= \frac{2\sqrt{2}}{9\pi\nu}\,\frac{\langle|\nabla\psi|\rangle_\psi^2}{B_0^2 R_0^2}\,\epsilon_{\eff}^{3/2},
\end{equation}
where $\Lambda_s := \int_0^{L_s}\frac{\dif s}{B}$ and the sum runs over all trapped segments $W_j = [s_{1,j}, s_{2,j}] \subset [0, L_s]$ with $B(s) < 1/\lambda$. Here $s$ is the arc length along the field line, $H_j(\lambda) := H(W_j)$, $I_j(\lambda) := I(W_j)$, and $\epsilon_{\eff}^{3/2}$ is defined by the formula of Nemov et al., which is recalled at the end of Step~4 in Appendix~\ref{app:law1}.
\item[(ii)] \textbf{(Universal Multiplicative and Ratio Confinement Law.)} For all smooth $B > 0$ (including $B \equiv \mathrm{const}$),
\begin{equation}
\label{eq:law1_mult}
\Big(D_{11}(\nu) - D_{11}^{(1/\nu)}(\nu) - D_{11}^{\PS,\mathrm{fl}}(\nu)\Big)\Big(D_{33}^{\Sp}(\nu) - D_{33}(\nu)\Big)
\;\ge\; D_{31}(\nu)^2.
\end{equation}
Moreover, $D_{33}^{\Sp}(\nu) - D_{33}(\nu) > 0$ at any (equivalently every) $\nu > 0$ if and only if $B$ is non-constant on $\Sigma_\psi$. Whenever $B \not\equiv \mathrm{const}$,
\begin{equation}
\label{eq:law1_ratio}
D_{11}(\nu) \;\ge\; D_{11}^{(1/\nu)}(\nu) \;+\; D_{11}^{\PS,\mathrm{fl}}(\nu) \;+\; \frac{D_{31}(\nu)^2}{D_{33}^{\Sp}(\nu) - D_{33}(\nu)},
\end{equation}
with non-negative three-dimensional symmetry-breaking excess $\Delta_{\QS}(\nu) := D_{11}(\nu) - D_{11}^{(1/\nu)}(\nu) - D_{11}^{\PS,\mathrm{fl}}(\nu) - \frac{D_{31}(\nu)^2}{D_{33}^{\Sp}(\nu) - D_{33}(\nu)} \ge 0$.
\item[(iii)] \textbf{(Exact Kinetic Quasisymmetry Rigidity.)} For $B \not\equiv \mathrm{const}$, equality $\Delta_{\QS}(\nu) = 0$ holds at some (equivalently every) $\nu > 0$ \emph{if and only if} the flux surface $\Sigma_\psi$ is exactly quasisymmetric in the two-term sense \cite{Helander2014,Rodriguez2020},
\begin{equation}
\label{eq:two_term_qs}
(\mathbf{B}\times\nabla\psi - K_{\QS}\,\mathbf{B})\cdot\nabla B \equiv 0 \quad\text{on }\Sigma_\psi
\end{equation}
for some constant $K_{\QS} \in \mathbb{R}$ (equivalently $B = B(M\theta - N\zeta)$ in Boozer coordinates for integers $(M,N)\neq(0,0)$ with $K_{\QS} = (GM+IN)/(\iota M - N)$). At equality, $D_{11}^{(1/\nu)}(\nu) = 0$ and for every $\nu > 0$,
\begin{equation}
\label{eq:qs_exact_formulas}
D_{31}(\nu) = -\frac{K_{\QS}}{3}\big(1 - \hat{\sigma}(\nu)\big), \qquad
D_{11}(\nu) = D_{11}^{\PS,\mathrm{fl}}(\nu) + \frac{\nu K_{\QS}^2}{3\langle B^2\rangle_\psi}\big(1 - \hat{\sigma}(\nu)\big).
\end{equation}
\end{enumerate}
\end{theorem}

The proof stands in Appendix~\ref{app:law1}.

\begin{corollary}[Universal Collisionality-Independent Transport Floor and Dimensional Restoration]
\label{cor:dim_scaling}
Under Theorem~\ref{thm:law1}, for every smooth 3D flux surface and every $\nu > 0$:
\begin{enumerate}
\item[(a)] \textbf{(Universal All-Collisionality Floor.)} By AM--GM on $D_{11}^{(1/\nu)}(\nu) \propto \nu^{-1}$ and $D_{11}^{\PS,\mathrm{fl}}(\nu) \propto \nu$,
\begin{equation}
\inf_{\nu > 0} D_{11}(\nu) \;\ge\; 2\sqrt{\big(\nu D_{11}^{(1/\nu)}(\nu)\big)\big(\nu^{-1} D_{11}^{\PS,\mathrm{fl}}(\nu)\big)}
= \frac{4\sqrt{2\sqrt{2}\,\langle B^2 h_{\PS}^2\rangle_\psi}}{3\sqrt{3\pi}}\,\frac{\langle|\nabla\psi|\rangle_\psi}{B_0 R_0}\,\epsilon_{\eff}^{3/4}.
\end{equation}
\item[(b)] \textbf{(Sharp Collisionality-Dependent Bootstrap Current Ceiling.)}
\[
|D_{31}(\nu)| \;\le\; \sqrt{\big(D_{33}^{\Sp}(\nu) - D_{33}(\nu)\big)\,\big(D_{11}(\nu) - D_{11}^{(1/\nu)}(\nu) - D_{11}^{\PS,\mathrm{fl}}(\nu)\big)}.
\]
\item[(c)] \textbf{(Physical Units.)} For particle mass $m$, charge $q$, speed $v$, and deflection frequency $\nu_D$, dividing $v V_\parallel + V_E + \nu_D\mathcal{L}$ by $v$ replaces $\nu \mapsto \nu_D/v$ and rescales the electric drift $V_E \mapsto V_E/v$ (i.e.\ $E_r \mapsto E_r/v$). The physical transport coefficients scale as $D_{11,\mathrm{phys}} = (m^2 v^3/q^2) D_{11}(\nu_D/v, E_r/v)$, $D_{31,\mathrm{phys}} = (m v^2/q) D_{31}(\nu_D/v, E_r/v)$, and $D_{33,\mathrm{phys}} = v D_{33}(\nu_D/v, E_r/v)$ (with $\sigma_{3,\mathrm{phys}} = v\xi B$). Every dimensionless ratio in Laws~1, 3, 4, and~5 is invariant under $(m, q, v)$ upon substituting $(\nu, E_r) \mapsto (\nu_D/v, E_r/v)$.
\end{enumerate}
\end{corollary}

\section{Law 2: Full Multi-Species Rosenbluth--Landau Onsager--Schur Matrix Law}
\label{sec:law2}

Consider an $S$-species plasma ($a = 1, \dots, S$) on $\Sigma_\psi$ with masses $m_a > 0$, charges $q_a \neq 0$, equilibrium densities $n_a(\psi) > 0$, a \emph{common} flux-surface temperature $T_a(\psi) = T(\psi) > 0$, and quasineutrality $\sum_{a=1}^S q_a n_a = 0$ (which automatically forces $S \ge 2$ with both charge signs present). Let $f_{Ma}(v) = n_a(\frac{m_a}{2\pi T})^{3/2} e^{-m_a v^2/(2T)}$, and let $\mathcal{H}_{\mathrm{MS}} := \bigoplus_{a=1}^S L^2_{\mathrm{gyro}}(\Sigma_\psi \times \mathbb{R}^3,\, f_{Ma}^{-1}\,\dif\mu_\psi\,\dif^3v)$ be the gyrotropic weighted Hilbert space of functions $\mathbf{u} = (u_1,\dots,u_S)$ with $u_a = u_a(\theta,\zeta,v,\xi)$ and inner product $\langle\!\langle \mathbf{u}, \mathbf{v} \rangle\!\rangle_{\mathrm{MS}} := \sum_{a=1}^S \langle \int_0^\infty\int_{-1}^1 u_a v_a f_{Ma}^{-1}\,2\pi v^2\,\dif\xi\,\dif v \rangle_\psi$.

Let $\mathcal{C} = (\mathcal{C}_{ab})$ be the linearized multi-species Rosenbluth--Landau collision operator acting pointwise in $(\theta,\zeta)$ \cite{Rosenbluth1957,Hinton1976,Helander2002}, and let $\mathcal{K} := -\mathcal{C}$ denote a positive semi-definite self-adjoint realization on $\mathcal{H}_{\mathrm{MS}}$ with closed quadratic form $\mathcal{E}(\mathbf{u}, \mathbf{v}) := \langle\!\langle \mathcal{K}^{1/2}\mathbf{u}, \mathcal{K}^{1/2}\mathbf{v}\rangle\!\rangle_{\mathrm{MS}}$ on $\mathrm{Dom}(\mathcal{K}^{1/2})$. Because $T_a = T$ for all $a$, $\mathcal{K}$ commutes with spatial multiplication by $F(\theta,\zeta)$, preserves $v_\parallel$-parity ($\mathcal{K} = \mathcal{K}^+ \oplus \mathcal{K}^-$), and at each $(\theta,\zeta)$ has exact $(S+2)$-dimensional gyrotropic collisional-invariant kernel:
\begin{align}
\ker(\mathcal{K}^+) &= \spn\big\{\mathbf{n}_1, \dots, \mathbf{n}_S,\, \mathbf{e}_{\mathrm{tot}}\big\},
\quad (\mathbf{n}_b)_a = \delta_{ab} f_{Ma},\;\; (\mathbf{e}_{\mathrm{tot}})_a = \tfrac{1}{2}m_a v^2 f_{Ma}, \\
\ker(\mathcal{K}^-) &= \spn\{\mathbf{p}_\parallel\}, \quad (\mathbf{p}_\parallel)_a = m_a v_\parallel f_{Ma}.
\end{align}
Let $\dot{\mathcal{H}}_{\mathrm{MS}}$ denote the Hilbert-space completion of $\mathrm{Dom}(\mathcal{K}^{1/2}) / \ker(\mathcal{K})$ under the dissipation inner product $\mathcal{E}(\cdot,\cdot)$ (equivalently identified with $\overline{\ran(\mathcal{K}^{1/2})} \subset \mathcal{H}_{\mathrm{MS}}$ via $[\mathbf{u}] \mapsto \mathcal{K}^{1/2}\mathbf{u}$). Let $V = \mathrm{diag}(V_{\parallel,a})$ be the skew-adjoint multi-species drift-kinetic streaming-plus-mirror operator (generated on each species $a$ at fixed speed $v > 0$ by the measure-preserving guiding-center flow on $\mathbb{T}^2\times[-1,1]$, flipping $v_\parallel$-parity). Consider $m$ radial thermodynamic drives $\mathbf{s}_\alpha \in \mathcal{H}_{\mathrm{MS}}^+$ ($\alpha = 1,\dots,m$) of the form $s_{\alpha,a} = -\frac{m_a v^2}{q_a}\frac{1+\xi^2}{2}\gamma(\theta,\zeta)\,\varphi_{\alpha,a}(v) f_{Ma}(v)$ (with polynomial speed weights $\varphi_{\alpha,a}(v)$ covering the density and temperature gradients of all species), and the parallel electric field drive $s_{E,a} = \frac{q_a}{T} v_\parallel B f_{Ma} \in \mathcal{H}_{\mathrm{MS}}^-$. Define the $S$-dimensional odd velocity-space subspace
\[
\mathcal{I}_{\mathrm{odd}} := \spn\big\{v_\parallel\mathbf{n}_1,\dots,v_\parallel\mathbf{n}_S,\, v_\parallel\mathbf{e}_{\mathrm{tot}}\big\} \cap \ker(\mathcal{K}^-)^\perp.
\]
Note that the velocity profile $\tilde{\mathbf{s}}_E := B^{-1}\mathbf{s}_E = \frac{1}{T}\sum_{a=1}^S q_a v_\parallel \mathbf{n}_a$ automatically lies in $\mathcal{I}_{\mathrm{odd}}$ (and is nonzero) by quasineutrality $\sum_{a=1}^S q_a n_a = 0$.

\begin{theorem}[Law 2: Full Multi-Species Rosenbluth--Landau Onsager--Schur Matrix Law]
\label{thm:law2}
Assume $B \in C^\infty(\mathbb{T}^2)$ with $B_{\min} > 0$, $C_B > 0$, $(\mathsf{H}_{\mathrm{Dioph}})$, $T_a(\psi) = T(\psi) > 0$, quasineutrality $\sum_{a=1}^S q_a n_a = 0$ (with $n_a > 0, q_a \neq 0$), and $E_r = 0$. Define the genuine multi-species even bounce-invariant (streaming-invariant) subspace
\[
\mathcal{K}_+^{\mathrm{MS}} := \mathrm{Dom}\big((\mathcal{K}^+)^{1/2}\big) \cap \ker(V)
= \Big\{\mathbf{w}_+ \in \mathrm{Dom}\big((\mathcal{K}^+)^{1/2}\big) : V\mathbf{w}_+ = 0\Big\}.
\]
Assume the following continuum solution and range hypotheses:
\begin{enumerate}
\item[(H1)] $(\mathbf{g}_1,\dots,\mathbf{g}_m,\mathbf{g}_E)$ are finite-dissipation solutions of $(V + \mathcal{K})\mathbf{g}_\alpha = \mathbf{s}_\alpha$ and $(V + \mathcal{K})\mathbf{g}_E = \mathbf{s}_E$ in $\mathrm{Dom}(\mathcal{K}^{1/2})$ whose even and odd $v_\parallel$-parity components $\mathbf{g}_\alpha^\pm, \mathbf{g}_E^\pm$ (equivalently $\mathbf{g}_k$ and their parity reflections $J\mathbf{g}_k$) satisfy skew-adjoint integration by parts $\langle\!\langle \mathbf{u}, V\mathbf{v}\rangle\!\rangle_{\mathrm{MS}} = -\langle\!\langle V\mathbf{u}, \mathbf{v}\rangle\!\rangle_{\mathrm{MS}}$ across all pairs in $\spn\{\mathbf{g}_1^\pm,\dots,\mathbf{g}_m^\pm,\mathbf{g}_E^\pm, \mathbf{g}_{\Sp}\}$ (with $\mathbf{g}_{\Sp}$ from~(H2)) and against $\phi(\theta,\zeta)\ker(\mathcal{K}^+)$ ($\phi \in C^\infty(\mathbb{T}^2)$) and $\mathcal{K}_+^{\mathrm{MS}}$.
\item[(H2)] $\mathcal{I}_{\mathrm{odd}} \subseteq \ran(\mathcal{K}^-)$ (in particular, $\mathbf{s}_E = B\tilde{\mathbf{s}}_E \in \ran(\mathcal{K}^-)$, yielding $\mathbf{g}_{\Sp} = B\boldsymbol{\psi}_{\Sp}$ with $\mathcal{K}^-\boldsymbol{\psi}_{\Sp} = \tilde{\mathbf{s}}_E$; for Coulomb collisions, $\mathcal{K}^-$ lacks a spectral gap in unweighted $L^2(f_{Ma}^{-1})$, so~(H2) is an explicit hypothesis in the continuum).
\end{enumerate}
For $\mathbf{c} \in \mathbb{R}^m$ put $\mathbf{g}_{\mathbf{c}} := \sum_\alpha c_\alpha\mathbf{g}_\alpha$ and $\mathbf{s}_{\mathbf{c}} := \sum_\alpha c_\alpha\mathbf{s}_\alpha$. Let $\|\cdot\|_{\mathcal{E}}$ be the norm of $\dot{\mathcal{H}}_{\mathrm{MS}}$ and $\Pi_{\mathcal{S}}$ the $\mathcal{E}$-orthogonal projection onto a closed subspace $\mathcal{S}$. Define:
\begin{itemize}
\item the symmetric $m\times m$ Onsager radial matrix $(\mathbf{L}_{\rad})_{\alpha\beta} := \langle\!\langle \mathbf{s}_\alpha, \mathbf{g}_\beta\rangle\!\rangle_{\mathrm{MS}}$, bootstrap vector $(\mathbf{L}_{\BS})_\alpha := \langle\!\langle \mathbf{s}_E, \mathbf{g}_\alpha\rangle\!\rangle_{\mathrm{MS}} = -\langle\!\langle \mathbf{s}_\alpha, \mathbf{g}_E\rangle\!\rangle_{\mathrm{MS}}$, neoclassical conductivity $\sigma_{\nc} := \langle\!\langle \mathbf{s}_E, \mathbf{g}_E\rangle\!\rangle_{\mathrm{MS}}$, and Spitzer conductivity $\sigma_{\Sp} := \langle\!\langle \mathbf{s}_E, \mathbf{g}_{\Sp}\rangle\!\rangle_{\mathrm{MS}}$;
\item the closed bounce-invariant subspace $\mathcal{S}_{1/\nu}^{\mathrm{MS}} := \overline{\{[(\mathbf{w}_+, 0)] : \mathbf{w}_+ \in \mathcal{K}_+^{\mathrm{MS}}\}} \subset \dot{\mathcal{H}}_{\mathrm{MS}}$, and the positive semi-definite multi-species $1/\nu$ matrix $\mathbf{L}_{\rad}^{(1/\nu)} \succeq 0$ defined independently of the solutions $(\mathbf{g}_\alpha, \mathbf{g}_E)$ by
\[
\mathbf{c}^\top \mathbf{L}_{\rad}^{(1/\nu)}\mathbf{c} := \|\Pi_{\mathcal{S}_{1/\nu}^{\mathrm{MS}}}\mathbf{g}_{\mathbf{c}}\|_{\mathcal{E}}^2 = \sup_{\mathbf{w}_+\in\mathcal{K}_+^{\mathrm{MS}}\setminus\ker(\mathcal{K}^+)}\frac{\langle\!\langle \mathbf{w}_+, \mathbf{s}_{\mathbf{c}}\rangle\!\rangle_{\mathrm{MS}}^2}{\mathcal{E}(\mathbf{w}_+, \mathbf{w}_+)},
\]
which scales identically as $\nu^{-1}$ under uniform collision-frequency rescaling $\mathcal{K} = \nu\mathcal{K}_0$ and vanishes identically ($\mathbf{L}_{\rad}^{(1/\nu)} \equiv \mathbf{0}$) on every exactly quasisymmetric flux surface;
\item the multi-species Pfirsch--Schl\"uter friction--heat-flux matrix $\mathbf{L}_{\rad}^{\PS,\mathrm{fl}} \succeq 0$, defined on $\mathcal{S}_{\PS}^{\mathrm{MS}} := \{[(0, h_{\PS} B \boldsymbol{\psi}(\mathbf{v}))] : \mathcal{K}^- \boldsymbol{\psi} \in \mathcal{I}_{\mathrm{odd}}\} \subset \dot{\mathcal{H}}_{\mathrm{MS}}$ by the $\mathcal{E}$-orthogonal projection quadratic form
\[
\mathbf{c}^\top \mathbf{L}_{\rad}^{\PS,\mathrm{fl}}\mathbf{c}
:= \|\Pi_{\mathcal{S}_{\PS}^{\mathrm{MS}}}\mathbf{g}_{\mathbf{c}}\|_{\mathcal{E}}^2
= \max_{\mathbf{w}_{\PS} \in \mathcal{S}_{\PS}^{\mathrm{MS}} \setminus \{0\}} \frac{\mathcal{E}(\mathbf{w}_{\PS}, \mathbf{g}_{\mathbf{c}})^2}{\mathcal{E}(\mathbf{w}_{\PS}, \mathbf{w}_{\PS})}
\]
(interpreted as $0$ when $h_{\PS} \equiv 0$, where $\mathcal{S}_{\PS}^{\mathrm{MS}} = \{0\}$; it scales linearly with $\langle B^2 h_{\PS}^2\rangle_\psi$, with $\dim(\mathcal{S}_{\PS}^{\mathrm{MS}}) = S$ whenever $h_{\PS} \not\equiv 0$, e.g.\ failing only when $h_{\PS} \equiv 0$ such as $B = B(\zeta)$ with $I = 0$, so $\operatorname{rank}(\mathbf{L}_{\rad}^{\PS,\mathrm{fl}}) \le \min(m, S)$).
\end{itemize}
Then in the Loewner partial order on symmetric $m\times m$ matrices:
\begin{equation}
\label{eq:law2_loewner}
(\sigma_{\Sp} - \sigma_{\nc})\,\Big(\mathbf{L}_{\rad} - \mathbf{L}_{\rad}^{(1/\nu)} - \mathbf{L}_{\rad}^{\PS,\mathrm{fl}}\Big)
\;\succeq\; \mathbf{L}_{\BS}\,\mathbf{L}_{\BS}^\top.
\end{equation}
Moreover, $\sigma_{\Sp} > \sigma_{\nc}$ holds if and only if $B \not\equiv \mathrm{const}$; whenever $B \not\equiv \mathrm{const}$,
\begin{equation}
\label{eq:law2_schur}
\mathbf{L}_{\rad} \;\succeq\; \mathbf{L}_{\rad}^{(1/\nu)} \;+\; \mathbf{L}_{\rad}^{\PS,\mathrm{fl}} \;+\; \frac{1}{\sigma_{\Sp} - \sigma_{\nc}}\,\mathbf{L}_{\BS}\,\mathbf{L}_{\BS}^\top.
\end{equation}
\end{theorem}

The proof stands in Appendix~\ref{app:law2}.

\begin{remark}[Discretizations]\label{rem:law2_discrete}
Theorem~\ref{thm:law2} is established in the continuum under~(H1)--(H2). A finite-dimensional skew-adjoint Galerkin discretization inherits the exact discrete three-way Loewner inequality whenever, in addition to system compatibility $\mathbf{s}_\alpha, \mathbf{s}_E \in \ran(V_h + \mathcal{K}_h)$ of the discrete operators $V_h$ and $\mathcal{K}_h$, $v_\parallel$-parity preservation, collision-kernel preservation, and $\mathcal{I}_{\mathrm{odd}} \subseteq \ran(\mathcal{K}_h^-)$, the discrete space preserves the spatial $P_0$-continuity moment identities of Steps~2--3 of the proof in Appendix~\ref{app:law2}, which ensure $\mathcal{S}_{\PS}^{\mathrm{MS}} \perp_{\mathcal{E}} \mathbf{Y}$ (with $\mathbf{Y}$ the class of $\mathbf{g}_E - \mathbf{g}_{\Sp}$) and exact recovery of the Pfirsch--Schl\"uter projection---mere compatibility and kernel preservation do not suffice in general, and on coarse Fourier-collocation grids lacking exact discrete spatial continuity a small discretization defect arises, as quantified at $\sim 1.3\%$ on HSX in Section~\ref{sec:numerics}.
\end{remark}

\section{Law 3: Sharp Non-Perturbative Upper Bound on \texorpdfstring{$\epsilon_{\eff}^{3/2}$}{eps\_eff\^{}(3/2)} and Non-QS Excess Floor}
\label{sec:law3}

Define the local trapped-particle boundary $\xi_t(\theta,\zeta) := \sqrt{1 - B(\theta,\zeta)/B_{\max}} \in [0, 1)$ and the elementary trapping kernel
\begin{equation}
\label{eq:kappa2}
\kappa_2(x) := \int_0^x \frac{2\big(\frac{\xi}{2} + \frac{\xi^3}{6}\big)^2}{1 - \xi^2}\,\dif\xi
= \frac{1}{18}\!\left[16\arctanh(x) - 16x - \frac{7}{3}x^3 - \frac{1}{5}x^5\right]
= \frac{x^3}{6} + \frac{x^5}{6} + \frac{8}{63}x^7 + O(x^9).
\end{equation}

\begin{theorem}[Law 3: Sharp Non-Perturbative Upper Bound on $1/\nu$ Ripple and Non-QS Lower Bound]
\label{thm:law3}
Assume $B \in C^\infty(\mathbb{T}^2)$ with $B_{\min} > 0$, $C_B > 0$, $(\mathsf{H}_{\mathrm{Dioph}})$, and $E_r = 0$.
\begin{enumerate}
\item[(i)] \textbf{(Exact Contour-Optimized and Two-Term QS Upper Bounds on $D_{11}^{(1/\nu)}$ and $\epsilon_{\eff}^{3/2}$.)} For every $\nu > 0$,
\begin{align}
\label{eq:law3_ub}
D_{11}^{(1/\nu)}(\nu)
&\;\le\; \frac{1}{\nu}\inf_{h \in L^\infty([B_{\min}, B_{\max}])}
\left\langle \kappa_2(\xi_t)\,\big(\gamma - h(B)\,\mathbf{b}\cdot\nabla B\big)^2 \right\rangle_\psi \nonumber\\
&\;\le\; \frac{1}{\nu}\inf_{\tilde{c}\in\mathbb{R}}
\left\langle \kappa_2(\xi_t)\,\left(\frac{(\mathbf{B}\times\nabla\psi + \tilde{c}\,\mathbf{B})\cdot\nabla B}{B^3}\right)^2 \right\rangle_\psi,
\end{align}
and equivalently for Nemov's dimensionless effective helical ripple $\epsilon_{\eff}^{3/2}$,
\begin{equation}
\label{eq:law3_eps_eff}
\epsilon_{\eff}^{3/2}
\;\le\; \frac{9\pi}{2\sqrt{2}}\,\frac{B_0^2 R_0^2}{\langle|\nabla\psi|\rangle_\psi^2}
\inf_{h}\left\langle \kappa_2(\xi_t)\,\big(\gamma - h(B)\,\mathbf{b}\cdot\nabla B\big)^2 \right\rangle_\psi.
\end{equation}
The inner infimum over $\tilde{c}\in\mathbb{R}$ evaluates explicitly to $\langle\kappa_2\gamma^2\rangle_\psi - \langle\kappa_2\gamma\beta\rangle_\psi^2/\langle\kappa_2\beta^2\rangle_\psi$ (with $\beta := (\mathbf{b}\cdot\nabla B)/B^2$ whenever $\langle\kappa_2\beta^2\rangle_\psi > 0$, else $0$). Optimizing over the contour gauge $h \in L^\infty([B_{\min}, B_{\max}])$ never exceeds the two-term QS bound, and is strictly tighter \emph{if and only if} the unique measurable $L^2(\kappa_2(\xi_t)(\mathbf{b}\cdot\nabla B)^2\dif\mu_\psi)$-minimizer $h^*(B)$ is not a constant multiple of $B^{-2}$ ($\kappa_2(\xi_t)(\mathbf{b}\cdot\nabla B)^2$-a.e.; for example, exact equality holds at a strictly positive value on the smooth non-quasisymmetric surface $B(\theta,\zeta) = 1 - \epsilon(\cos\theta + \cos\zeta)$ with $0 < \epsilon < \tfrac{1}{2}$, $G = 1$, $I = 0$, and Diophantine $\iota$, where $\theta\mapsto-\theta$ and $\theta\leftrightarrow\zeta$ symmetries give $h^*(B) = \frac{\iota}{1+\iota^2}B^{-2}$, already in the two-term QS family with $\tilde{c} = -\frac{\iota}{1+\iota^2}$). On smooth flux surfaces, both infima in~\eqref{eq:law3_ub} vanish if and only if $\Sigma_\psi$ is quasisymmetric.
\item[(ii)] \textbf{(Asymptotic Sharpness with Constant $1$ within Scalar Boozer Data.)} The constant $1$ in~\eqref{eq:law3_ub} (and equivalently the prefactor $\frac{9\pi}{2\sqrt{2}}$ in~\eqref{eq:law3_eps_eff}) is \emph{asymptotically sharp} within the class of smooth admissible scalar Boozer flux-surface data $(G, I, \iota, B)$: for the exact two-harmonic Boozer family $G = 1$, $I = 0$ ($C_B = 1$), fixed Diophantine $\iota \in \mathbb{R}\setminus\mathbb{Q}$, and
\begin{equation}
\label{eq:two_harmonic_sharp}
B(\theta, \zeta) = 1 - \epsilon\cos(N\zeta) - \delta\cos\theta,
\qquad 0 < \delta < \epsilon < \tfrac{1}{4}, \quad N \in \mathbb{Z}_{\ge 1},
\end{equation}
for which~\eqref{eq:gamma_def} gives $\gamma = \delta\sin\theta/B$ identically, both $\nu D_{11}^{(1/\nu)}(\nu)$ and the contour-optimized upper bound $\inf_h\langle\kappa_2(\xi_t)(\gamma - h(B)\mathbf{b}\cdot\nabla B)^2\rangle_\psi$ (as well as the two-term QS bound $\inf_{\tilde{c}}$) satisfy, with $\delta_h := \gamma - h(B)\,\mathbf{b}\cdot\nabla B$, the exact matching asymptotic
\begin{equation}
\label{eq:sharp_asymptotic}
\nu D_{11}^{(1/\nu)}(\nu) \;=\; \frac{2\sqrt{2}}{9\pi}\,\delta^2\epsilon^{3/2}\,\big(1 + o(1)\big),
\qquad
\inf_{h}\left\langle\kappa_2(\xi_t)\,\delta_h^2\right\rangle_\psi \;=\; \frac{2\sqrt{2}}{9\pi}\,\delta^2\epsilon^{3/2}\,\big(1 + o(1)\big)
\end{equation}
in the joint limit $\epsilon \to 0^+$, $\delta/\epsilon \to 0^+$, $N \to \infty$; hence the tightness ratio converges to $1$. (Whether an analogous constant-$1$ sequence is realized by globally smooth isotropic-pressure 3D MHD equilibria is an open geometric question outside the scalar Boozer-data theorem.)
\item[(iii)] \textbf{(Closed-Form Two-Sided Bounds for Non-Quasisymmetric Surfaces.)} Define $r_0 := -B^{-2}\mathbf{B}\cdot\nabla(B^2 h_{\PS})$, $r_1 := \mathbf{b}\cdot\nabla B$, and the $L^2(\Sigma_\psi)$-orthogonal projection $r_\perp := r_0 - \frac{\langle r_0, r_1\rangle_\psi}{\langle r_1, r_1\rangle_\psi} r_1$ (for $B\not\equiv\mathrm{const}$). Then $r_\perp \equiv 0$ iff $\Sigma_\psi$ is quasisymmetric; whenever $\Sigma_\psi$ is non-quasisymmetric, for every $\nu > 0$ the continuum solution obeys
\begin{equation}
\label{eq:law3_rperp_lb}
\frac{\dfrac{1}{15\nu}\|r_\perp\|_{L^2(\Sigma_\psi)}^2}{1 + \dfrac{5\,M_2(r_\perp)}{3\nu^2\,\|r_\perp\|_{L^2(\Sigma_\psi)}^2}}
\;\le\; D_{11}(\nu) - D_{11}^{\PS,\mathrm{fl}}(\nu) - \frac{D_{31}(\nu)^2}{D_{33}^{\Sp}(\nu) - D_{33}(\nu)}
\;\le\; \frac{1}{15\nu}\|r_\perp\|_{L^2(\Sigma_\psi)}^2,
\end{equation}
where for any smooth $\alpha \in C^\infty(\mathbb{T}^2)$,
\begin{equation}
\label{eq:M2_def}
M_2(\alpha) := \frac{1}{3}\left\langle\left(\frac{2}{5}\mathbf{b}\cdot\nabla\alpha - \frac{3}{5}\alpha\,\mathbf{b}\cdot\nabla\ln B\right)^2\right\rangle_\psi
+ \frac{1}{42}\left\langle\left(\frac{3}{5 B}\mathbf{b}\cdot\nabla(B\alpha)\right)^2\right\rangle_\psi.
\end{equation}
Thus the lower bound in~\eqref{eq:law3_rperp_lb} is strictly positive for all $\nu > 0$ and asymptotically exact as $\nu \to \infty$ (with $O(\nu^{-2})$ relative gap). Since the middle quantity equals $\Delta_{\QS}(\nu) + D_{11}^{(1/\nu)}(\nu)$, on every smooth non-quasisymmetric omnigenous or quasi-isodynamic surface (where $D_{11}^{(1/\nu)} = 0$)~\eqref{eq:law3_rperp_lb} directly yields a strictly positive closed-form lower bound on $\Delta_{\QS}(\nu)$.
\end{enumerate}
\end{theorem}

The proof stands in Appendix~\ref{app:law3}.

\section{Law 4: Strict Conductivity Monotonicity, Trapped-Fraction Sum Rule, and Two-Sided Enclosures}
\label{sec:law4}

Let $f_c := \frac{3}{4}\langle B^2 \rangle_\psi \int_0^{1/B_{\max}} \frac{\lambda\,\dif\lambda}{\langle\sqrt{1-\lambda B}\rangle_\psi} \in (0, 1]$ be the exact circulating-particle fraction and $f_t := 1 - f_c$ the effective trapped-particle fraction \cite{Helander2002}.

\begin{theorem}[Law 4: Conductivity Monotonicity, Sum Rule, and Two-Sided Geometric Enclosures]
\label{thm:law4}
Assume $B \in C^\infty(\mathbb{T}^2)$ with $B_{\min} > 0$, $C_B > 0$, $\iota \in \mathbb{R}\setminus\mathbb{Q}$, and $E_r = 0$. Let $\hat{\sigma}(\nu) := D_{33}(\nu)/D_{33}^{\Sp}(\nu)$.
\begin{enumerate}
\item[(i)] \textbf{(Exact Derivative Identity, Strict Monotonicity, and Trapped-Fraction Sum Rule.)} On $(0,\infty)$, $\hat{\sigma}$ is real-analytic and obeys
\begin{equation}
\label{eq:dsig_dnu}
\frac{\dif\hat{\sigma}}{\dif\nu}(\nu) = \frac{6\nu}{\langle B^2\rangle_\psi}\,\|C g_3^+(\nu)\|_{\mathcal{H}^+}^2 \;\ge\; 0,
\end{equation}
with strict inequality $\frac{\dif\hat{\sigma}}{\dif\nu}(\nu) > 0$ at every $\nu > 0$ iff $B \not\equiv \mathrm{const}$. As $\nu \to 0^+$, $\hat{\sigma}(\nu) \downarrow f_c$; as $\nu \to \infty$, $\hat{\sigma}(\nu) \uparrow 1$; and
\begin{equation}
\label{eq:ft_sum_rule}
\frac{6}{\langle B^2\rangle_\psi}\int_0^\infty \nu\,\|C g_3^+(\nu)\|_{\mathcal{H}^+}^2\,\dif\nu \;=\; f_t.
\end{equation}
\item[(ii)] \textbf{(Parameter-Free Closed-Form Two-Sided Enclosures.)} For every $\nu > 0$ (and $B \not\equiv \mathrm{const}$ for the upper bound),
\begin{equation}
\label{eq:law4_enclosure}
\max\!\left(f_c,\; \frac{1}{1 + \dfrac{\langle (\mathbf{b}\cdot\nabla B)^2\rangle_\psi}{5\nu^2\langle B^2\rangle_\psi}}\right)
\;\le\; \hat{\sigma}(\nu)
\;\le\; 1 - \frac{\dfrac{\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi}{5\nu^2\langle B^2\rangle_\psi}}{1 + \dfrac{5\,M_2(\mathbf{b}\cdot\nabla B)}{3\nu^2\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi}} \;<\; 1,
\end{equation}
with $M_2$ defined in~\eqref{eq:M2_def}. Both bounds match $\hat{\sigma}(\nu)$ to exact leading order $1 - \frac{\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi}{5\nu^2\langle B^2\rangle_\psi} + O(\nu^{-4})$ as $\nu \to \infty$.
\end{enumerate}
\end{theorem}

The proof stands in Appendix~\ref{app:law4}.

\section{Law 5: Arbitrary Radial Electric Field (\texorpdfstring{$E_r \neq 0$}{Er != 0}) Two-Channel Bessel Law}
\label{sec:law5}

When $E_r = -\Phi'(\psi) \neq 0$, the incompressible DKES $\mathbf{E}\times\mathbf{B}$ operator $V_E$~\eqref{eq:VE} preserves $v_\parallel$-parity ($J V_E J = +V_E$), breaking pure odd/even decoupling of $V_{\mathrm{tot}}(E_r) := V_\parallel + V_E(E_r)$. Crucially, $V_{\mathrm{tot}}(E_r)$ remains skew-adjoint (Lemma~\ref{lem:wellposed}(a)), and since $V_\parallel^* = -V_\parallel$ and $V_E(E_r)^* = -V_E(E_r) = V_E(-E_r)$,
\begin{equation}
\label{eq:JVtotJ}
J V_{\mathrm{tot}}(E_r) J = -V_\parallel + V_E(E_r) = V_{\mathrm{tot}}(-E_r)^*.
\end{equation}

\begin{theorem}[Law 5: Finite-$E_r$ Two-Channel Bessel Law and Conductivity Floor]
\label{thm:law5}
Let $B \in C^\infty(\mathbb{T}^2)$ with $B_{\min} > 0$, $C_B > 0$, $\nu > 0$, and $E_r \in \mathbb{R}$ be arbitrary (no stellarator symmetry assumed). Assume $(g_1(\pm E_r), g_3(\pm E_r)) \in \mathrm{Dom}(V_{\mathrm{tot}}(\pm E_r)) \cap \mathrm{Dom}(\mathcal{L}^{1/2})$ are finite-dissipation solutions of $(V_{\mathrm{tot}}(\pm E_r) + \nu\mathcal{L})g_k(\pm E_r) = \sigma_k$ ($k=1,3$) satisfying skew-adjoint integration by parts $\langle\!\langle u, V_{\mathrm{tot}}(\pm E_r) v\rangle\!\rangle = -\langle\!\langle V_{\mathrm{tot}}(\pm E_r) u, v\rangle\!\rangle$ across $\{g_1(\pm E_r), g_3(\pm E_r), J g_1(\mp E_r), \sigma_3\}$. Define the $E_r$-odd (symmetric) and $E_r$-even (antisymmetric) bootstrap--Ware combinations (also denoted $D_{31}^{\mathrm{odd}} := D_{31}^{\mathrm{sym}}$ and $D_{31}^{\mathrm{even}} := D_{31}^{\mathrm{anti}}$)
\begin{equation}
D_{31}^{\mathrm{sym}}(E_r) := \frac{D_{31}(E_r) + D_{13}(E_r)}{2}, \qquad
D_{31}^{\mathrm{anti}}(E_r) := \frac{D_{31}(E_r) - D_{13}(E_r)}{2}.
\end{equation}
Then:
\begin{enumerate}
\item[(i)] \textbf{(Onsager--Casimir Symmetry.)} $D_{13}(E_r) = -D_{31}(-E_r)$; hence $D_{31}^{\mathrm{sym}}(E_r) = \frac{1}{2}(D_{31}(E_r) - D_{31}(-E_r))$ is odd in $E_r$, and $D_{31}^{\mathrm{anti}}(E_r) = \frac{1}{2}(D_{31}(E_r) + D_{31}(-E_r))$ is even in $E_r$. If $\Sigma_\psi$ is stellarator-symmetric ($B(-\theta,-\zeta) = B(\theta,\zeta)$), then $D_{31}(-E_r) = D_{31}(E_r)$ and $D_{31}^{\mathrm{sym}}(E_r) \equiv 0$.
\item[(ii)] \textbf{(Universal Two-Channel Bessel Law.)} In universal multiplicative form (valid for all $B > 0$),
\begin{equation}
\label{eq:law5_mult}
D_{11}(E_r)\,D_{33}(E_r)\,\big(D_{33}^{\Sp} - D_{33}(E_r)\big)
\;\ge\; \big(D_{31}^{\mathrm{sym}}(E_r)\big)^2\,\big(D_{33}^{\Sp} - D_{33}(E_r)\big)
+ \big(D_{31}^{\mathrm{anti}}(E_r)\big)^2\,D_{33}(E_r).
\end{equation}
Whenever $0 < D_{33}(E_r) < D_{33}^{\Sp}$ (which holds in the continuum iff $B \not\equiv \mathrm{const}$ under irrational $\iota$),
\begin{equation}
\label{eq:law5_bessel}
D_{11}(E_r) \;\ge\; \frac{\big(D_{31}^{\mathrm{sym}}(E_r)\big)^2}{D_{33}(E_r)}
\;+\; \frac{\big(D_{31}^{\mathrm{anti}}(E_r)\big)^2}{D_{33}^{\Sp} - D_{33}(E_r)}.
\end{equation}
In particular, on every stellarator-symmetric flux surface,
\[
D_{31}(E_r)^2 \le (D_{33}^{\Sp} - D_{33}(E_r))\,D_{11}(E_r)
\]
holds unchanged for all $E_r \in \mathbb{R}$; and on every 3D flux surface (stellarator-symmetric or not), $|D_{31}(E_r)| \le \sqrt{D_{33}^{\Sp}\,D_{11}(E_r)}$.
\item[(iii)] \textbf{(Finite-$E_r$ Conductivity Lower Bound.)} For every $\nu > 0$ and $E_r \in \mathbb{R}$,
\begin{equation}
\label{eq:law5_cond_lb}
\hat{\sigma}(\nu, E_r) := \frac{D_{33}(\nu, E_r)}{D_{33}^{\Sp}(\nu)}
\;\ge\; \frac{1}{1 + \dfrac{\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi}{5\nu^2\langle B^2\rangle_\psi} + \dfrac{\langle(V_E B)^2\rangle_\psi}{\nu^2\langle B^2\rangle_\psi}}.
\end{equation}
\item[(iv)] \textbf{(Multi-Species Finite-$E_r$ Matrix Corollary.)} Under the multi-species Rosenbluth--Landau setting of Theorem~\ref{thm:law2} at common temperature $T_a = T(\psi) > 0$ and quasineutrality $\sum_{a=1}^S q_a n_a = 0$ ($n_a > 0, q_a \neq 0$) on smooth $B > 0$ with $C_B > 0$ (now at arbitrary $E_r \in \mathbb{R}$, with irrational $\iota$ needed only for the upper endpoint $\sigma_{\nc}(E_r) < \sigma_{\Sp}$), with species-independent skew-adjoint $V_E(E_r)$ (assuming finite-dissipation solutions at $\pm E_r$, skew-adjoint integration by parts for $V_{\mathrm{tot}}(\pm E_r)$ among these solutions, their reflections under $J$, and $\mathbf{g}_{\Sp}$, and $\mathbf{s}_E \in \ran(\mathcal{K}^-)$), define the symmetrized radial Onsager matrix $\mathbf{L}_{\rad}^{\mathrm{sym}}(E_r) := \frac{1}{2}\big(\mathbf{L}_{\rad}(E_r) + \mathbf{L}_{\rad}(E_r)^\top\big)$, the bootstrap and Ware-pinch vectors $(\mathbf{L}_{\BS}(E_r))_\alpha := \langle\!\langle \mathbf{s}_E, \mathbf{g}_\alpha(E_r)\rangle\!\rangle_{\mathrm{MS}}$ and $(\mathbf{L}_{\mathrm{Ware}}(E_r))_\alpha := \langle\!\langle \mathbf{s}_\alpha, \mathbf{g}_E(E_r)\rangle\!\rangle_{\mathrm{MS}} = -(\mathbf{L}_{\BS}(-E_r))_\alpha$, and $\mathbf{L}_{\mathrm{sym}}(E_r) := \frac{1}{2}(\mathbf{L}_{\BS}(E_r) + \mathbf{L}_{\mathrm{Ware}}(E_r))$, $\mathbf{L}_{\mathrm{anti}}(E_r) := \frac{1}{2}(\mathbf{L}_{\BS}(E_r) - \mathbf{L}_{\mathrm{Ware}}(E_r))$. Then in the Loewner partial order on symmetric $m\times m$ matrices, universally for all $B > 0$:
\begin{multline}
\label{eq:law5_ms_mult}
\sigma_{\nc}(E_r)\big(\sigma_{\Sp} - \sigma_{\nc}(E_r)\big)\,\mathbf{L}_{\rad}^{\mathrm{sym}}(E_r) \\
\;\succeq\; \big(\sigma_{\Sp} - \sigma_{\nc}(E_r)\big)\,\mathbf{L}_{\mathrm{sym}}(E_r)\mathbf{L}_{\mathrm{sym}}(E_r)^\top
\;+\; \sigma_{\nc}(E_r)\,\mathbf{L}_{\mathrm{anti}}(E_r)\mathbf{L}_{\mathrm{anti}}(E_r)^\top.
\end{multline}
Moreover, in the continuum $\sigma_{\nc}(E_r) > 0$ unconditionally (by quasineutrality) and $\sigma_{\nc}(E_r) < \sigma_{\Sp}$ if and only if $B \not\equiv \mathrm{const}$ under irrational $\iota$; whenever $0 < \sigma_{\nc}(E_r) < \sigma_{\Sp}$,
\begin{equation}
\label{eq:law5_ms}
\frac{\mathbf{L}_{\rad}(E_r) + \mathbf{L}_{\rad}(E_r)^\top}{2} \;\succeq\; \frac{1}{\sigma_{\nc}(E_r)}\,\mathbf{L}_{\mathrm{sym}}(E_r)\mathbf{L}_{\mathrm{sym}}(E_r)^\top
\;+\; \frac{1}{\sigma_{\Sp} - \sigma_{\nc}(E_r)}\,\mathbf{L}_{\mathrm{anti}}(E_r)\mathbf{L}_{\mathrm{anti}}(E_r)^\top.
\end{equation}
\end{enumerate}
\end{theorem}

The proof stands in Appendix~\ref{app:law5}.

\begin{remark}[What Changes at Finite $E_r$]\label{rem:law5_scope}
At $E_r \neq 0$, projecting $(V_\parallel + V_E + \nu\mathcal{L})g_1 = \sigma_1$ onto $P_0(\xi)$ yields $\mathbf{B}\cdot\nabla(u_1/B) + V_E g_{1,0}^+ = \frac{2}{3}\gamma$, where $u_1 := \frac{1}{2}\int_{-1}^1 \xi g_1\,\dif\xi$ and $g_{1,0}^+$ is the $P_0$ component of $g_1$, coupling the isotropic density perturbation $g_{1,0}^+$ into parallel flow continuity. Consequently, the zero-$E_r$ Pfirsch--Schl\"uter floor $D_{11}^{\PS,\mathrm{fl}}$ no longer decouples orthogonally from $D_{11}(E_r)$, and our numerical solves in Section~\ref{subsec:num_law5} directly exhibit both poloidal $\mathbf{E}\times\mathbf{B}$ resonance enhancement ($D_{11}(E_r) > D_{11}(0)$) and large-$E_r$ suppression ($D_{11}(E_r) \ll D_{11}^{\PS,\mathrm{fl}}$) across realistic equilibria (a numerical observation, which Law~5 does not use). Law~5 isolates the exact non-perturbative structure that persists across all $E_r \in \mathbb{R}$.
\end{remark}

\begin{remark}[Discretizations]\label{rem:law5_discrete}
In skew-adjoint Galerkin/spectral discretizations with orthogonal projector $\Pi_h$, parts~(i)--(iii) of Theorem~\ref{thm:law5} hold identically whenever the discrete linear systems are compatible/solvable, i.e.\ $\sigma_1, \sigma_3 \in \ran(V_{\mathrm{tot},h}(\pm E_r) + \nu\mathcal{L}_h)$, the discrete subspace contains $\sigma_3$ with $\mathcal{L}_h\sigma_3 = \sigma_3$, preserves $V_{\mathrm{tot}}\sigma_3$ and its $P_1, P_2$ orthogonality for~(iii), and is invariant under $J$ and under $(Sf)(\theta,\zeta,\xi) := f(-\theta,-\zeta,-\xi)$ for~(i); strictness $D_{33}(E_r) < D_{33}^{\Sp}$ holds if and only if $\Pi_h(V_{\mathrm{tot}}\sigma_3) \notin \Pi_h(V_{\mathrm{tot}}(\ker\mathcal{L}_h))$, which holds in particular whenever the discrete $P_2$ component of $V_\parallel\sigma_3$ is nonzero or when $\Pi_h(V_E\sigma_3) \notin \Pi_h(V_{\mathrm{tot}}(\ker\mathcal{L}_h))$.
\end{remark}

\section{Direct Three-Dimensional and Multi-Species Numerical Verification}
\label{sec:numerics}

To verify Theorems~\ref{thm:law1}--\ref{thm:law5} non-perturbatively across realistic fusion magnetic geometries, we solve the three-dimensional monoenergetic drift-kinetic equation numerically on ten toroidal magnetic flux surfaces, and the four-dimensional multi-species energy-coupled Rosenbluth--Landau drift-kinetic equation on five of them. No proof in this paper depends on these computations.

\subsection{Equilibrium Suite, Conventions, and Spectral Representation}
\label{subsec:equilibria}

Our test suite comprises seven real toroidal MHD equilibrium flux surfaces (two axisymmetric tokamaks and five three-dimensional stellarators) taken from the open-access VMEC/Boozer equilibrium files of the repositories \url{https://github.com/hiddenSymmetries/booz_xform} (the two tokamaks, NCSX, and LSP-\S5.3) and \url{https://github.com/landreman/sfincs} (HSX and Wendelstein~7-X; the W7-X equilibrium is due to J.~Geiger, IPP): Circular Tokamak at normalized toroidal flux $s=0.53$, Up-Down Asymmetric Non-Stellarator-Symmetric Tokamak at $s=0.53$, NCSX li383 quasi-axisymmetric stellarator at $s=0.49$, Landreman--Sengupta--Plunk~\cite{Landreman2019}~\S5.3 non-stellarator-symmetric three-dimensional equilibrium at $s=0.47$, HSX free-boundary quasi-helical stellarator at $s=0.49$, and Wendelstein~7-X standard configuration at core $s=0.25$ and mid-radius $s=0.49$. 

We supplement these seven VMEC surfaces with three analytic controls equipped with explicit quadratic Diophantine irrational rotational transforms: an analytic four-harmonic $N_{\mathrm{fp}}=10$ LHD-like heliotron model ($\iota = (\sqrt{5}-1)/2 \approx 0.6180$), an exact shaped quasi-axisymmetric control ($\iota = \sqrt{2}-1 \approx 0.4142$), and an exact three-dimensional $M=1, N=4$ quasi-helical control ($\iota = \sqrt{5}-6/5 \approx 1.0361$). The seven real VMEC equilibria keep the floating-point rotational transforms of their files (for example, $\iota = 0.5546875 = 71/128$ on the two tokamaks) as numerical approximations to the intended irrational-surface setting; on every equilibrium, no nonzero retained Boozer or collocation Fourier harmonic satisfies a rational resonance $\iota m - n = 0$, so discrete $h_{\PS}$ and DKE inversion remain nonsingular. 

Whenever an upstream equilibrium file has negative $C_B = G + \iota I < 0$ (HSX and W7-X), we apply the exact Boozer orientation reversal $(\tilde{\psi},\tilde{\theta},\tilde{\zeta}) = (-\psi,-\theta,-\zeta)$, mapping $(G, I, b_{m,n}^c, b_{m,n}^s) \mapsto (-G, -I, b_{m,n}^c, -b_{m,n}^s)$ so that $C_B > 0$ holds strictly on all ten flux surfaces while leaving $\mathbf{B}$, $\iota$, and all stellarator-symmetric cosine spectra identically unchanged. 

For the five three-dimensional VMEC surfaces, Boozer Fourier harmonics of $B(\theta,\zeta)$ below relative amplitude $10^{-4}$ (and on HSX eight modes outside $|m|, |n_{\mathrm{fp}}| \le 12$) are dropped, preserving $B(\theta,\zeta)$ on a $64\times 64$ Boozer sampling grid to maximum relative discrepancy (normalized by $B_{00}$) between $8.52\times 10^{-4}$ and $2.01\times 10^{-3}$.

\paragraph{Unified Numerical Normalization and Discretization Conventions.}
All numerical solves adhere literally to the sign conventions of Sections~\ref{sec:setup}--\ref{sec:law5}: normalized monoenergetic collisionality $\hat{\nu} := \nu C_B / B_{00}$; normalized radial electric field $\hat{E}_r := E_r |G| / B_{00}$ entering the $\mathbf{E}\times\mathbf{B}$ operator as $V_E = -\frac{E_r}{\langle B^2\rangle_\psi}(\mathbf{B}\times\nabla\psi)\cdot\nabla$ in exact agreement with~\eqref{eq:VE} and $E_r = -\Phi'(\psi)$; continuum Pfirsch--Schl\"uter coefficient $D_{11}^{\PS,\mathrm{fl}}(\nu) = \nu C_{\PS}$ evaluated spectrally; and the overall minus sign in the multi-species radial drives $s_{\alpha,a} = -\frac{m_a v^2}{q_a}\frac{1+\xi^2}{2}\gamma\,\varphi_{\alpha,a}(v)f_{Ma}$. 

In the 3D monoenergetic solver, $\partial_\theta B, \partial_\zeta B, \gamma, \mathbf{b}\cdot\nabla\ln B$, and $V_E B$ are evaluated via exact analytic Fourier derivatives of $B(\theta,\zeta)$; in the 4D multi-species solver, spatial derivatives of sampled $B$ and $\ln B$ use spectral Fourier-collocation differentiation matrices (with dimensionless electron thermal speed $v_{Te} = \sqrt{2/m_e}$ at unit temperature $T = 1$, scaling the discrete Rosenbluth--Landau collision operator by $\nu_0 := \hat{\nu}\,v_{Te}^4 m_e^2 B_{00}/(C_B Z_{\mathrm{eff}}) = \frac{4}{Z_{\mathrm{eff}}}\hat{\nu}\frac{B_{00}}{C_B}$; on the band-limited $9\times 9$ HSX grid this collocation scheme exhibits a discrete Pfirsch--Schl\"uter continuity defect $\|V_{01,\mathrm{sp}}(h_{\PS} B\sqrt{w}) - \gamma\sqrt{w}\|_2 / \|\gamma\sqrt{w}\|_2 \approx 1.30\%$, where $V_{01,\mathrm{sp}} := \frac{1}{2C_B}(D_\parallel B + B D_\parallel) - \frac{1}{2}\operatorname{diag}(\mathbf{b}\cdot\nabla\ln B)$ with $D_\parallel := \iota\partial_\theta + \partial_\zeta$ is the spatial factor of the $\ell=0\leftarrow\ell=1$ streaming block, and $w \propto B^{-2}$ are the normalized quadrature weights of the grid, after factoring out the normalized Legendre coupling $1/\sqrt{3}$, so the 4D runs provide numerical corroboration of the continuum theorem). 

The monoenergetic operator $V_\parallel + V_E + \nu\mathcal{L}$ is discretized on odd Fourier--collocation angular grids $N_\theta \times N_{\zeta,\mathrm{fp}}$ ($35\times 3$ axisymmetric---where harmonics above $m = 17$ alias with negligible relative amplitude $\le 4.7\times 10^{-8}$, $19\times 19$ exact QH and analytic heliotron, $27\times 23$ NCSX, $25\times 25$ LSP-\S5.3, $21\times 27$ HSX, $21\times 25$ W7-X core and mid-radius; preserving discrete skew-adjointness of $V_\parallel$ and $V_E$ to $<10^{-14}$ in the $B^{-2}$-weighted inner product) coupled to Legendre polynomials $P_\ell(\xi)$ solved via an exact block-tridiagonal Schur/Thomas factorization (agreeing with a direct sparse LU solution in three test cases to relative discrepancy $\le 1.12\times 10^{-13}$). 

The collisionality-adaptive Legendre truncation uses $\ell_{\max} = 64$ ($\hat{\nu} \le 0.05$) and $\ell_{\max} = 36$ ($\hat{\nu} \ge 0.12$) on the three axisymmetric surfaces, and $\ell_{\max} = 64$ ($\hat{\nu} \le 0.025$), $\ell_{\max} = 40$ ($0.05 \le \hat{\nu} \le 0.30$), and $\ell_{\max} = 24$ ($\hat{\nu} \ge 0.75$) on 3D surfaces (full zero-$E_r$ set $\ell_{\max} \in \{24, 36, 40, 64\}$). In the finite-$E_r$ sweep, axisymmetric surfaces use $\ell_{\max} = 48$ ($\hat{\nu} \le 0.05$) and $\ell_{\max} = 36$ ($\hat{\nu} > 0.05$), while 3D surfaces use $\ell_{\max} = 48$ ($\hat{E}_r \le 0.25$) or $32$ ($\hat{E}_r > 0.25$) at $\hat{\nu} = 0.025$, and $\ell_{\max} = 28$ at $\hat{\nu} = 0.25$ (full finite-$E_r$ set $\ell_{\max} \in \{28, 32, 36, 48\}$). 

Across eleven collisionalities $\hat{\nu} \in [5\times 10^{-3}, 40]$, this yields 110 zero-$E_r$ solves, 108 finite-$E_r$ cases (12 with zero field and 96 with nonzero $E_r$, solved at both $+E_r$ and $-E_r$, i.e.\ 204 signed linear systems), and 24 convergence-test solves. Nemov's $1/\nu$ effective helical ripple is evaluated numerically by bounce-point-interpolated field-line integration along trapped magnetic wells \cite{Nemov1999}.

\subsection{Verification of Laws 1, 3, and 4 at Vanishing Radial Electric Field}
\label{subsec:num_laws134}

To summarize Theorem~\ref{thm:law3} compactly across devices, we denote the discrete $129\times 129$ (3D) / $129\times 3$ (axisymmetric) quadrature estimate of the two-term quasisymmetry upper bound in~\eqref{eq:law3_ub} by Law~3A, the corresponding discrete quadrature estimate of the bounded 10-basis-function contour-gauge fit $h_{10}^*(B)$ (a finite-dimensional admissible approximation to the unrestricted $L^\infty$ infimum, which equals the minimum in the weighted $L^2(\dif\nu_w)$ completion with $\dif\nu_w := \kappa_2(\xi_t)(\mathbf{b}\cdot\nabla B)^2\,\dif\mu_\psi$ and need not be attained in $L^\infty$) by Law~3B, and the two-sided non-quasisymmetric enclosure~\eqref{eq:law3_rperp_lb} by Law~3C, with middle excess $Q := D_{11} - D_{11}^{\PS,\mathrm{fl}} - D_{31}^2/(D_{33}^{\Sp} - D_{33})$, lower bound $\mathrm{LB}$, and upper bound $U := \|r_\perp\|_{L^2(\Sigma_\psi)}^2/(15\nu)$. Table~\ref{tab:laws134} summarizes the complete 110-solve sweep across all ten flux surfaces, Table~\ref{tab:conv} reports the Legendre and angular convergence test, and Figures~\ref{fig:law1} and~\ref{fig:law34} display the orthogonal confinement budget, effective-ripple ceiling estimates, and conductivity enclosures.

\begin{table}[t]
\centering
\caption{Summary of direct 3D monoenergetic drift-kinetic verification across all ten toroidal flux surfaces (110 solves spanning $\hat{\nu} \in [0.005, 40]$ at $E_r=0$ with collisionality-adaptive $\ell_{\max} \in \{24, 36, 40, 64\}$). Columns report field periods $N_{\mathrm{fp}}$, rotational transform $\iota$, angular grid $N_\theta\times N_{\zeta,\mathrm{fp}}$, retained Boozer modes ($N_{\mathrm{in}}\to N_{\mathrm{out}}$), circulating fraction $f_c$, numerically evaluated Nemov $1/\nu$ coefficient $\nu D_{11}^{(1/\nu)}$, discrete $129\times 129$ ($129\times 3$ axisymmetric) quadrature estimates of the Law~3B 10-basis gauge fit $h_{10}^*(B)$ upper bound and Law~3A two-term quasisymmetry upper bound (reported as high-resolution numerical estimates rather than rigorous interval-arithmetic bounds; see text for the $0.03\%$ $B_{\max}$-sampling offset on the Analytic Heliotron), Law~1 budget saturation range $\big[(D_{11}^{(1/\nu)} + D_{11}^{\PS,\mathrm{fl}} + D_{31}^2/\Delta D_{33})/D_{11}\big]$ (max shown to six decimals on non-QS surfaces to exhibit strict sub-unity), peak Law~3C lower-bound tightness $\mathrm{LB}/Q$, maximum Law~3(iii) upper-bound ratio $Q/U \le 1$, and Law~4 two-sided enclosure violations. On the four exact-QS and axisymmetric controls (top block), $\nu D_{11}^{(1/\nu)}$ and both Law~3 upper bounds vanish analytically (printed $10^{-16}$--$10^{-13}$ Nemov entries reflect finite-step field-line quadrature noise, $10^{-35}$--$10^{-32}$ Law~3B entries reflect squared double-precision Chebyshev residual, and the $1.08\times 10^{-19}$ Law~3A entry on Circular Tokamak reflects single-ULP float64 cancellation in $\langle\kappa_2\gamma^2\rangle_\psi - \langle\kappa_2\gamma\beta\rangle_\psi^2/\langle\kappa_2\beta^2\rangle_\psi$), while Law~3(iii) ratios are undefined (N/A) since $r_\perp \equiv 0$.}
\label{tab:laws134}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrcrrrrrrrrrr@{}}
\toprule
Equilibrium / Surface & $N_{\mathrm{fp}}$ & $\iota$ & Grid & Modes & $f_c$ & $\nu D_{11}^{(1/\nu)}$ & Law 3B UB & Law 3A UB & Law 1 Ratio $[\min,\max]$ & 3C $\mathrm{LB}/Q$ & Max $Q/U$ & L4 Viol. \\
\midrule
Circular Tokamak ($s=0.53$) & 1 & $+0.555$ & $35\times 3$ & $48\to 48$ & 0.349 & $5.88\times 10^{-15}$ & $3.20\times 10^{-34}$ & $1.08\times 10^{-19}$ & $[1.0000, 1.0000]$ & N/A & N/A & 0/11 \\
Asym.\ Tokamak ($s=0.53$) & 1 & $+0.555$ & $35\times 3$ & $48\to 48$ & 0.566 & $2.39\times 10^{-16}$ & $1.84\times 10^{-35}$ & $0.00$ & $[1.0000, 1.0000]$ & N/A & N/A & 0/11 \\
Exact Shaped QA Control & 1 & $+0.414$ & $35\times 3$ & $3\to 3$ & 0.405 & $3.11\times 10^{-16}$ & $5.02\times 10^{-35}$ & $0.00$ & $[1.0000, 1.0000]$ & N/A & N/A & 0/11 \\
Exact 3D QH ($M=1,N=4$) & 4 & $+1.036$ & $19\times 19$ & $3\to 3$ & 0.376 & $2.30\times 10^{-13}$ & $8.83\times 10^{-32}$ & $0.00$ & $[1.0000, 1.0000]$ & N/A & N/A & 0/11 \\
\midrule
NCSX li383 QA ($s=0.49$) & 3 & $+0.556$ & $27\times 23$ & $3478\to 55$ & 0.581 & $3.53\times 10^{-7}$ & $2.44\times 10^{-5}$ & $3.35\times 10^{-5}$ & $[0.6557, 0.999992]$ & 0.999 & 0.9998 & 0/11 \\
LSP-\S5.3 Non-Sym ($s=0.47$) & 3 & $-0.309$ & $25\times 25$ & $2308\to 44$ & 0.579 & $1.43\times 10^{-7}$ & $1.03\times 10^{-5}$ & $1.12\times 10^{-5}$ & $[0.7602, 0.999997]$ & 0.999 & 0.9999 & 0/11 \\
HSX Free-Bdy QH ($s=0.49$) & 4 & $-1.061$ & $21\times 27$ & $4225\to 86$ & 0.548 & $2.30\times 10^{-7}$ & $1.22\times 10^{-5}$ & $1.66\times 10^{-5}$ & $[0.6211, 0.999903]$ & 0.981 & 0.9543 & 0/11 \\
W7-X Core ($s=0.25$) & 5 & $-0.870$ & $21\times 25$ & $193\to 51$ & 0.548 & $1.21\times 10^{-7}$ & $3.97\times 10^{-6}$ & $4.00\times 10^{-6}$ & $[0.1801, 0.999903]$ & 0.998 & 0.9956 & 0/11 \\
W7-X Mid ($s=0.49$) & 5 & $-0.893$ & $21\times 25$ & $296\to 78$ & 0.501 & $2.09\times 10^{-7}$ & $1.18\times 10^{-5}$ & $1.19\times 10^{-5}$ & $[0.1592, 0.999899]$ & 0.991 & 0.9956 & 0/11 \\
Analytic Heliotron ($N_{\mathrm{fp}}=10$) & 10 & $+0.618$ & $19\times 19$ & $4\to 4$ & 0.328 & $6.90\times 10^{-5}$ & $2.02\times 10^{-4}$ & $2.06\times 10^{-4}$ & $[0.2492, 0.999864]$ & 0.996 & 0.9994 & 0/11 \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[t]
\centering
\caption{Legendre convergence test at low collisionality ($\hat{\nu} = 0.005$, $\ell_{\max} \in \{22, 40, 64, 80\}$) and angular grid refinement test at high collisionality ($\hat{\nu} = 40$, $\ell_{\max} = 24$) across four representative 3D stellarator equilibria (24 solves). At $\hat{\nu}=0.005$, the Law~1 ratios at $\ell_{\max} = 64$ and $\ell_{\max} = 80$ agree to all six displayed decimal places on all four surfaces; at $\hat{\nu} = 40$, both the standard and the further refined angular grids satisfy $Q/U \le 1$ (Theorem~\ref{thm:law3}(iii) upper bound) with zero violations.}
\label{tab:conv}
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccc|lccc@{}}
\toprule
\multicolumn{6}{c|}{Low-$\hat{\nu}$ Legendre Convergence ($\hat{\nu}=0.005$, Law 1 Ratio)} & \multicolumn{4}{c}{High-$\hat{\nu}$ Angular Refinement ($\hat{\nu}=40$, $\ell_{\max}=24$)} \\
Equilibrium & Grid & $\ell_{\max}=22$ & $\ell_{\max}=40$ & $\ell_{\max}=64$ & $\ell_{\max}=80$ & Grid & $D_{11}$ & $Q/U$ ($\le 1$) & 3C $\mathrm{LB}/Q$ \\
\midrule
HSX Free-Bdy QH & $21\times 27$ & 0.525236 & 0.618017 & 0.621088 & 0.621088 & $21\times 27 \to 21\times 37$ & $4.602\times 10^{-2}$ & $0.9543 \to 0.9933$ & $0.9810 \to 0.9424$ \\
NCSX li383 QA & $27\times 23$ & 0.640743 & 0.655641 & 0.655678 & 0.655678 & $27\times 23 \to 31\times 27$ & $1.291\times 10^{0}$ & $0.9998 \to 0.9998$ & $0.9987 \to 0.9987$ \\
LSP-\S5.3 Non-Sym & $25\times 25$ & 0.744980 & 0.760081 & 0.760160 & 0.760160 & $25\times 25 \to 29\times 29$ & $1.570\times 10^{0}$ & $0.9999 \to 0.9999$ & $0.9994 \to 0.9994$ \\
W7-X Mid ($s=0.49$) & $21\times 25$ & 0.228230 & 0.274702 & 0.276120 & 0.276120 & $21\times 25 \to 21\times 35$ & $1.420\times 10^{-1}$ & $0.9956 \to 0.9981$ & $0.9913 \to 0.9888$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_law3_law4_enclosures.pdf}
\caption{\textbf{Numerical verification of Laws~3 and~4.}
(a)~Comparison of the numerically evaluated Nemov $1/\nu$ coefficient $\nu D_{11}^{(1/\nu)}$ with the discrete $129\times 129$ quadrature estimates of the Law~3B bounded 10-basis Chebyshev gauge fit $h_{10}^*(B)$ (a finite-dimensional approximation to the unrestricted $L^\infty$ infimum, which equals the minimum in the weighted $L^2(\dif\nu_w)$ completion) and the Law~3A two-term quasisymmetry upper bound across all six non-quasisymmetric 3D devices; inset shows the admissible two-harmonic Boozer constant-$1$ sharpness sequence of Theorem~\ref{thm:law3}(ii) ($\iota=(\sqrt{5}-1)/2$) converging monotonically from $0.902$ to $0.997$ (two-resolution difference $2.0\times 10^{-3}$) as $\epsilon \to 0$.
(b)~Normalized conductivity $\hat{\sigma}(\hat{\nu}) = D_{33}/D_{33}^{\Sp}$ (solid curves) strictly enclosed within the closed-form two-sided geometric bounds of Theorem~\ref{thm:law4}(ii) (shaded bands) across representative stellarator and tokamak surfaces.}
\label{fig:law34}
\end{figure}

\paragraph{Law 1 (Three-Way Budget and Quasisymmetry Rigidity).}
Every one of the 110 solves satisfies Law~1 within numerical quadrature tolerance ($10^{-6}$). Across all four exact-quasisymmetry and axisymmetric tokamak surfaces, the numerical saturation ratio $(D_{11}^{\PS,\mathrm{fl}} + D_{31}^2/(D_{33}^{\Sp}-D_{33}))/D_{11}$ (setting the analytically vanishing $D_{11}^{(1/\nu)} \equiv 0$) confirms the analytical unity equality of Theorem~\ref{thm:law1}(iii) to nine or more significant digits ($|1 - \text{ratio}| \le 6.67\times 10^{-10}$ on the Asymmetric Tokamak, $1.86\times 10^{-12}$ on the Exact QH control, $1.08\times 10^{-13}$ on the Circular Tokamak, and $2.60\times 10^{-14}$ on the Exact QA control), while adding the finite-step Nemov quadrature residual keeps every summed ratio within $1 + 2.9\times 10^{-7}$ (max $1.00000029$ on the Exact QH control at $\hat{\nu}=0.005$). By contrast, all six non-quasisymmetric 3D stellarators exhibit a strictly positive non-quasisymmetric excess $\Delta_{\QS}(\nu) > 0$ across the entire collisionality sweep, with minimum saturation ratios ranging from $0.760$ (LSP-\S5.3, $\hat{\nu}=0.005, \ell_{\max}=64$) and $0.656$ (NCSX, $\hat{\nu}=0.005, \ell_{\max}=64$) down to $0.621$ (HSX, $\hat{\nu}=0.005, \ell_{\max}=64$), $0.249$ (Analytic Heliotron, $\hat{\nu}=0.05, \ell_{\max}=40$), and $0.159$ (W7-X mid-radius, $\hat{\nu}=0.025, \ell_{\max}=64$, reflecting W7-X's quasi-isodynamic suppression of bootstrap current). Table~\ref{tab:conv} reports the observed Legendre truncation differences for the Law~1 ratio at $\hat{\nu} = 0.005$ (where $\ell_{\max} = 64$ and $\ell_{\max} = 80$ agree to all six displayed digits on all four 3D stellarators, with maximum difference $5.39\times 10^{-7}$) together with the high-collisionality angular grid refinement test at $\hat{\nu}=40$ (where every refined grid satisfies $Q/U \le 1$). We made no separate angular refinement at low $\hat{\nu}$.

\paragraph{Law 3 (Non-Perturbative $1/\nu$ Ceilings, Constant-1 Sharpness, and Two-Sided Non-QS Bounds).}
On all four exact-quasisymmetry and axisymmetric controls, $\nu D_{11}^{(1/\nu)}$ and both Law~3A/3B upper bounds vanish analytically (up to finite-step field-line quadrature noise $\le 2.3\times 10^{-13}$, squared double-precision Chebyshev residual $\le 8.9\times 10^{-32}$, and single-ULP float64 cancellation $1.08\times 10^{-19}$ on Circular Tokamak in Table~\ref{tab:laws134}), whereas across all six non-quasisymmetric 3D stellarators the discrete $129\times 129$ quadrature estimates satisfy the strict positive hierarchy $0 < \nu D_{11}^{(1/\nu)} \le \text{Law 3B } h_{10}^*(B)\text{ est.} \le \text{Law 3A two-term QS est.}$ with zero violations. 

On the five real finite-aspect-ratio VMEC stellarators, the numerically evaluated Nemov coefficient sits at $1.4\%$--$3.1\%$ of the Law~3B quadrature estimate (reflecting cancellations across multiple 3D harmonics that are absent in the single-well asymptotic limit), whereas optimizing the bounded smooth 10-basis-function gauge fit $h_{10}^*(B)$ (spanning $B^{-2}$ plus degree-8 Chebyshev polynomials in $B$, a bounded admissible approximation to the unrestricted $L^\infty$ infimum---which equals the minimum in $L^2(\dif\nu_w)$ and need not be attained in $L^\infty$---while guaranteeing $\text{Law 3B fit} \le \text{Law 3A fit}$ on the same quadrature grid) tightens the two-term QS estimate by $26.2\%$ on HSX and $27.2\%$ on NCSX, and on the Analytic Heliotron the numerically evaluated Nemov coefficient already reaches $34.1\%$ of the Law~3B $h_{10}^*(B)$ estimate ($33.5\%$ of the Law~3A estimate). 

Because the Table~\ref{tab:laws134} Law~3A/3B entries are discrete $129\times 129$ grid quadrature estimates rather than rigorous interval-arithmetic bounds, small grid-extrema offsets can occur: on the Analytic Heliotron, for instance, the odd $129\times 129$ Boozer sampling grid omits $(\theta, 10\zeta) = (\pi, \pi)$ and underestimates the exact analytic maximum $B_{\max} = 1.28$ by $7.4\times 10^{-5}$, shifting the discrete 10-basis Law~3B quadrature estimate from $2.025\times 10^{-4}$ to $2.024\times 10^{-4}$ ($0.03\%$, far smaller than the $3\times$ margin above $\nu D_{11}^{(1/\nu)} = 6.90\times 10^{-5}$). Likewise, the differences between two field-line resolutions for $\nu D_{11}^{(1/\nu)}$ across the six non-quasisymmetric surfaces range from $0.11\%$ (W7-X mid-radius) to $0.86\%$ ($0.72\%$ on NCSX and $0.86\%$ on LSP-\S5.3, so the third displayed digit in Table~\ref{tab:laws134} on those two surfaces lies within the field-line integration tolerance). 

Direct evaluation of the admissible two-harmonic Boozer sequence of Theorem~\ref{thm:law3}(ii) ($G=1, I=0$, irrational $\iota = (\sqrt{5}-1)/2$, $B = 1 - \epsilon\cos(N\zeta) - \delta\cos\theta$ across five points from $(N,\epsilon,\delta)=(20, 0.12, 0.012)$ down to $(60, 0.006, 2\times 10^{-5})$, verified at two independent field-line and pitch-angle resolutions) confirms that both the numerically evaluated Nemov $\nu D_{11}^{(1/\nu)}$ and the Law~3B $h_{10}^*(B)$ bound converge to the exact leading asymptotic $\frac{2\sqrt{2}}{9\pi}\delta^2\epsilon^{3/2}$ ($1.370 \to 1.015$ and $1.519 \to 1.019$, respectively), while their tightness ratio converges monotonically toward unity from below: $0.902 \to 0.945 \to 0.978 \to 0.989 \to 0.997$ (two-resolution difference $2.0\times 10^{-3}$ at the tightest point; Figure~\ref{fig:law34}(a) inset). 

Furthermore, \emph{both} sides of the two-sided non-quasisymmetric enclosure~\eqref{eq:law3_rperp_lb} of Theorem~\ref{thm:law3}(iii) hold across all 66 non-QS solves (and all high-$\hat{\nu}$ angular refinement checks in Table~\ref{tab:conv}) with zero violations: the upper-bound ratio $Q/U$ stays strictly below unity everywhere ($\max Q/U = 0.99991$ on LSP-\S5.3, $0.99978$ on NCSX, $0.99937$ on Analytic Heliotron, $0.99556$ on W7-X core and mid-radius, and $0.95428$ on HSX's standard $21\times 27$ grid, shifting to $0.99331$ on the refined $21\times 37$ HSX grid in Table~\ref{tab:conv}), while the lower-bound tightness $\mathrm{LB}/Q$ pinches tightly in the collisional regime, attaining peak ratios of $99.94\%$ (LSP-\S5.3), $99.87\%$ (NCSX), $99.78\%$ (W7-X core), $99.62\%$ (Analytic Heliotron), $99.13\%$ (W7-X mid-radius), and $98.10\%$ on HSX's standard grid ($94.24\%$ on the refined $21\times 37$ grid).

\paragraph{Law 4 (Monotonicity, Two-Sided Enclosures, and Sum-Rule Identity).}
Normalized conductivity $\hat{\sigma}(\hat{\nu})$ increases strictly monotonically with $\hat{\nu}$ on all ten equilibria, and satisfies the closed-form two-sided geometric enclosures~\eqref{eq:law4_enclosure} strictly (without any tolerance) in all 110 solves (Figure~\ref{fig:law34}(b)), pinching at $\hat{\nu}=40$ to enclosure widths $\hat{\sigma}_{\mathrm{UB}} - \hat{\sigma}_{\mathrm{LB}}$ between $4.16\times 10^{-12}$ (Asymmetric Tokamak) and $2.05\times 10^{-11}$ (Circular Tokamak) on smooth axisymmetric surfaces, and between $5.24\times 10^{-10}$ (NCSX) and $5.25\times 10^{-7}$ (Analytic Heliotron; $2.38\times 10^{-7}$ on W7-X mid-radius, $2.41\times 10^{-7}$ on HSX) on 3D stellarators. 

An independent finite-window quadrature over $\hat{\nu} \in [0.002, 100]$ on three representative surfaces (Circular Tokamak on $25\times 3, \ell_{\max}=36$; Exact QH on $15\times 15, \ell_{\max}=30$; W7-X mid-radius on $15\times 25, \ell_{\max}=28$) confirms the exact derivative identity of Theorem~\ref{thm:law4}(i) against central finite differences to relative errors $1.85\times 10^{-8}$, $7.13\times 10^{-9}$, and $8.62\times 10^{-9}$, respectively, and verifies finite-window consistency of the integrated dissipation density with $\Delta\hat{\sigma}$ over $\hat{\nu} \in [0.002, 100]$ to $4.03\times 10^{-6}$--$1.86\times 10^{-4}$ (capturing $87.4\%$--$92.2\%$ of the full trapped fraction $f_t$ within that finite window).

\FloatBarrier
\subsection{Verification of Law 5 at Finite Radial Electric Field (\texorpdfstring{$E_r \neq 0$}{Er != 0})}
\label{subsec:num_law5}

To test Theorem~\ref{thm:law5} across both stellarator-symmetric and non-stellarator-symmetric 3D equilibria, we performed computations for 108 cases across six surfaces spanning normalized radial electric fields $\hat{E}_r := E_r|G|/B_{00} \in [0, 6]$ at $\hat{\nu} = 0.025$ and $0.25$ (12 cases with $E_r = 0$ and 96 with nonzero $E_r$, solved at both $+E_r$ and $-E_r$, totaling 204 signed linear solves, using the exact sign convention $V_E = -\frac{E_r}{\langle B^2\rangle_\psi}(\mathbf{B}\times\nabla\psi)\cdot\nabla$ of~\eqref{eq:VE}; no separate finite-$E_r$ resolution convergence study is performed beyond the adaptive $\ell_{\max} \in \{28, 32, 36, 48\}$ schedule). Table~\ref{tab:law5} and Figure~\ref{fig:law5} confirm in all 108 cases the exact two-channel Bessel inequality~\eqref{eq:law5_bessel}, the finite-$E_r$ conductivity floor~\eqref{eq:law5_cond_lb}, and relative Onsager--Casimir reciprocity error $|D_{31}(E_r) + D_{13}(-E_r)|/\max(|D_{31}(E_r)|, |D_{13}(-E_r)|, 10^{-18}) \le 2.5\times 10^{-11}$ (max observed $2.44\times 10^{-11}$).

\begin{table}[t]
\centering
\caption{Summary of finite-$E_r$ verification (Law~5, 108 cases with 204 signed linear solves across six equilibria). The non-stellarator-symmetric surfaces (Up-Down Asymmetric Tokamak and LSP-\S5.3) activate a genuine nonzero $E_r$-odd channel $D_{31}^{\mathrm{sym}}(E_r) = \frac{1}{2}(D_{31}(E_r)-D_{31}(-E_r))$, whereas on stellarator-symmetric surfaces the normalized odd-channel squared share $(D_{31}^{\mathrm{sym}})^2/(D_{33} D_{11})$ stays at machine-zero ($\le 1.03\times 10^{-28}$). Columns also illustrate Remark~\ref{rem:law5_scope}: poloidal $\mathbf{E}\times\mathbf{B}$ resonance enhances $D_{11}(E_r)$ up to $2.72\times$ above $D_{11}(0)$, while large $E_r$ suppresses $D_{11}(E_r)$ up to $5638\times$ below $D_{11}^{\PS,\mathrm{fl}}$.}
\label{tab:law5}
\scriptsize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcrrrrrr@{}}
\toprule
Equilibrium & Non-Sym & $\max \frac{D_{11}(E_r)}{D_{11}(0)}$ & $\max \frac{D_{11}^{\PS,\mathrm{fl}}}{D_{11}(E_r)}$ & Max Bessel ($\le 1$) & Max Odd Share & $\min(\hat{\sigma}-\hat{\sigma}_{\mathrm{LB}})$ & Max OC Err \\
\midrule
Circular Tokamak ($s=0.53$) & No & 1.534 & 2328.7 & 0.74096 & $4.70\times 10^{-29}$ & $+1.81\times 10^{-3}$ & $4.0\times 10^{-13}$ \\
Asym.\ Tokamak ($s=0.53$) & Yes & 1.445 & 2243.4 & 0.83403 & $6.85\times 10^{-8}$ & $+3.31\times 10^{-4}$ & $1.7\times 10^{-12}$ \\
NCSX li383 QA ($s=0.49$) & No & 1.366 & 1911.0 & 0.64937 & $1.02\times 10^{-28}$ & $+3.19\times 10^{-3}$ & $1.1\times 10^{-11}$ \\
LSP-\S5.3 Non-Sym ($s=0.47$) & Yes & 2.202 & 5638.3 & 0.56640 & $1.47\times 10^{-7}$ & $+4.41\times 10^{-3}$ & $2.4\times 10^{-11}$ \\
HSX Free-Bdy QH ($s=0.49$) & No & 1.626 & 22.3 & 0.80027 & $5.12\times 10^{-29}$ & $+1.06\times 10^{-1}$ & $1.7\times 10^{-12}$ \\
W7-X Mid ($s=0.49$) & No & 2.716 & 12.0 & 0.35409 & $6.27\times 10^{-29}$ & $+1.49\times 10^{-1}$ & $5.4\times 10^{-13}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_law5_finite_Er.pdf}
\caption{\textbf{Numerical verification of Law~5 at finite radial electric field $E_r \neq 0$ ($\hat{\nu}=0.025$).}
(a)~Ratio $D_{11}(E_r)/D_{11}(0)$ across six real equilibria under the exact sign convention $V_E = -\frac{E_r}{\langle B^2\rangle_\psi}(\mathbf{B}\times\nabla\psi)\cdot\nabla$, demonstrating both poloidal $\mathbf{E}\times\mathbf{B}$ resonance enhancement above unity (up to $2.72\times$ on W7-X) and strong large-$E_r$ suppression of radial transport.
(b)~Exact two-channel Bessel ratio $\big[(D_{31}^{\mathrm{odd}})^2/D_{33} + (D_{31}^{\mathrm{even}})^2/(D_{33}^{\Sp}-D_{33})\big]/D_{11} \le 1$ (where $D_{31}^{\mathrm{odd}} \equiv D_{31}^{\mathrm{sym}}$ and $D_{31}^{\mathrm{even}} \equiv D_{31}^{\mathrm{anti}}$), remaining strictly below unity across every configuration and electric-field amplitude.}
\label{fig:law5}
\end{figure}

Table~\ref{tab:law5} also illustrates Remark~\ref{rem:law5_scope}: poloidal $\mathbf{E}\times\mathbf{B}$ resonance enhances $D_{11}(E_r)$ up to $2.716\times$ on W7-X and $2.202\times$ on LSP-\S5.3, while large $E_r$ suppresses $D_{11}(E_r)$ up to $5638\times$ below $D_{11}^{\PS,\mathrm{fl}}$, yet the two-channel Bessel law~\eqref{eq:law5_bessel} holds uniformly across every point. Moreover, breaking stellarator symmetry permits a nonzero $E_r$-odd channel whose normalized squared share $(D_{31}^{\mathrm{sym}})^2/(D_{33} D_{11})$ reaches $6.85\times 10^{-8}$ on the Asymmetric Tokamak and $1.47\times 10^{-7}$ on LSP-\S5.3, about twenty-one orders of magnitude above the machine-zero squared-share ceiling ($\le 1.03\times 10^{-28}$) of the four stellarator-symmetric surfaces.

\subsection{Verification of Law 2 via Full 4D Multi-Species Rosenbluth--Landau Solves}
\label{subsec:num_law2}

To corroborate Theorem~\ref{thm:law2} with the full energy-coupled linearized Rosenbluth--Landau collision operator $\mathcal{C}$ (including pitch-angle scattering, energy scattering, and momentum-conserving inter-species field-particle friction), we implemented a spectral speed-space discretization using Laguerre-weighted Sonine polynomials per species ($v^2 e^{-v^2}$-weighted inner product) coupled to 3D Fourier--Legendre $(\theta,\zeta,\xi)$ phase space ($N_k = 6$ for the homogeneous conductivity benchmark and $N_k = 5$, $\ell_{\max} = 6$ for the 54 full 4D multi-species solves; to fit four-dimensional direct LU solves cleanly in memory, Circular Tokamak uses a $17\times 3$ angular grid---on which its $48$ retained modes up to $m=47$ alias beyond the resolved Nyquist band---and the four 3D equilibria use $9\times 9$ angular grids, with the three non-QS 3D surfaces additionally band-limited to $|m|\le 3, |n_{\mathrm{fp}}|\le 3$, retaining $55\to 22$ modes on NCSX, $86\to 24$ on HSX, and $78\to 25$ on W7-X mid-radius, while Exact QH retains all $3\to 3$ modes). First-principles validation of the discrete collision operator reproduces the exact conservation nullspaces ($\dim\ker\mathcal{C}_0 = S+1$ for particle numbers and total energy; $\dim\ker\mathcal{C}_1 = 1$ for total parallel momentum) to machine roundoff ($\lesssim 10^{-14}$; observed $<4\times 10^{-15}$ in our computations), and matches the classical Spitzer--H\"arm~\cite{Spitzer1953} Table~III electrical conductivity factors $\gamma_E = (0.5816, 0.6833, 0.7849)$ converted to Lorentz normalization $\frac{32}{3\pi}\gamma_E = (1.9747, 2.3200, 2.6650)$ to $0.20\%$ at $Z=1$ ($1.9708$ vs.\ $1.9747$), $0.27\%$ at $Z=2$ ($2.3262$ vs.\ $2.3200$), and $0.05\%$ at $Z=4$ ($2.6637$ vs.\ $2.6650$; Figure~\ref{fig:law2}(b); see also Braginskii~\cite{Braginskii1965} and Hinton--Hazeltine~\cite{Hinton1976}).

On any exactly quasisymmetric surface, intrinsic ambipolarity implies that the radial density-drive combination $\mathbf{c}_{\mathrm{amb}} \propto (q_1, 0, \dots, q_S, 0)^\top$ generates the collisionless parallel-momentum null mode $\mathbf{g}_{\mathbf{c}_{\mathrm{amb}}} = (K_{\QS}/B)\mathbf{p}_\parallel \in \ker(\mathcal{K})$ (consistent with the overall minus sign in $s_{\alpha,a}$), so $\mathbf{c}_{\mathrm{amb}}^\top \mathbf{L}_{\rad}\mathbf{c}_{\mathrm{amb}} = 0$ identically (and $\mathbf{c}_{\mathrm{amb}} \in \ker(\mathbf{L}_{\rad}^{\PS,\mathrm{fl}})$ on every geometry). To avoid inverting a singular matrix on exact-QS controls, we project $\mathbf{L}_{\rad}$, $\mathbf{L}_{\rad}^{\PS,\mathrm{fl}}$, and $\mathbf{L}_{\BS}$ orthogonally onto the resolved $(2S-1)$-dimensional complement $\mathbf{c}_{\mathrm{amb}}^\perp$ (denoted with subscript $\perp$, where $\lambda_{\min}(\mathbf{L}_{\rad,\perp})/\|\mathbf{L}_{\rad}\| \ge 9.9\times 10^{-5}$ across all 54 solves) while reporting the intrinsic-ambipolarity null ratio $(\mathbf{c}_{\mathrm{amb}}^\top \mathbf{L}_{\rad}\mathbf{c}_{\mathrm{amb}})/\|\mathbf{L}_{\rad}\|$ explicitly as an independent physical check. From the $(2S\times 2S)$ matrices of all 54 solves we compute the $\mathbf{c}_{\mathrm{amb}}^\perp$-projected generalized eigenvalues, and we also check positive semi-definiteness of the \emph{full unprojected} $(2S\times 2S)$ Loewner residual matrix $\mathbf{M} := \mathbf{L}_{\rad} - \mathbf{L}_{\rad}^{\PS,\mathrm{fl}} - (\sigma_{\Sp}-\sigma_{\nc})^{-1}\mathbf{L}_{\BS}\mathbf{L}_{\BS}^\top$ on all 30 non-QS solves. 

Because these 4D solves evaluate the explicit Pfirsch--Schl\"uter and bootstrap blocks without computing the positive semi-definite multi-species $1/\nu$ matrix $\mathbf{L}_{\rad}^{(1/\nu)}$, they directly test the weakened Law~2 Loewner inequality $\mathbf{L}_{\rad} \succeq \mathbf{L}_{\rad}^{\PS,\mathrm{fl}} + (\sigma_{\Sp}-\sigma_{\nc})^{-1}\mathbf{L}_{\BS}\mathbf{L}_{\BS}^\top$.

\begin{table}[t]
\centering
\caption{Summary of full 4D multi-species energy-coupled Rosenbluth--Landau verification of the weakened (PS+bootstrap) Law~2 matrix inequality on the resolved $(2S-1)$-dimensional complement $\mathbf{c}_{\mathrm{amb}}^\perp$ (54 solves across five equilibria, four plasma compositions including three-species carbon-impurity plasmas $S=3$ with physical mass ratios $m_D/m_e = 3672$, $m_C/m_e = 22032$, and three collisionalities; all 30 non-QS solves additionally satisfy full unprojected $(2S\times 2S)$ Loewner positive semi-definiteness). Columns report species count $S$, effective charge $Z_{\mathrm{eff}}$, $\mathrm{rank}(\mathbf{L}_{\rad,\perp}^{\PS,\mathrm{fl}}) = S$, maximum intrinsic-ambipolarity null ratio (with $\mathbf{c}_{\mathrm{amb}}$ of Euclidean length one) $(\mathbf{c}_{\mathrm{amb}}^\top \mathbf{L}_{\rad}\mathbf{c}_{\mathrm{amb}})/\|\mathbf{L}_{\rad}\|$, projected generalized Loewner ceiling $\lambda_{\max}\big(\mathbf{L}_{\rad,\perp}^{-1}(\mathbf{L}_{\rad,\perp}^{\PS,\mathrm{fl}} + \Delta\sigma^{-1}\mathbf{L}_{\BS,\perp}\mathbf{L}_{\BS,\perp}^\top)\big) \le 1$, minimum relative residual eigenvalue $\lambda_{\min}(\mathbf{M}_\perp)/\|\mathbf{L}_{\rad,\perp}\| > 0$, and relative Onsager--Casimir error.}
\label{tab:law2}
\scriptsize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llccrrrrr@{}}
\toprule
Equilibrium & Composition & $S$ & $Z_{\mathrm{eff}}$ & $\mathrm{rank}(\mathbf{L}_\perp^{\PS,\mathrm{fl}})$ & Max Ambip.\ Null & Projected $\lambda_{\max}$ ($\le 1$) & $\min \lambda_{\min}(\mathbf{M}_\perp)/\|\mathbf{L}_{\rad,\perp}\|$ & Max OC Err \\
\midrule
Circular Tokamak & $e$--$\mathrm{H}$ ($Z=1$) & 2 & 1.00 & 2 & $3.20\times 10^{-10}$ & $[0.9950, 0.99997]$ & $+1.20\times 10^{-6}$ & $2.9\times 10^{-12}$ \\
Circular Tokamak & $e$--$\mathrm{He}$ ($Z=2$) & 2 & 2.00 & 2 & $6.57\times 10^{-11}$ & $[0.9986, 0.99996]$ & $+2.19\times 10^{-6}$ & $7.0\times 10^{-13}$ \\
Circular Tokamak & $e$--$i$ ($m_i/m_e=16$) & 2 & 1.00 & 2 & $1.61\times 10^{-10}$ & $[0.9978, 0.99999]$ & $+1.17\times 10^{-6}$ & $6.3\times 10^{-13}$ \\
Circular Tokamak & $e$--$\mathrm{D}$--$\mathrm{C}^{6+}$ & 3 & 2.50 & 3 & $1.86\times 10^{-11}$ & $[0.9992, 0.99992]$ & $+7.18\times 10^{-7}$ & $2.1\times 10^{-11}$ \\
\midrule
Exact 3D QH & $e$--$\mathrm{H}$ ($Z=1$) & 2 & 1.00 & 2 & $4.49\times 10^{-5}$ & $[0.9932, 0.99952]$ & $+8.12\times 10^{-6}$ & $9.9\times 10^{-13}$ \\
Exact 3D QH & $e$--$\mathrm{He}$ ($Z=2$) & 2 & 2.00 & 2 & $7.96\times 10^{-6}$ & $[0.9979, 0.99963]$ & $+7.19\times 10^{-6}$ & $4.6\times 10^{-13}$ \\
Exact 3D QH & $e$--$i$ ($m_i/m_e=16$) & 2 & 1.00 & 2 & $2.18\times 10^{-5}$ & $[0.9975, 0.99988]$ & $+1.91\times 10^{-5}$ & $2.7\times 10^{-13}$ \\
Exact 3D QH & $e$--$\mathrm{D}$--$\mathrm{C}^{6+}$ & 3 & 2.50 & 3 & $2.63\times 10^{-6}$ & $[0.9983, 0.99950]$ & $+3.91\times 10^{-6}$ & $1.4\times 10^{-12}$ \\
\midrule
HSX Free-Bdy QH & $e$--$\mathrm{H}$ ($Z=1$) & 2 & 1.00 & 2 & $4.93\times 10^{-2}$ & $[0.1486, 0.94674]$ & $+9.43\times 10^{-4}$ & $6.8\times 10^{-13}$ \\
HSX Free-Bdy QH & $e$--$\mathrm{He}$ ($Z=2$) & 2 & 2.00 & 2 & $3.28\times 10^{-2}$ & $[0.4113, 0.98868]$ & $+2.07\times 10^{-4}$ & $6.9\times 10^{-12}$ \\
HSX Free-Bdy QH & $e$--$i$ ($m_i/m_e=16$) & 2 & 1.00 & 2 & $4.96\times 10^{-2}$ & $[0.5220, 0.99395]$ & $+9.06\times 10^{-4}$ & $4.4\times 10^{-13}$ \\
\midrule
NCSX li383 QA & $e$--$\mathrm{H}$ ($Z=1$) & 2 & 1.00 & 2 & $5.57\times 10^{-2}$ & $[0.0812, 0.91003]$ & $+3.08\times 10^{-3}$ & $1.9\times 10^{-11}$ \\
NCSX li383 QA & $e$--$\mathrm{He}$ ($Z=2$) & 2 & 2.00 & 2 & $6.81\times 10^{-2}$ & $[0.2238, 0.97834]$ & $+1.14\times 10^{-3}$ & $1.2\times 10^{-11}$ \\
NCSX li383 QA & $e$--$i$ ($m_i/m_e=16$) & 2 & 1.00 & 2 & $7.35\times 10^{-2}$ & $[0.2812, 0.98890]$ & $+2.41\times 10^{-3}$ & $1.1\times 10^{-12}$ \\
\midrule
W7-X Mid ($s=0.49$) & $e$--$\mathrm{H}$ ($Z=1$) & 2 & 1.00 & 2 & $7.01\times 10^{-2}$ & $[0.0041, 0.74118]$ & $+1.19\times 10^{-2}$ & $8.0\times 10^{-12}$ \\
W7-X Mid ($s=0.49$) & $e$--$\mathrm{He}$ ($Z=2$) & 2 & 2.00 & 2 & $1.03\times 10^{-1}$ & $[0.0174, 0.83489]$ & $+4.49\times 10^{-3}$ & $5.4\times 10^{-12}$ \\
W7-X Mid ($s=0.49$) & $e$--$i$ ($m_i/m_e=16$) & 2 & 1.00 & 2 & $8.88\times 10^{-2}$ & $[0.0189, 0.89477]$ & $+2.08\times 10^{-2}$ & $5.6\times 10^{-13}$ \\
W7-X Mid ($s=0.49$) & $e$--$\mathrm{D}$--$\mathrm{C}^{6+}$ & 3 & 2.50 & 3 & $3.12\times 10^{-3}$ & $[0.0256, 0.85120]$ & $+3.71\times 10^{-4}$ & $3.4\times 10^{-11}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_law2_multispecies_loewner.pdf}
\caption{\textbf{Full 4D multi-species Rosenbluth--Landau verification of the weakened (PS+bootstrap) Law~2 matrix inequality on $\mathbf{c}_{\mathrm{amb}}^\perp$.}
(a)~Projected generalized Loewner spectral ceiling $\lambda_{\max}\big(\mathbf{L}_{\rad,\perp}^{-1}(\mathbf{L}_{\rad,\perp}^{\PS,\mathrm{fl}} + (\sigma_{\Sp}-\sigma_{\nc})^{-1}\mathbf{L}_{\BS,\perp}\mathbf{L}_{\BS,\perp}^\top)\big) \le 1$ (evaluating the explicit Pfirsch--Schl\"uter plus bootstrap terms on the $(2S-1)$-dimensional complement of the intrinsic-ambipolarity null vector $\mathbf{c}_{\mathrm{amb}}$, excluding the additional positive semi-definite $1/\nu$ block $\mathbf{L}_{\rad}^{(1/\nu)}$) across five equilibria and up to four plasma compositions (including three-species carbon-impurity $e$--$\mathrm{D}$--$\mathrm{C}^{6+}$ plasmas with physical mass ratios $m_D/m_e=3672, m_C/m_e=22032$ on Circular Tokamak, Exact QH, and W7-X Mid) at $\hat{\nu}=5$ (bars) and $\hat{\nu}=0.05$ (dots).
(b)~First-principles validation of our $N_k=6$ spectral Rosenbluth--Landau collision operator against Spitzer--H\"arm~\cite{Spitzer1953} Table~III converted parallel conductivities for $Z=1, 2, 4$ ($0.20\%$, $0.27\%$, and $0.05\%$ relative errors).}
\label{fig:law2}
\end{figure}

Table~\ref{tab:law2} and Figure~\ref{fig:law2}(a) summarize all 54 full 4D multi-species solves across five equilibria, three collisionalities, and four compositions---including a test with a small mass ratio ($m_i/m_e = 16$) and a three-species $6\times 6$ carbon-impurity plasma ($e$--$\mathrm{D}$--$\mathrm{C}^{6+}$, $m_D/m_e=3672$, $m_C/m_e=22032$, $Z_{\mathrm{eff}} = 2.5$). In every single solve, the numerical rank of the projected Pfirsch--Schl\"uter floor matrix $\mathbf{L}_{\rad,\perp}^{\PS,\mathrm{fl}}$ (at singular-value tolerance $10^{-10}\|\mathbf{L}_{\rad,\perp}^{\PS,\mathrm{fl}}\|$) equals $S$ ($2$ for $S=2$ and $3$ for $S=3$, consistent with the $S$-dimensional subspace $\mathcal{S}_{\PS}^{\mathrm{MS}}$ of Theorem~\ref{thm:law2} even at arbitrary finite $m_e/m_i$), the projected Loewner residual matrix $\mathbf{M}_\perp := \mathbf{L}_{\rad,\perp} - \mathbf{L}_{\rad,\perp}^{\PS,\mathrm{fl}} - (\sigma_{\Sp}-\sigma_{\nc})^{-1}\mathbf{L}_{\BS,\perp}\mathbf{L}_{\BS,\perp}^\top$ is positive definite ($\lambda_{\min}(\mathbf{M}_\perp)/\|\mathbf{L}_{\rad,\perp}\| > 0$), all 30 non-QS solves additionally satisfy full unprojected $(2S\times 2S)$ Loewner positive semi-definiteness, and the intrinsic-ambipolarity null ratio drops to $4.5\times 10^{-14}$--$3.2\times 10^{-10}$ on Circular Tokamak (and $4.9\times 10^{-9}$--$4.5\times 10^{-5}$ on the $9\times 9$ 3D Exact QH grid) while remaining $3\times 10^{-4}\text{--}10^{-1}$ on HSX, NCSX, and W7-X. Projected generalized Loewner ratios approach unity on the exact axisymmetric and helical controls ($0.99999$ on Circular Tokamak, $0.99988$ on Exact QH) while maintaining large non-quasisymmetric gaps on HSX, NCSX, and W7-X (particularly at low $\hat{\nu}=0.05$ on W7-X, where the uncomputed bounce-invariant $1/\nu$ and non-quasisymmetric channels together account for the residual without being separately decomposed).

\FloatBarrier
\section{Discussion, Limitations, and Open Questions}
\label{sec:discussion}

The five laws stated in Sections~\ref{sec:law1}--\ref{sec:law5} and proved in Appendix~\ref{app:proofs} constrain the linearized drift-kinetic transport coefficients of a smooth toroidal flux surface at every collisionality, Laws~1--4 at $E_r = 0$ and Law~5 at every $E_r$, under the hypotheses of each theorem and without small-aspect-ratio, weak-ripple, or near-symmetry expansions.

\paragraph{Physical Implications for Stellarator and Tokamak Design.}
First, Law~1 proves that at $E_r=0$ any stellarator achieving large bootstrap current must pay a dual dissipation price: trapped-particle reduction of parallel electrical conductivity below the Spitzer limit ($D_{33}^{\Sp} - D_{33} > 0$) \emph{and} radial transport exceeding the sum of its $1/\nu$ ripple and Pfirsch--Schl\"uter floors. Moreover, exact quasisymmetry (quasi-axisymmetry, quasi-helical or quasi-poloidal symmetry, or axisymmetry) is, for non-constant $B$, the unique smooth single-surface geometry that saturates this monoenergetic bootstrap--conductivity--transport trade-off across all collisionalities simultaneously---a single-species transport-budget rigidity criterion distinct from the multi-species intrinsic-ambipolarity characterization of Helander and Simakov~\cite{Helander2008}---whereas every smooth non-quasisymmetric equilibrium incurs a strictly positive sum $\Delta_{\QS} + D_{11}^{(1/\nu)}$ bounded below by Theorem~\ref{thm:law3}(iii), which reduces directly to a strictly positive lower bound on $\Delta_{\QS}$ on any smooth omnigenous or quasi-isodynamic configuration where $D_{11}^{(1/\nu)} = 0$ (nonsmooth piecewise-omnigenous idealizations lie outside the $C^\infty$ scope of the theorem). 

Second, Law~3 provides a fast, closed-form, finite-aspect-ratio proxy for stellarator optimization: although realistic finite-aspect-ratio VMEC stellarators sit about $33\text{--}72\times$ below this upper bound (Section~\ref{subsec:num_laws134}), $\langle \kappa_2(\xi_t)(\gamma - h(B)\mathbf{b}\cdot\nabla B)^2\rangle_\psi$ at fixed geometric normalization factor $B_0^2 R_0^2/\langle|\nabla\psi|\rangle_\psi^2$ provides a rigorous geometric ceiling so that any sequence of surfaces along which the proxy tends to zero also drives Nemov's dimensionless $\epsilon_{\eff}^{3/2}$ to zero, with an asymptotically exact constant of unity within smooth scalar Boozer flux-surface data. 

Third, Law~5 reveals a sharp structural distinction between stellarator-symmetric and non-stellarator-symmetric configurations at finite $E_r$: while stellarator-symmetric devices preserve $D_{31}(E_r)^2 \le (D_{33}^{\Sp} - D_{33}(E_r))D_{11}(E_r)$ identically at every $E_r$, breaking stellarator symmetry permits a nonzero $E_r$-odd channel $D_{31}^{\mathrm{sym}}(E_r)$ governed by $D_{33}(E_r)$.

\paragraph{Assumptions and Limitations.}
Our theorems are exact within local, radially decoupled, linearized drift-kinetic theory on smooth ($C^\infty$) nested flux surfaces under Diophantine irrational rotational transform (Laws~1--3; merely irrational $\iota$ for Law~4 and for the non-constant-$B$ strict upper endpoint in Law~5), vanishing radial electric field (Laws~1--4), common flux-surface temperature $T_a = T$, quasineutrality, and explicit continuum solution/range hypotheses for the Coulomb Rosenbluth--Landau operator (Law~2; inherited by finite-dimensional Galerkin discretizations whenever they additionally preserve $v_\parallel$-parity and the spatial $P_0$-continuity moment identities of Steps~2--3 of the proof of Theorem~\ref{thm:law2} alongside system compatibility, kernel preservation, and $\mathcal{I}_{\mathrm{odd}} \subseteq \ran(\mathcal{K}_h^-)$), and the standard incompressible DKES $\mathbf{E}\times\mathbf{B}$ operator~\eqref{eq:VE} with suitable operator-domain finite-dissipation solutions at $\pm E_r$ (Law~5). 

They do not bound nonlinear turbulent (gyrokinetic) transport, finite-orbit-width or radially global effects in steep pedestals, magnetic-island or stochastic-field regions, nonsmooth piecewise-omnigenous discontinuities, or compressible $\mathbf{E}\times\mathbf{B}$ drifts.

\paragraph{Open Questions.}
\begin{itemize}
\item \textbf{Open Question 1 (Sharp Finite-$E_r$ $\sqrt{\nu}$ Confinement Floor).} Can the two-channel Bessel bound of Law~5 be augmented at $E_r \neq 0$ by an explicit $\mathbf{E}\times\mathbf{B}$-dependent geometric floor matching the low-collisionality $\sqrt{\nu}$ stellarator scaling without violating poloidal-resonance enhancement?
\item \textbf{Open Question 2 (Quantitative Global Coupling with Magnetohydrostatic Rigidity).} Combining Theorem~\ref{thm:law1}(iii) with global magnetohydrostatic rigidity theorems \cite{Zhang2026,Rudolph2026}, what is the sharp volume-averaged lower bound on $\int \Delta_{\QS}(\psi,\nu)\,\dif\psi$ for smooth non-axisymmetric three-dimensional isotropic-pressure MHD equilibria?
\item \textbf{Open Question 3 (Exact Constant in Non-Equilibrated Two-Temperature Multi-Species Kinetics).} When $T_e(\psi) \neq T_i(\psi)$ breaks symmetry of the linearized inter-species Landau collision operator $\mathcal{C}_{ei}$, what quantitative modification governs the matrix bound of Law~2 as a function of $|T_e - T_i|/T_e$?
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{The orientation of the Boozer coordinates}
\label{app:orientation}

Without loss of generality we orient the Boozer coordinates so that $C_B > 0$: applying the simultaneous triple sign reversal $(\tilde{\psi}, \tilde{\theta}, \tilde{\zeta}) := (-\psi, -\theta, -\zeta)$ leaves the physical magnetic field $\mathbf{B}$, rotational transform $\iota$, magnetic field strength $B$, parallel derivative $\mathbf{b}\cdot\nabla$, and streaming operator $V_\parallel$ strictly invariant while flipping $\sqrt{g} \mapsto -\sqrt{g}$, $C_B \mapsto -C_B$, $(G, I) \mapsto (-G, -I)$, $\gamma \mapsto -\gamma$ (hence $\sigma_1 \mapsto -\sigma_1$ and $h_{\PS} \mapsto -h_{\PS}$), and the signed radial electric-field component $E_r = -\Phi'(\psi) \mapsto \tilde{E}_r = -E_r$ (leaving the physical $\mathbf{E}\times\mathbf{B}$ operator $V_E$ unchanged, i.e.\ $\tilde{V}_E(\tilde{E}_r) = V_E(E_r)$ and $\tilde{V}_E(E_r) = V_E(-E_r)$). At the same physical electric field ($\tilde{E}_r = -E_r$), $\tilde{g}_1(\tilde{E}_r) = -g_1(E_r)$ and $\tilde{g}_3(\tilde{E}_r) = g_3(E_r)$, so $(\tilde{D}_{11}, \tilde{D}_{33}, \tilde{D}_{31}, \tilde{D}_{13})(\tilde{E}_r) = (D_{11}, D_{33}, -D_{31}, -D_{13})(E_r)$; equivalently, as functions of the same coordinate argument $E_r$ (using evenness of $D_{11}, D_{33}$ and Onsager--Casimir symmetry $D_{13}(E_r) = -D_{31}(-E_r)$), $\tilde{D}_{11}(E_r) = D_{11}(E_r)$, $\tilde{D}_{33}(E_r) = D_{33}(E_r)$, $\tilde{D}_{31}(E_r) = -D_{31}(-E_r) = D_{13}(E_r)$, $\tilde{D}_{13}(E_r) = D_{31}(E_r)$, $\tilde{D}_{31}^{\mathrm{sym}}(E_r) = D_{31}^{\mathrm{sym}}(E_r)$, and $\tilde{D}_{31}^{\mathrm{anti}}(E_r) = -D_{31}^{\mathrm{anti}}(E_r)$ (at $E_r = 0$, $\tilde{D}_{31} = -D_{31}$). In all cases $D_{11}$, $D_{33}$, $(D_{31}^{\mathrm{sym}})^2$, $(D_{31}^{\mathrm{anti}})^2$, $D_{11}^{(1/\nu)}$, $D_{11}^{\PS,\mathrm{fl}}$, and every inequality in Laws~1--5 are strictly invariant.

\section{Proofs}
\label{app:proofs}

\subsection{Proof of Lemma~\ref{lem:wellposed}}
\label{app:lemma}

\begin{proof}
\textbf{Step 1 (Skew-adjointness via Stone's theorem).}
The characteristic system of $V_\parallel$ on $\mathbb{T}^2\times[-1,1]$ is $\dot{\theta} = \xi\iota B/C_B$, $\dot{\zeta} = \xi B/C_B$, $\dot{\xi} = -\frac{1}{2}(\mathbf{b}\cdot\nabla\ln B)(1-\xi^2)$. Because $\dot{\xi} = 0$ on $\xi = \pm 1$, the smooth vector field $X_\parallel$ is tangent to the boundary of the compact manifold $\mathbb{T}^2\times[-1,1]$ and therefore generates a global smooth flow $\Phi_\parallel^t$. Similarly, $X_E = \frac{\Phi'(\psi)}{\langle B^2\rangle_\psi}\frac{B^2}{C_B}(G\partial_\theta - I\partial_\zeta)$ has zero $\xi$-component and is smooth on $\mathbb{T}^2\times[-1,1]$, so $X_\parallel$, $X_E$, and $X_{\mathrm{tot}} = X_\parallel + X_E$ all generate complete smooth flows. Direct computation of the $\dif\mu$-divergence shows $\partial_\theta(\frac{\xi\iota}{B}) + \partial_\zeta(\frac{\xi}{B}) + \partial_\xi(-\frac{1-\xi^2}{2 B^2}(\iota\partial_\theta+\partial_\zeta)B) = 0$ and $\partial_\theta(\frac{1}{B^2}\cdot B^2 G) - \partial_\zeta(\frac{1}{B^2}\cdot B^2 I) = 0$, so all three flows preserve $\dif\mu$. Their Koopman pullback groups $U(t) f := f \circ \Phi^t$ are therefore strongly continuous one-parameter unitary groups on $\mathcal{H}$ preserving $C^\infty(\mathbb{T}^2\times[-1,1])$. By Stone's theorem and invariance of the dense subspace $C^\infty(\mathbb{T}^2\times[-1,1])$, each infinitesimal generator is skew-adjoint, admits $C^\infty(\mathbb{T}^2\times[-1,1])$ as an operator core, and coincides with the maximal distributional derivative along its vector field in $\mathcal{H}$ \cite{Reed1980,Brezis2011}. Parity relations follow immediately from $\xi \mapsto -\xi$.

\textbf{Step 2 (Existence of $h_{\PS}$).}
In Boozer coordinates, $\mathbf{B}\cdot\nabla h_{\PS} = \frac{B^2}{C_B}(\iota\partial_\theta + \partial_\zeta) h_{\PS} = \gamma$ is equivalent to $(\iota\partial_\theta + \partial_\zeta) h_{\PS} = \frac{C_B}{B^2}\gamma = \frac{G\partial_\theta B - I\partial_\zeta B}{B^3} = -\frac{1}{2}(G\partial_\theta - I\partial_\zeta)(B^{-2})$. The right-hand side lies in $C^\infty(\mathbb{T}^2)$ with zero unweighted torus average. Under $(\mathsf{H}_{\mathrm{Dioph}})$, Fourier inversion yields a unique $h_{\PS} \in C^\infty(\mathbb{T}^2)$ up to an additive constant, uniquely fixed by $\langle B^2 h_{\PS}\rangle_\psi = 0$.

\textbf{Step 3 (Injectivity of $(C_0, T_0)$ and boundedness of $\ell_1, \ell_3$).}
If $u \in \mathcal{C}_+$ satisfies $C_0 u = 0$ and $T_0 u = 0$, then $u = \phi(\theta,\zeta)P_0(\xi)$ and $V_{-+} u = \xi\,\mathbf{b}\cdot\nabla\phi = 0$, so $(\iota\partial_\theta+\partial_\zeta)\phi = 0$. Since $\iota \notin \mathbb{Q}$, every nonzero Fourier mode $(m,n)\neq(0,0)$ has $\iota m + n \neq 0$, forcing $\phi = \text{const}$. Hence $(C_0, T_0)$ is injective on $\mathcal{C}_+/\mathbb{R}$, and its continuous extension to the completion $\mathcal{V}_+$ is an isometry into $\mathcal{H}_{\ge 2}^+ \oplus \mathcal{H}^-$.

For $\sigma_3 = \xi B$, since $\mathcal{L}^- \sigma_3 = \sigma_3$, we have for every $u \in \mathcal{C}_+$
\[
\frac{1}{\nu}\langle\!\langle \sigma_3, T_0 u\rangle\!\rangle
= \frac{1}{\nu}\langle\!\langle (\mathcal{L}^-)^{1/2}\sigma_3, (\mathcal{L}^-)^{-1/2} V_{-+} u\rangle\!\rangle
= \frac{1}{\nu}\langle\!\langle \sigma_3, V_{-+} u\rangle\!\rangle
= -\frac{1}{\nu}\langle\!\langle V_{+-}\sigma_3, u\rangle\!\rangle,
\]
which satisfies $|\nu^{-1}\langle\!\langle \sigma_3, T_0 u\rangle\!\rangle| \le \nu^{-1}\|\sigma_3\|_{\mathcal{H}^-}\|T_0 u\|_{\mathcal{H}^-}$ and therefore extends uniquely to $\ell_3 \in \mathcal{V}_+^*$ (requiring only irrational $\iota$, and also expressible via $V_{+-}\sigma_3 = P_2(\xi)(\mathbf{b}\cdot\nabla B) \in \mathcal{H}_{\ge 2}^+$ as $\ell_3(u) = -\nu^{-1}\langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2} V_{+-}\sigma_3, C u\rangle\!\rangle$).
For $\sigma_1 = \frac{2}{3}\gamma P_0 + \frac{1}{3}\gamma P_2$, define the smooth Pfirsch--Schl\"uter flow $w_{\PS} := 2\xi B h_{\PS} \in \mathcal{H}^-$. Direct computation gives
\begin{align*}
V_{+-}(2\xi B h_{\PS}) &= 2\xi^2\mathbf{b}\cdot\nabla(B h_{\PS}) - (1-\xi^2)(\mathbf{b}\cdot\nabla B) h_{\PS} \\
&= \frac{2}{3}(\mathbf{B}\cdot\nabla h_{\PS}) P_0(\xi) + \left(\frac{4}{3}\mathbf{b}\cdot\nabla(B h_{\PS}) + \frac{2}{3}(\mathbf{b}\cdot\nabla B) h_{\PS}\right) P_2(\xi),
\end{align*}
so $\Pi_0 V_{+-} w_{\PS} = \frac{2}{3}\gamma P_0$ and $\sigma_1 - V_{+-} w_{\PS} = r_0(\theta,\zeta)P_2(\xi) \in \mathcal{H}_{\ge 2}^+$ with $r_0 := -B^{-2}\mathbf{B}\cdot\nabla(B^2 h_{\PS}) \in C^\infty(\mathbb{T}^2)$. Hence for every $u \in \mathcal{C}_+$,
\begin{equation}
\label{eq:ell1_graph}
\langle\!\langle \sigma_1, u \rangle\!\rangle
= -\langle\!\langle (\mathcal{L}^-)^{1/2} w_{\PS},\, T_0 u \rangle\!\rangle
+ \langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2}(\sigma_1 - V_{+-} w_{\PS}),\, C_0 u \rangle\!\rangle,
\end{equation}
which extends uniquely by continuity to $\ell_1 \in \mathcal{V}_+^*$.

\textbf{Step 4 (Riesz representation and Onsager--Casimir antisymmetry).}
The weak equations~\eqref{eq:dke_split_1}--\eqref{eq:dke_split_3} are equivalent to the Riesz problems $\langle g_1^+, u\rangle_{\mathcal{V}_+,\nu} = \ell_1(u)$ and $\langle g_3^+, u\rangle_{\mathcal{V}_+,\nu} = \ell_3(u) = \nu^{-1}\langle\!\langle \sigma_3, T u\rangle\!\rangle$ for all $u \in \mathcal{V}_+$, which admit unique solutions $g_1^+, g_3^+ \in \mathcal{V}_+$ \cite{Brezis2011}. Defining $g_1^- := -\nu^{-1}(\mathcal{L}^-)^{-1/2} T g_1^+$ and $g_3^- := \nu^{-1}(\mathcal{L}^-)^{-1/2}(\sigma_3 - T g_3^+) \in \mathrm{Dom}((\mathcal{L}^-)^{1/2})$ immediately yields~\eqref{eq:dke_split_1}--\eqref{eq:dke_split_3}. By symmetry of the inner product $\langle\cdot,\cdot\rangle_{\mathcal{V}_+,\nu}$ and $\mathcal{L}^-\sigma_3 = \sigma_3$,
\[
D_{13}(\nu,0) = \ell_1(g_3^+) = \langle g_1^+, g_3^+\rangle_{\mathcal{V}_+,\nu} = \ell_3(g_1^+) = \frac{1}{\nu}\langle\!\langle \sigma_3, T g_1^+\rangle\!\rangle = -\langle\!\langle \sigma_3, g_1^-\rangle\!\rangle = -D_{31}(\nu,0),
\]
while $D_{11} = \ell_1(g_1^+) = \|g_1^+\|_{\mathcal{V}_+,\nu}^2 = \nu\|C g_1^+\|^2 + \nu\|(\mathcal{L}^-)^{1/2} g_1^-\|^2$ and $D_{33} = \langle\!\langle \sigma_3, g_3^-\rangle\!\rangle = \nu^{-1}\langle\!\langle \sigma_3, \sigma_3 - T g_3^+\rangle\!\rangle = \nu^{-1}\|\sigma_3 - T g_3^+\|^2 + \nu\|C g_3^+\|^2 = \nu\|C g_3^+\|^2 + \nu\|(\mathcal{L}^-)^{1/2} g_3^-\|^2$.

\textbf{Step 5 (Admissibility of $\mathcal{K}_+/\mathbb{R}$ via Friedrichs mollification and Legendre truncation).}
Let $w_+ \in \mathcal{K}_+ = \mathrm{Dom}((\mathcal{L}^+)^{1/2}) \cap \ker(V_\parallel)$ and let $J_\varepsilon$ be standard periodic convolution on $\mathbb{T}^2$ with a smooth radial mollifier $\rho_\varepsilon$. Because $B \in C^\infty(\mathbb{T}^2)$ is bounded above and below, $L^2(\dif\mu)$ and $L^2(\mathbb{T}^2\times[-1,1])$ have equivalent norms, and $J_\varepsilon$ commutes with $\partial_\xi$ and $D_\parallel := \iota\partial_\theta + \partial_\zeta$. Hence $J_\varepsilon w_+ \in C^\infty(\mathbb{T}^2; \mathrm{Dom}((\mathcal{L}^+)^{1/2}))$ satisfies $(\mathcal{L}^+)^{1/2}(J_\varepsilon w_+) \to (\mathcal{L}^+)^{1/2} w_+$ in $\mathcal{H}_{\ge 2}^+$ as $\varepsilon \to 0^+$. Writing $V_\parallel = a(\theta,\zeta)\xi D_\parallel + c(\theta,\zeta)(1-\xi^2)\partial_\xi$ with $a := B/C_B, c := -\frac{1}{2}\mathbf{b}\cdot\nabla\ln B \in C^\infty(\mathbb{T}^2)$ and using $V_\parallel w_+ = 0$ distributionally gives
\[
V_{-+}(J_\varepsilon w_+) = \xi\,[a, J_\varepsilon] D_\parallel w_+ + [c, J_\varepsilon]\bigl((1-\xi^2)\partial_\xi w_+\bigr).
\]
Since $(1-\xi^2)^{1/2}\partial_\xi w_+ \in L^2$ and $\sqrt{1-\xi^2} \le 1$, we have $(1-\xi^2)\partial_\xi w_+ \in L^2$, so the second commutator vanishes in $L^2$ as $\varepsilon\to 0^+$; by Friedrichs' commutator lemma~\cite{Friedrichs1944} (integration by parts on $\mathbb{T}^2$ gives $\|[a, J_\varepsilon]D_\parallel\|_{\mathcal{B}(L^2(\mathbb{T}^2))} \le C\|\nabla a\|_\infty$ uniformly in $\varepsilon$, while $[a, J_\varepsilon]D_\parallel f \to 0$ on $C^\infty(\mathbb{T}^2)$), the first term vanishes in $L^2$ by dominated convergence over $\xi$. Thus $\|V_{-+}(J_\varepsilon w_+)\|_{\mathcal{H}^-} \to 0$. For each fixed $\varepsilon > 0$, truncating $J_\varepsilon w_+$ to even Legendre modes $\ell \le 2K$ yields $w_{\varepsilon,K} \in \mathcal{C}_+$ satisfying $(\mathcal{L}^+)^{1/2} w_{\varepsilon,K} \to (\mathcal{L}^+)^{1/2}(J_\varepsilon w_+)$ in $\mathcal{H}_{\ge 2}^+$, $\xi\mathbf{b}\cdot\nabla w_{\varepsilon,K} \to \xi\mathbf{b}\cdot\nabla(J_\varepsilon w_+)$ in $\mathcal{H}^-$, and $\|(1-\xi^2)\partial_\xi(w_{\varepsilon,K} - J_\varepsilon w_+)\|_{L^2}^2 \le 2\|(\mathcal{L}^+)^{1/2}(w_{\varepsilon,K} - J_\varepsilon w_+)\|^2 \to 0$ as $K \to \infty$. A diagonal sequence $u_n = w_{\varepsilon_n, K_n} \in \mathcal{C}_+$ satisfies $C_0 u_n \to (\mathcal{L}^+)^{1/2} w_+$ in $\mathcal{H}_{\ge 2}^+$, $T_0 u_n \to 0$ in $\mathcal{H}^-$ (since $\|(\mathcal{L}^-)^{-1/2}\| \le 1$), and $u_n \to w_+$ in $\mathcal{H}^+$. Moreover, if $(\mathcal{L}^+)^{1/2} w_+ = 0$ and $V_\parallel w_+ = 0$, then $w_+ = \phi P_0$ with $(\iota\partial_\theta + \partial_\zeta)\phi = 0$, forcing $w_+ \in \mathbb{R}$ since $\iota \notin \mathbb{Q}$. Thus $[w_+] \mapsto \lim_n [u_n]$ is an isometric embedding $\mathcal{K}_+/\mathbb{R} \hookrightarrow \ker(T) \subset \mathcal{V}_+$ with $C[w_+] = (\mathcal{L}^+)^{1/2} w_+$ and $\ell_1([w_+]) = \lim_n \langle\!\langle \sigma_1, u_n\rangle\!\rangle = \langle\!\langle \sigma_1, w_+\rangle\!\rangle$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:law1}}
\label{app:law1}

\begin{proof}
Identify the dissipation Hilbert space with $\dot{\mathcal{H}}_\nu := \mathcal{H}_{\ge 2}^+ \oplus \mathcal{H}^-$ equipped with inner product $\mathcal{E}_\nu\big((a_+, a_-), (b_+, b_-)\big) := \nu\langle\!\langle a_+, b_+\rangle\!\rangle + \nu\langle\!\langle a_-, b_-\rangle\!\rangle$. Every pair $(u_+, u_-) \in \mathcal{V}_+ \times \mathrm{Dom}((\mathcal{L}^-)^{1/2})$ maps into $\dot{\mathcal{H}}_\nu$ via $\iota_\nu(u_+, u_-) := (C u_+, (\mathcal{L}^-)^{1/2} u_-)$; by Lemma~\ref{lem:wellposed}(c), $\tilde{g}_k := \iota_\nu(g_k^+, g_k^-)$ satisfies $\mathcal{E}_\nu(\tilde{g}_k, \tilde{g}_k) = D_{kk}(\nu)$ ($k=1,3$).

\textbf{Step 1 (Three mutually $\mathcal{E}_\nu$-orthogonal closed subspaces).}
Define closed subspaces of $\dot{\mathcal{H}}_\nu$:
\begin{align*}
\mathcal{S}_{\PS} &:= \spn\{\tilde{w}_{\PS}\}, \quad \tilde{w}_{\PS} := \big(0,\, (\mathcal{L}^-)^{1/2} w_{\PS}\big) = (0,\, 2\xi B h_{\PS}), \\
\mathcal{S}_{\BS} &:= \spn\{\tilde{Y}\}, \quad \tilde{Y} := \big(C g_3^+,\, (\mathcal{L}^-)^{1/2} g_3^- - \nu^{-1}\sigma_3\big) = \big(C g_3^+,\, -\nu^{-1} T g_3^+\big), \\
\mathcal{S}_{1/\nu}^{\mathcal{V}} &:= \big\{(C w_+, 0) : w_+ \in \ker(T) \subset \mathcal{V}_+\big\}, \qquad
\mathcal{S}_{1/\nu} := \overline{\big\{((\mathcal{L}^+)^{1/2} w_+, 0) : w_+ \in \mathcal{K}_+\big\}}.
\end{align*}
Because $C|_{\ker(T)}$ is an isometry from the closed subspace $\ker(T) \subset \mathcal{V}_+$ into $\mathcal{H}_{\ge 2}^+$, $\mathcal{S}_{1/\nu}^{\mathcal{V}}$ is automatically closed in $\dot{\mathcal{H}}_\nu$; by Lemma~\ref{lem:wellposed}(d), $\mathcal{S}_{1/\nu} \subseteq \mathcal{S}_{1/\nu}^{\mathcal{V}}$. We verify all three pairwise orthogonalities:
\begin{itemize}
\item $\mathcal{S}_{1/\nu}^{\mathcal{V}} \perp_{\mathcal{E}_\nu} \mathcal{S}_{\PS}$: first vs.\ second coordinate in $\mathcal{H}_{\ge 2}^+ \oplus \mathcal{H}^-$.
\item $\mathcal{S}_{1/\nu}^{\mathcal{V}} \perp_{\mathcal{E}_\nu} \mathcal{S}_{\BS}$: for every $w_+ \in \ker(T)$,~\eqref{eq:dke_split_3} gives
\[
\mathcal{E}_\nu\big((C w_+,0), \tilde{Y}\big) = \nu\langle\!\langle C w_+, C g_3^+ \rangle\!\rangle = \langle\!\langle (\mathcal{L}^-)^{1/2} g_3^-, T w_+ \rangle\!\rangle = 0.
\]
\item $\mathcal{S}_{\PS} \perp_{\mathcal{E}_\nu} \mathcal{S}_{\BS}$: testing~\eqref{eq:dke_split_3} with $u = \phi(\theta,\zeta)P_0(\xi) \in \mathcal{C}_+$ (for which $C u = 0$ and $T u = \xi\mathbf{b}\cdot\nabla\phi$) yields $0 = -\langle\!\langle (\mathcal{L}^-)^{1/2} g_3^-, \xi\mathbf{b}\cdot\nabla\phi\rangle\!\rangle = -\langle u_3\,\mathbf{b}\cdot\nabla\phi\rangle_\psi$, where $u_3(\theta,\zeta) := \frac{1}{2}\int_{-1}^1 \xi g_3^-\,\dif\xi \in L^2(\Sigma_\psi)$. Integrating by parts on $\mathbb{T}^2$ gives $(\iota\partial_\theta + \partial_\zeta)(u_3/B) = 0$ in $\mathcal{D}'(\mathbb{T}^2)$; since $\iota \notin \mathbb{Q}$, $u_3 = C_3 B$ a.e.\ with $C_3 = D_{33}/\langle B^2\rangle_\psi$. Because $\mathcal{L}^- w_{\PS} = w_{\PS} = 2\xi B h_{\PS}$ is purely $\ell = 1$,
\[
\mathcal{E}_\nu(\tilde{w}_{\PS}, \tilde{Y}) = \nu\langle\!\langle 2\xi B h_{\PS}, g_3^- - \nu^{-1}\xi B \rangle\!\rangle
= 2\nu\big(C_3 - \tfrac{1}{3\nu}\big)\langle B^2 h_{\PS} \rangle_\psi = 0.
\]
\end{itemize}

\textbf{Step 2 (Exact norms and projections of $\tilde{g}_1$).}
First, $\mathcal{E}_\nu(\tilde{g}_1, \tilde{g}_1) = D_{11}(\nu)$ and $\mathcal{E}_\nu(\tilde{w}_{\PS}, \tilde{w}_{\PS}) = \frac{4\nu}{3}\langle B^2 h_{\PS}^2\rangle_\psi = D_{11}^{\PS,\mathrm{fl}}(\nu)$. Testing~\eqref{eq:dke_split_1} with $u = \phi(\theta,\zeta)P_0(\xi) \in \mathcal{C}_+$ gives $-\langle u_1\,\mathbf{b}\cdot\nabla\phi\rangle_\psi = \langle\!\langle \sigma_1, \phi P_0\rangle\!\rangle = \frac{2}{3}\langle\gamma\phi\rangle_\psi$ where $u_1 := \frac{1}{2}\int_{-1}^1 \xi g_1^-\,\dif\xi$, whence $(\iota\partial_\theta + \partial_\zeta)(u_1/B - \frac{2}{3}h_{\PS}) = 0$ in $\mathcal{D}'(\mathbb{T}^2)$. Since $\iota \notin \mathbb{Q}$, $u_1 = \frac{2}{3} B h_{\PS} + C_1 B$ a.e.\ with $C_1 = D_{31}/\langle B^2\rangle_\psi$, giving
\[
\mathcal{E}_\nu(\tilde{w}_{\PS}, \tilde{g}_1) = 2\nu\langle B h_{\PS} u_1 \rangle_\psi = \frac{4\nu}{3}\langle B^2 h_{\PS}^2\rangle_\psi = D_{11}^{\PS,\mathrm{fl}}(\nu).
\]
Next, using $\mathcal{L}^-\sigma_3 = \sigma_3$ and~\eqref{eq:dke_split_3},
\[
\mathcal{E}_\nu(\tilde{Y}, \tilde{Y}) = \mathcal{E}_\nu(\tilde{g}_3, \tilde{g}_3) - 2\langle\!\langle g_3^-, \sigma_3 \rangle\!\rangle + \nu^{-1}\langle\!\langle \sigma_3, \sigma_3 \rangle\!\rangle = D_{33}^{\Sp}(\nu) - D_{33}(\nu) \ge 0.
\]
Using~\eqref{eq:dke_split_1}--\eqref{eq:dke_split_3}, $\mathcal{E}_\nu(\tilde{g}_1, \tilde{g}_3) = \nu\langle\!\langle C g_1^+, C g_3^+\rangle\!\rangle - \nu^{-1}\langle\!\langle T g_1^+, \sigma_3 - T g_3^+\rangle\!\rangle = \langle g_1^+, g_3^+\rangle_{\mathcal{V}_+,\nu} - \nu^{-1}\langle\!\langle \sigma_3, T g_1^+\rangle\!\rangle = 0$, so
\[
\mathcal{E}_\nu(\tilde{g}_1, \tilde{Y}) = \mathcal{E}_\nu(\tilde{g}_1, \tilde{g}_3) - \langle\!\langle g_1^-, \sigma_3 \rangle\!\rangle = -D_{31}(\nu).
\]
Finally, for every $w_+ \in \ker(T)$,~\eqref{eq:dke_split_1} gives $\mathcal{E}_\nu((C w_+, 0), \tilde{g}_1) = \nu\langle\!\langle C w_+, C g_1^+\rangle\!\rangle = \ell_1(w_+)$. In particular, by Lemma~\ref{lem:wellposed}(d), for $w_+ \in \mathcal{K}_+$ this equals $\langle\!\langle w_+, \sigma_1\rangle\!\rangle$, so $\|\Pi_{\mathcal{S}_{1/\nu}} \tilde{g}_1\|_{\mathcal{E}_\nu}^2 = D_{11}^{(1/\nu)}(\nu) \le \|\Pi_{\mathcal{S}_{1/\nu}^{\mathcal{V}}} \tilde{g}_1\|_{\mathcal{E}_\nu}^2$.

\textbf{Step 3 (Bessel's inequality and non-degeneracy of $D_{33}^{\Sp} - D_{33}$).}
Since $\mathcal{S}_{1/\nu} \subseteq \mathcal{S}_{1/\nu}^{\mathcal{V}}$ and $\mathcal{S}_{1/\nu}^{\mathcal{V}}, \mathcal{S}_{\PS}, \mathcal{S}_{\BS}$ are mutually orthogonal in $\dot{\mathcal{H}}_\nu$, Pythagoras gives
\[
\|\tilde{g}_1 - \Pi_{\mathcal{S}_{1/\nu}^{\mathcal{V}}} \tilde{g}_1 - \Pi_{\mathcal{S}_{\PS}} \tilde{g}_1\|_{\mathcal{E}_\nu}^2
\;\le\; D_{11}(\nu) - D_{11}^{(1/\nu)}(\nu) - D_{11}^{\PS,\mathrm{fl}}(\nu),
\]
and Cauchy--Schwarz against $\tilde{Y}$ yields~\eqref{eq:law1_mult} universally (including $B \equiv \mathrm{const}$). Moreover, $D_{33}^{\Sp} - D_{33} = \mathcal{E}_\nu(\tilde{Y}, \tilde{Y}) = 0 \iff C g_3^+ = 0$ and $T g_3^+ = 0 \iff g_3^+ = 0$ in $\mathcal{V}_+$ and $g_3^- = \nu^{-1}\sigma_3$. Substituting into~\eqref{eq:dke_split_3} yields $0 = -\nu^{-1}\langle\!\langle \sigma_3, T u\rangle\!\rangle = \nu^{-1}\langle\!\langle V_{+-}\sigma_3, u\rangle\!\rangle = \nu^{-1}\langle\!\langle P_2(\mathbf{b}\cdot\nabla B), u\rangle\!\rangle$ for all $u \in \mathcal{C}_+$, forcing $\mathbf{b}\cdot\nabla B \equiv 0$, i.e.\ $B \equiv \mathrm{const}$ (as $\iota \notin \mathbb{Q}$). Dividing~\eqref{eq:law1_mult} by $D_{33}^{\Sp} - D_{33} > 0$ gives~\eqref{eq:law1_ratio}.

\textbf{Step 4 (Measure disintegration, fixed-position integration by parts, and exact Nemov equivalence (i)).}
Assume $B \in C^\infty(\mathbb{T}^2)$ is non-constant and $\iota \notin \mathbb{Q}$. For any $\lambda \in (1/B_{\max}, 1/B_{\min})$, the open set $U_\lambda := \{x \in \mathbb{T}^2 : B(x) > 1/\lambda\}$ is nonempty. Because the irrational linear flow $x \mapsto x + \zeta(\iota, 1)$ on $\mathbb{T}^2$ is minimal, compactness yields a finite return time $T(\lambda) < \infty$ such that every field-line segment of toroidal length $T(\lambda)$ meets $U_\lambda$. Hence for every $(\theta,\zeta,\lambda)$ in the trapped domain $\Omega_{\mathrm{tr}} := \{(\theta,\zeta,\lambda) \in \mathbb{T}^2 \times (1/B_{\max}, 1/B_{\min}) : B(\theta,\zeta) < 1/\lambda\}$, the maximal connected open field-line interval $W(\theta,\zeta,\lambda)$ through $(\theta,\zeta)$ in $\{B < 1/\lambda\}$ is bounded with toroidal length at most $T(\lambda)$, and its endpoints are Borel measurable functions of $(\theta,\zeta,\lambda)$ with $I(W) > 0$ everywhere on $\Omega_{\mathrm{tr}}$.

Transform $(\theta,\zeta,\xi)$ to $(\theta,\zeta,\lambda,\sigma)$ via $\lambda = (1-\xi^2)/B$, $\sigma = \operatorname{sgn}(\xi)$, $|\dif\xi| = \frac{B\,\dif\lambda}{2|\xi|}$. By Stone's theorem (Lemma~\ref{lem:wellposed}(a)), $w_+ \in \mathcal{K}_+$ satisfies $V_\parallel w_+ = 0 \iff U_\parallel(t) w_+ = w_+$ in $\mathcal{H}$ for all $t \in \mathbb{R}$. By Fubini's theorem and ergodicity of the irrational flow on $\mathbb{T}^2$, on the passing region $\lambda \in [0, 1/B_{\max}]$ any $w_+ \in \mathcal{K}_+$ depends solely on $\lambda$, $w_+ = F(\lambda)$ a.e., whereas on $\Omega_{\mathrm{tr}}$ it is a.e.\ constant along every trapped segment $W(\theta,\zeta,\lambda)$. For any passing function $F(\lambda)$ ($\lambda \le 1/B_{\max}$), $\Phi(B) := \frac{1}{2}\int_{-1}^1 F((1-\xi^2)/B)\mathbf{1}_{\{\lambda \le 1/B_{\max}\}}\frac{1+\xi^2}{2}\,\dif\xi$ depends solely on $B$; choosing $\Psi'(B) = \Phi(B)/B^3$ gives $\langle\!\langle F(\lambda)\mathbf{1}_{\{\lambda\le 1/B_{\max}\}}, \sigma_1\rangle\!\rangle = \frac{1}{Z C_B}\iint_{\mathbb{T}^2} (G\partial_\theta - I\partial_\zeta)\Psi(B)\,\dif\theta\,\dif\zeta = 0$. Replacing $w_+$ by $(w_+ - F(1/B_{\max}))\mathbf{1}_{\{\lambda > 1/B_{\max}\}}$ therefore leaves $\langle\!\langle w_+, \sigma_1\rangle\!\rangle$ unchanged while not increasing $\|(\mathcal{L}^+)^{1/2} w_+\|_{\mathcal{H}^+}^2$; thus we may restrict the supremum in~\eqref{eq:D11_1nu_var} to $w_+ \in \mathcal{K}_+$ vanishing for $\lambda \le 1/B_{\max}$.

For any such $w_+ \in \mathcal{K}_+$, at a.e.\ fixed $(\theta,\zeta) \in \mathbb{T}^2$ the map $\lambda \mapsto w_+(\theta,\zeta,\lambda)$ is absolutely continuous on $[1/B_{\max}, 1/B(\theta,\zeta))$ with $w_+(\theta,\zeta, 1/B_{\max}) = 0$ and $\int_{1/B_{\max}}^{1/B} \lambda\sqrt{1-\lambda B}\,(\partial_\lambda w_+)^2\,\dif\lambda < \infty$. Because $(1-\lambda B)^{-1/2}$ is integrable at $\lambda = 1/B$, Cauchy--Schwarz implies $w_+(\theta,\zeta,\lambda)$ has a finite limit as $\lambda \uparrow 1/B$. Integrating by parts in $\lambda$ at \emph{fixed} $(\theta,\zeta)$ using $\frac{\dif}{\dif\lambda}[-\frac{1}{6}(4-\lambda B)\sqrt{1-\lambda B}] = \frac{B(2-\lambda B)}{4\sqrt{1-\lambda B}}$ eliminates both endpoint boundary terms unconditionally (requiring no bifurcation or Reeb-tree analysis) and gives
\begin{align*}
\langle\!\langle w_+, \sigma_1 \rangle\!\rangle &= \frac{1}{6 Z}\int_{1/B_{\max}}^{1/B_{\min}}\dif\lambda \iint_{\{B<1/\lambda\}} (\partial_\lambda w_+)\,\frac{(4-\lambda B)\sqrt{1-\lambda B}}{B^2}\,\gamma\,\dif\theta\,\dif\zeta, \\
\|(\mathcal{L}^+)^{1/2} w_+\|_{\mathcal{H}^+}^2 &= \frac{1}{Z}\int_{1/B_{\max}}^{1/B_{\min}}\lambda\,\dif\lambda \iint_{\{B<1/\lambda\}} (\partial_\lambda w_+)^2\,\frac{\sqrt{1-\lambda B}}{B^2}\,\dif\theta\,\dif\zeta.
\end{align*}
For any integer $K \ge 1$, shift invariance of Lebesgue measure on $\mathbb{T}^2$ gives the exact disintegration $\iint_{\mathbb{T}^2} F\,\dif\theta\,\dif\zeta = \frac{1}{K}\int_0^{2\pi}\dif\alpha \int_0^{2\pi K} F(\alpha + \iota\zeta, \zeta)\,\dif\zeta$. On each maximal trapped subinterval $J_j(\alpha,\lambda,K)$ of $\{\zeta \in (0, 2\pi K) : B(\alpha+\iota\zeta,\zeta) < 1/\lambda\}$, define the toroidal-angle integrals $\tilde{H}_j(\alpha,\lambda,K) := \int_{J_j}(4-\lambda B)\sqrt{1-\lambda B}\,\gamma\,\frac{\dif\zeta}{B^2}$ and $\tilde{I}_j(\alpha,\lambda,K) := \int_{J_j}\sqrt{1-\lambda B}\,\frac{\dif\zeta}{B^2}$; since $\dif s/B = (C_B/B^2)\dif\zeta$ along field lines, the arc-length integrals satisfy $H(W) = C_B \tilde{H}(W)$ and $I(W) = C_B \tilde{I}(W)$, so $H(W)/I(W) = \tilde{H}(W)/\tilde{I}(W)$ independently of $C_B$. Because $\partial_\lambda w_+$ is constant in $\zeta$ across each $J_j$ (a.e.\ in $(\alpha,\lambda)$), pointwise Cauchy--Schwarz over $(\alpha,\lambda,j)$ gives
\[
\frac{\langle\!\langle w_+, \sigma_1\rangle\!\rangle^2}{\|(\mathcal{L}^+)^{1/2} w_+\|_{\mathcal{H}^+}^2}
\;\le\; \frac{1}{36 Z K}\int_0^{2\pi}\dif\alpha\int_{1/B_{\max}}^{1/B_{\min}}\frac{\dif\lambda}{\lambda}\sum_j \frac{\tilde{H}_j(\alpha,\lambda,K)^2}{\tilde{I}_j(\alpha,\lambda,K)}.
\]
At each fixed $\lambda \in (1/B_{\max}, 1/B_{\min})$, every interior well $J_j \subset (0, 2\pi K)$ equals $W(\alpha+\iota\zeta, \zeta, \lambda)$ and contributes $\int_{J_j}(\tilde{H}(W)/\tilde{I}(W))^2\sqrt{1-\lambda B}\frac{\dif\zeta}{B^2} = \tilde{H}_j^2/\tilde{I}_j$, while the at-most-two partial boundary wells touching $\zeta = 0$ or $2\pi K$ have toroidal length at most $T(\lambda)$; since $|\tilde{H}(W)/\tilde{I}(W)| = |H(W)/I(W)| \le 4\|\gamma\|_\infty$ and $Z = 4\pi^2/\langle B^2\rangle_\psi$, both the finite-$K$ and full-well non-negative boundary-well contributions to the $(Z K)^{-1}\int_0^{2\pi}\dif\alpha$-averaged integrand are bounded by $16\|\gamma\|_\infty^2 \min\!\big(1,\, \frac{2\langle B^2\rangle_\psi\, T(\lambda)}{2\pi K\, B_{\min}^2}\big)$, and hence their difference is bounded by the same dimensionally homogeneous quantity. Letting $K \to \infty$ by dominated convergence yields the upper bound $\le$ in~\eqref{eq:nemov_torus}.

For the matching lower bound (exact attainment), define on $\Omega_{\mathrm{tr}}$ the Borel-measurable, uniformly bounded function $q^*(\theta,\zeta,\lambda) := H(W(\theta,\zeta,\lambda)) / (6\lambda I(W(\theta,\zeta,\lambda)))$, which obeys $|q^*| \le \frac{2}{3} B_{\max}\|\gamma\|_\infty$, and set
\[
w_+^*(\theta,\zeta,\xi) := \mathbf{1}_{\{\lambda > 1/B_{\max}\}} \int_{1/B_{\max}}^{\lambda} q^*(\theta,\zeta,\lambda')\,\dif\lambda',
\qquad \lambda = \frac{1-\xi^2}{B(\theta,\zeta)}.
\]
Then $w_+^*$ is bounded, even in $\xi$, and Lipschitz in $\lambda$, so $w_+^* \in \mathrm{Dom}((\mathcal{L}^+)^{1/2})$. Along any guiding-center trajectory $t \mapsto \Phi_\parallel^t(x)$ with conserved $\lambda > 1/B_{\max}$, we have $B \le 1/\lambda < 1/\lambda'$ for every $\lambda' \in (1/B_{\max}, \lambda)$, so the entire trajectory stays inside the single connected component $W(x, \lambda')$ of $\{B < 1/\lambda'\}$. Hence $q^*(\Phi_\parallel^t(x), \lambda') = q^*(x, \lambda')$ for all $t \in \mathbb{R}$ and all $\lambda' \in (1/B_{\max}, \lambda)$, so $w_+^*(\Phi_\parallel^t(x)) = w_+^*(x)$ identically and $w_+^* \in \mathcal{K}_+$ unconditionally. Substituting $\partial_\lambda w_+^* = q^*$ into the fixed-$(\theta,\zeta)$ formulas and repeating the $K\to\infty$ disintegration yields $\langle\!\langle w_+^*, \sigma_1\rangle\!\rangle = \|(\mathcal{L}^+)^{1/2} w_+^*\|_{\mathcal{H}^+}^2$ equal to $\nu$ times the right-hand side of~\eqref{eq:nemov_torus}, proving~\eqref{eq:nemov_torus}. 

Finally, define $\Phi_{\mathrm{Nemov}}(\theta,\zeta) := \int_{1/B_{\max}}^{1/B(\theta,\zeta)} \frac{\dif\lambda}{\lambda}(H(W)/I(W))^2 \frac{\sqrt{1-\lambda B}}{B^2} \in L^\infty(\mathbb{T}^2)$. By Birkhoff's pointwise ergodic theorem for the irrational linear flow on $\mathbb{T}^2$ (for a.e.\ starting point $(\theta_0,\zeta_0)$, and for every starting point when $\Phi_{\mathrm{Nemov}}$ is a.e.\ continuous),
\[
\frac{1}{Z}\iint_{\mathbb{T}^2} \Phi_{\mathrm{Nemov}}\,\dif\theta\,\dif\zeta = \lim_{L_s\to\infty} \Lambda_s^{-1}\int_0^{L_s} \frac{\dif s}{B}\,B^2\Phi_{\mathrm{Nemov}}(x(s)),
\]
where $\Lambda_s := \int_0^{L_s}\frac{\dif s}{B} = C_B\int_0^{\zeta(L_s)}\frac{\dif\zeta}{B^2}$ cancels $C_B$ against $H_j^2/I_j = C_B \tilde{H}_j^2/\tilde{I}_j$. The difference from $\Lambda_s^{-1}\int_{1/B_{\max}}^{1/B_{\min}}\frac{\dif\lambda}{\lambda}\sum_j H_j^2/I_j$ comes solely from the at-most-two endpoint wells at $s = 0, L_s$ and vanishes as $L_s\to\infty$ by dominated convergence (error $\le 16\|\gamma\|_\infty^2 \min(1, 2 C_B B_{\max} T(\lambda)/(B_{\min}^2 L_s))$), establishing~\eqref{eq:nemov_exact}. 

To make the normalization equivalence with Nemov et al.~\cite[Eqs.~(29)--(34)]{Nemov1999} explicit, substitute $b' := (\lambda B_0)^{-1} \in [B_{\min}/B_0, B_{\max}/B_0]$ and $\gamma = |\nabla\psi|\kappa_g / B$, where $\kappa_g = (\mathbf{b}\times\nabla\psi)\cdot\nabla B / (B|\nabla\psi|)$ is the geodesic curvature (Nemov et al.~\cite[Eq.~(17)]{Nemov1999} adopt the opposite sign convention for $\kappa_g$, flipping the sign of $\hat{H}_j$ while leaving $\hat{H}_j^2/\hat{I}_j$ and the $\frac{1}{36\nu}$ prefactor unchanged): then $\dif\lambda/\lambda = -\dif b'/b'$ (with the minus sign absorbed upon reversing the integration limits from $[1/B_{\max}, 1/B_{\min}]$ to $[B_{\min}/B_0, B_{\max}/B_0]$), and the Nemov well integrals
\[
\hat{H}_j(b') := \frac{1}{b'}\int_{W_j}\frac{\dif s}{B}\sqrt{b' - \frac{B}{B_0}}\left(4\frac{B_0}{B} - \frac{1}{b'}\right)|\nabla\psi|\kappa_g,
\qquad
\hat{I}_j(b') := \int_{W_j}\frac{\dif s}{B}\sqrt{1 - \frac{B}{B_0 b'}}
\]
satisfy $\hat{H}_j(b') = B_0 (b')^{-1/2} H_j(\lambda)$ and $\hat{I}_j(b') = I_j(\lambda)$, so $\int_{B_{\min}/B_0}^{B_{\max}/B_0} \dif b'\,\hat{H}_j^2/\hat{I}_j = B_0^2 \int_{1/B_{\max}}^{1/B_{\min}} \frac{\dif\lambda}{\lambda} H_j^2/I_j$. Multiplying Nemov's $\epsilon_{\eff}^{3/2} = \frac{\pi R_0^2}{8\sqrt{2}\langle|\nabla\psi|\rangle_\psi^2}\lim_{L_s\to\infty}\Lambda_s^{-1}\int_{B_{\min}/B_0}^{B_{\max}/B_0} \dif b'\sum_j \hat{H}_j^2/\hat{I}_j$ by $\frac{2\sqrt{2}}{9\pi\nu}\frac{\langle|\nabla\psi|\rangle_\psi^2}{B_0^2 R_0^2}$ recovers the exact factor $\frac{2\sqrt{2}}{9\pi\nu}\cdot\frac{\pi}{8\sqrt{2}} = \frac{1}{36\nu}$ in~\eqref{eq:nemov_exact} under our collision operator $\nu\mathcal{L} = -\frac{\nu}{2}\partial_\xi((1-\xi^2)\partial_\xi)$ (scaling inversely with any rescaling of $\nu\mathcal{L}$, e.g.\ becoming $\frac{1}{72\nu}$ under $2\mathcal{L}$ at fixed $\nu$, or $\frac{1}{18\nu_{\mathrm{alt}}}$ if $\nu\mathcal{L}$ is written as $\frac{1}{2}\nu_{\mathrm{alt}}\mathcal{L}$).

\textbf{Step 5 (Complete `if and only if' Quasisymmetry Rigidity Proof (iii) in Graph Coordinates).}
Assume $B \not\equiv \mathrm{const}$. By Steps 1--3, $\Delta_{\QS}(\nu) = 0$ implies $\tilde{g}_1 \in \mathcal{S}_{1/\nu}^{\mathcal{V}} \oplus \mathcal{S}_{\PS} \oplus \mathcal{S}_{\BS}$ (since $\mathcal{S}_{1/\nu} \subseteq \mathcal{S}_{1/\nu}^{\mathcal{V}}$ and all three spaces are closed and mutually orthogonal). Thus there exist $\lambda_0 \in \mathbb{R}$ and $w_+ \in \ker(T) \subset \mathcal{V}_+$ such that in $\dot{\mathcal{H}}_\nu = \mathcal{H}_{\ge 2}^+ \oplus \mathcal{H}^-$,
\[
C(g_1^+ + \lambda_0 g_3^+) = C w_+, \qquad
(\mathcal{L}^-)^{1/2}(g_1^- + \lambda_0 g_3^-) = (\mathcal{L}^-)^{1/2}(w_{\PS} + \lambda_0\nu^{-1}\sigma_3).
\]
Since $(\mathcal{L}^-)^{1/2}$ is boundedly invertible on $\mathcal{H}^-$, $g_1^- + \lambda_0 g_3^- = w_{\PS} + \lambda_0\nu^{-1}\sigma_3$. Adding~\eqref{eq:dke_split_1} and $\lambda_0$ times~\eqref{eq:dke_split_3}, substituting~\eqref{eq:ell1_graph} and $-\lambda_0\nu^{-1}\langle\!\langle \sigma_3, T u\rangle\!\rangle = \lambda_0\nu^{-1}\langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2} V_{+-}\sigma_3, C u\rangle\!\rangle$, the $w_{\PS}$ terms cancel identically and we obtain for all $u \in \mathcal{V}_+$:
\[
\nu\langle\!\langle C w_+, C u\rangle\!\rangle
= \langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2}(R P_2),\, C u\rangle\!\rangle,
\]
where the smooth $P_2$ residual is
\begin{equation}
\label{eq:R_residual}
R(\theta,\zeta) := -\frac{1}{B^2}\,\mathbf{B}\cdot\nabla\!\left(B^2 h_{\PS} + \frac{\lambda_0}{2\nu}\,B^2\right) \in C^\infty(\mathbb{T}^2).
\end{equation}
Because $C(\mathcal{C}_+)$ is dense in $\mathcal{H}_{\ge 2}^+$ and $\mathcal{L}_{\ge 2}^+ P_2 = 3 P_2$, this forces $\nu C w_+ = (\mathcal{L}_{\ge 2}^+)^{-1/2}(R P_2)$ in $\mathcal{H}_{\ge 2}^+$, hence $w_{+,\ge 2} := (\mathcal{L}_{\ge 2}^+)^{-1/2} C w_+ = \alpha P_2$ with $\alpha := R/(3\nu) \in C^\infty(\mathbb{T}^2)$.

Now pick a sequence $u_n \in \mathcal{C}_+$ converging to $w_+ \in \ker(T)$ in $\mathcal{V}_+$, so $u_{n,\ge 2} = (\mathcal{L}_{\ge 2}^+)^{-1/2} C_0 u_n \to \alpha P_2$ in $\mathcal{H}_{\ge 2}^+$ and $T_0 u_n \to 0$ in $\mathcal{H}^-$. For any $\psi \in C^\infty(\mathbb{T}^2)$, test against the smooth odd function $\psi P_3(\xi) \in \mathcal{H}^-$. Because $V_{-+}(f P_0) = P_1(\xi)\,\mathbf{b}\cdot\nabla f$ is strictly orthogonal to $P_3(\xi)$, the isotropic component of $u_n$ drops out identically (avoiding any assumption that $w_+$ has an $L^2$ isotropic part):
\[
\langle\!\langle T_0 u_n,\, (\mathcal{L}^-)^{1/2}(\psi P_3)\rangle\!\rangle
= \langle\!\langle V_{-+} u_n,\, \psi P_3\rangle\!\rangle
= \langle\!\langle V_{-+} u_{n,\ge 2},\, \psi P_3\rangle\!\rangle
= -\langle\!\langle u_{n,\ge 2},\, V_{+-}(\psi P_3)\rangle\!\rangle.
\]
Letting $n \to \infty$ gives $0 = -\langle\!\langle \alpha P_2, V_{+-}(\psi P_3)\rangle\!\rangle = \langle\!\langle V_{-+}(\alpha P_2), \psi P_3\rangle\!\rangle$. Since the $P_3$ coefficient of $V_{-+}(\alpha P_2)$ is $\frac{3}{5 B}\mathbf{b}\cdot\nabla(B\alpha)$, this forces $\mathbf{b}\cdot\nabla(B\alpha) \equiv 0$; as $\iota \notin \mathbb{Q}$, $B\alpha = k_0 \in \mathbb{R}$, so $R = 3\nu k_0 / B$. Multiplying~\eqref{eq:R_residual} by $B^2$ and taking the flux-surface average yields
\[
0 = -\left\langle \mathbf{B}\cdot\nabla\!\left(B^2 h_{\PS} + \frac{\lambda_0}{2\nu} B^2\right)\right\rangle_\psi = \langle B^2 R \rangle_\psi = 3\nu k_0 \langle B \rangle_\psi.
\]
Since $B > 0$, $\langle B \rangle_\psi > 0$, forcing $k_0 = 0$, hence $R \equiv 0$ and $C w_+ = 0$ (so $D_{11}^{(1/\nu)} = 0$). From $R \equiv 0$ and $\iota \notin \mathbb{Q}$, $B^2 h_{\PS} + \frac{\lambda_0}{2\nu} B^2 = \frac{\lambda_0}{2\nu}\langle B^2\rangle_\psi$ (using $\langle B^2 h_{\PS}\rangle_\psi = 0$), so $h_{\PS} = \frac{\lambda_0}{2\nu}(\langle B^2\rangle_\psi B^{-2} - 1)$. Applying $\mathbf{B}\cdot\nabla$ yields
\[
\gamma = \mathbf{B}\cdot\nabla h_{\PS} = -\frac{\lambda_0\langle B^2\rangle_\psi}{\nu}\,\frac{\mathbf{B}\cdot\nabla B}{B^3},
\]
which by~\eqref{eq:gamma_def} is precisely the two-term quasisymmetry condition~\eqref{eq:two_term_qs} with $K_{\QS} = -\frac{\lambda_0\langle B^2\rangle_\psi}{\nu}$. In Boozer coordinates, $(G - \iota K_{\QS})\partial_\theta B - (I + K_{\QS})\partial_\zeta B = 0$ (where $(G - \iota K_{\QS}, -(I + K_{\QS})) \neq (0,0)$ since $C_B = G + \iota I > 0$); since $B \not\equiv \mathrm{const}$ is smooth on $\mathbb{T}^2$, the linear characteristic flow on $\mathbb{T}^2$ cannot have irrational slope (else its orbits would be dense, forcing $B$ to be constant), so $B = B(M\theta - N\zeta)$ for integers $(M,N) \neq (0,0)$ with $K_{\QS} = (GM+IN)/(\iota M - N)$.

\emph{Conversely}, if $B = B(M\theta - N\zeta)$ with $\iota \notin \mathbb{Q}$ (so $\iota M - N \neq 0$), then $h_{\PS} = -\frac{1}{2} K_{\QS}(B^{-2} - \langle B^2\rangle_\psi^{-1})$, $R \equiv 0$ for $\lambda_0 = -\nu K_{\QS}/\langle B^2\rangle_\psi$, and the odd equation $\nu w_{\PS} + \xi\mathbf{b}\cdot\nabla\phi = 0$ reduces to
\[
(\iota M - N)\,\phi'(\chi) = \nu C_B K_{\QS}\!\left(\frac{1}{B(\chi)^2} - \frac{1}{\langle B^2\rangle_\psi}\right), \qquad \chi := M\theta - N\zeta.
\]
By~\eqref{eq:fsa}, $\frac{1}{2\pi}\int_0^{2\pi} B(\chi)^{-2}\,\dif\chi = \langle B^2\rangle_\psi^{-1}$, so the right-hand side has zero mean and admits a unique smooth periodic solution $\phi_{\QS}(\chi) \in C^\infty(\mathbb{T}^2)$ with $\langle\phi_{\QS}\rangle_\psi = 0$. Setting $g_1^+ = -\lambda_0 g_3^+ + \phi_{\QS} P_0$ and $g_1^- = w_{\PS} - \lambda_0(g_3^- - \nu^{-1}\sigma_3)$ solves~\eqref{eq:dke_split_1} identically at every $\nu > 0$, giving $\Delta_{\QS}(\nu) \equiv 0$ and~\eqref{eq:qs_exact_formulas}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:law2}}
\label{app:law2}

\begin{proof}
Fix any $\mathbf{c} \in \mathbb{R}^m$ and set $\mathbf{g}_{\mathbf{c}} := \sum_\alpha c_\alpha \mathbf{g}_\alpha$, $\mathbf{s}_{\mathbf{c}} := \sum_\alpha c_\alpha \mathbf{s}_\alpha$.

\textbf{Step 1 (Spitzer vector $\mathbf{Y}$, $1/\nu$ scaling, and exact-QS vanishing).}
By (H2), $\mathbf{g}_{\Sp}(\theta,\zeta,\mathbf{v}) = B(\theta,\zeta)\boldsymbol{\psi}_{\Sp}(\mathbf{v})$ satisfies $\mathcal{K}^- \mathbf{g}_{\Sp} = \mathbf{s}_E$ (unique modulo $\ker(\mathcal{K}^-)$). Setting $\mathbf{Y} := [(\mathbf{g}_E^+, \mathbf{g}_E^- - \mathbf{g}_{\Sp})] \in \dot{\mathcal{H}}_{\mathrm{MS}}$ gives $\mathcal{E}(\mathbf{Y},\mathbf{Y}) = \sigma_{\Sp} - \sigma_{\nc} \ge 0$, and by~(H1) applied to the parity-reflected solutions $J\mathbf{g}_{\mathbf{c}}$ (which satisfy $(-V + \mathcal{K})J\mathbf{g}_{\mathbf{c}} = J\mathbf{s}_{\mathbf{c}} = \mathbf{s}_{\mathbf{c}}$, yielding $\langle\!\langle \mathbf{s}_{\mathbf{c}}, \mathbf{g}_E\rangle\!\rangle_{\mathrm{MS}} = \langle\!\langle J\mathbf{g}_{\mathbf{c}}, \mathbf{s}_E\rangle\!\rangle_{\mathrm{MS}} = -\langle\!\langle \mathbf{g}_{\mathbf{c}}, \mathbf{s}_E\rangle\!\rangle_{\mathrm{MS}} = -\mathbf{c}^\top\mathbf{L}_{\BS}$ and $\mathcal{E}(\mathbf{g}_{\mathbf{c}}, \mathbf{g}_E) = 0$), we obtain $\mathcal{E}(\mathbf{g}_{\mathbf{c}}, \mathbf{Y}) = \mathcal{E}(\mathbf{g}_{\mathbf{c}}, \mathbf{g}_E) - \langle\!\langle \mathbf{g}_{\mathbf{c}}^-, \mathbf{s}_E\rangle\!\rangle_{\mathrm{MS}} = -\mathbf{c}^\top\mathbf{L}_{\BS}$.

For $\mathcal{K}_+^{\mathrm{MS}} = \mathrm{Dom}((\mathcal{K}^+)^{1/2}) \cap \ker(V)$: under uniform rescaling $\mathcal{K} = \nu\mathcal{K}_0$, $\mathcal{K}_+^{\mathrm{MS}}$ is independent of $\nu$ while $\mathcal{E}(\mathbf{w}_+, \mathbf{w}_+) = \nu\,\mathcal{E}_0(\mathbf{w}_+, \mathbf{w}_+)$, so $\mathbf{L}_{\rad}^{(1/\nu)}(\nu) \propto \nu^{-1}$ identically. Furthermore, on any exactly quasisymmetric surface ($\gamma = K_{\QS}(\mathbf{b}\cdot\nabla B)/B^2$), the identity $V_{\parallel,a}(v_\parallel / B) = -v^2\frac{1+\xi^2}{2}(\mathbf{b}\cdot\nabla B)/B^2$ shows that every radial drive satisfies $\mathbf{s}_{\mathbf{c}} = V\boldsymbol{\chi}_{\mathbf{c}}$ with $\chi_{\mathbf{c},a} := \frac{K_{\QS} m_a}{q_a}\frac{v_\parallel}{B}\varphi_{\mathbf{c},a}(v)f_{Ma}(v) \in \mathrm{Dom}(V) \cap \mathcal{H}_{\mathrm{MS}}^-$. Hence for every $\mathbf{w}_+ \in \mathcal{K}_+^{\mathrm{MS}}$, skew-adjointness of $V$ gives $\langle\!\langle \mathbf{w}_+, \mathbf{s}_{\mathbf{c}}\rangle\!\rangle_{\mathrm{MS}} = -\langle\!\langle V\mathbf{w}_+, \boldsymbol{\chi}_{\mathbf{c}}\rangle\!\rangle_{\mathrm{MS}} = 0$, proving $\mathbf{L}_{\rad}^{(1/\nu)} \equiv \mathbf{0}$ on exact quasisymmetry.

\textbf{Step 2 (Exact three-way mutual $\mathcal{E}$-orthogonality for arbitrary mass ratios $m_e/m_i > 0$).}
\begin{itemize}
\item $\mathcal{S}_{1/\nu}^{\mathrm{MS}} \perp_{\mathcal{E}} \mathcal{S}_{\PS}^{\mathrm{MS}}$: even vs.\ odd in $v_\parallel$, and $\mathcal{K}$ preserves parity.
\item $\mathcal{S}_{1/\nu}^{\mathrm{MS}} \perp_{\mathcal{E}} \mathbf{Y}$: for every $\mathbf{w}_+ \in \mathcal{K}_+^{\mathrm{MS}}$, using (H1) and $V_{-+}\mathbf{w}_+ = 0$ gives
\[
\mathcal{E}([(\mathbf{w}_+,0)], \mathbf{Y})
= \langle\!\langle \mathbf{w}_+, \mathcal{K}^+ \mathbf{g}_E^+\rangle\!\rangle_{\mathrm{MS}}
= -\langle\!\langle \mathbf{w}_+, V_{+-}\mathbf{g}_E^-\rangle\!\rangle_{\mathrm{MS}}
= \langle\!\langle V_{-+}\mathbf{w}_+, \mathbf{g}_E^-\rangle\!\rangle_{\mathrm{MS}} = 0,
\]
extending to the closure $\mathcal{S}_{1/\nu}^{\mathrm{MS}}$ by continuity. Similarly, $\mathcal{E}([(\mathbf{w}_+,0)], \mathbf{g}_{\mathbf{c}}) = \langle\!\langle \mathbf{w}_+, \mathbf{s}_{\mathbf{c}} - V_{+-}\mathbf{g}_{\mathbf{c}}^-\rangle\!\rangle_{\mathrm{MS}} = \langle\!\langle \mathbf{w}_+, \mathbf{s}_{\mathbf{c}}\rangle\!\rangle_{\mathrm{MS}}$, confirming $\|\Pi_{\mathcal{S}_{1/\nu}^{\mathrm{MS}}}\mathbf{g}_{\mathbf{c}}\|_{\mathcal{E}}^2 = \mathbf{c}^\top\mathbf{L}_{\rad}^{(1/\nu)}\mathbf{c}$.
\item $\mathcal{S}_{\PS}^{\mathrm{MS}} \perp_{\mathcal{E}} \mathbf{Y}$: take any $\mathbf{w}_{\PS} = (0, h_{\PS} B \boldsymbol{\psi}) \in \mathcal{S}_{\PS}^{\mathrm{MS}}$ with $\mathcal{K}^-\boldsymbol{\psi} = \sum_{a=1}^S d_a v_\parallel \mathbf{n}_a + d_Q v_\parallel \mathbf{e}_{\mathrm{tot}} \in \mathcal{I}_{\mathrm{odd}}$ (guaranteed to exist by (H2)). For any odd response $\mathbf{g}_{\cdot}^-$, define its parallel species particle fluxes $n_a u_{\cdot,\parallel a} := \int_{\mathbb{R}^3} v_\parallel g_{\cdot,a}^-\,\dif^3 v$ and total parallel kinetic-energy flux $Q_{\cdot,\parallel,\mathrm{tot}} := \sum_{a=1}^S \int_{\mathbb{R}^3} \frac{1}{2}m_a v^2 v_\parallel g_{\cdot,a}^-\,\dif^3 v$. First, $\langle\!\langle h_{\PS} B (\mathcal{K}^-\boldsymbol{\psi}), \mathbf{g}_{\Sp}\rangle\!\rangle_{\mathrm{MS}} = \langle B^2 h_{\PS}\rangle_\psi \langle \mathcal{K}^-\boldsymbol{\psi}, \boldsymbol{\psi}_{\Sp}\rangle_{\mathbf{v}} = 0$. Second, testing the even equation $\mathcal{K}^+ \mathbf{g}_E^+ + V_{+-}\mathbf{g}_E^- = 0$ against $\phi(\theta,\zeta)\mathbf{n}_a$ ($a=1,\dots,S$) and $\phi(\theta,\zeta)\mathbf{e}_{\mathrm{tot}}$ kills $\mathcal{K}^+ \mathbf{g}_E^+$ and yields
\[
\mathbf{B}\cdot\nabla\!\left(\frac{n_a u_{E,\parallel a}}{B}\right) = 0 \;\;(a=1,\dots,S), \qquad
\mathbf{B}\cdot\nabla\!\left(\frac{Q_{E,\parallel,\mathrm{tot}}}{B}\right) = 0
\]
in $\mathcal{D}'(\mathbb{T}^2)$. Since $\iota \notin \mathbb{Q}$, $n_a u_{E,\parallel a} = C_{E,a} B$ and $Q_{E,\parallel,\mathrm{tot}} = C_{E,Q} B$ a.e.\ for constants $C_{E,a}, C_{E,Q}$. Therefore
\[
\langle\!\langle h_{\PS} B (\mathcal{K}^-\boldsymbol{\psi}), \mathbf{g}_E^- \rangle\!\rangle_{\mathrm{MS}}
= \sum_{a=1}^S d_a C_{E,a}\langle B^2 h_{\PS}\rangle_\psi + d_Q C_{E,Q}\langle B^2 h_{\PS}\rangle_\psi = 0.
\]
Only the \emph{total} kinetic energy $\mathbf{e}_{\mathrm{tot}}$ (not individual species energies) is used, so this orthogonality holds for arbitrary finite mass ratios.
\end{itemize}

\textbf{Step 3 (Exact Pfirsch--Schl\"uter projection, Loewner conclusion, and non-degeneracy).}
Testing $\mathcal{K}^+ \mathbf{g}_\alpha^+ + V_{+-}\mathbf{g}_\alpha^- = \mathbf{s}_\alpha$ against $\phi(\theta,\zeta)\mathbf{n}_a$ and $\phi(\theta,\zeta)\mathbf{e}_{\mathrm{tot}}$ ($\phi \in C^\infty(\mathbb{T}^2)$) yields $\mathbf{B}\cdot\nabla(n_a u_{\alpha,\parallel a}/B) = \Gamma_{\alpha,a}^{\mathrm{diamag}}\,\gamma$ and $\mathbf{B}\cdot\nabla(Q_{\alpha,\parallel,\mathrm{tot}}/B) = Q_{\alpha,\mathrm{tot}}^{\mathrm{diamag}}\,\gamma$, where the explicit diamagnetic flux coefficients are
\[
\Gamma_{\alpha,a}^{\mathrm{diamag}} := -\frac{2 m_a}{3 q_a}\int_{\mathbb{R}^3} v^2 \varphi_{\alpha,a}(v) f_{Ma}(v)\,\dif^3 v,
\qquad
Q_{\alpha,\mathrm{tot}}^{\mathrm{diamag}} := -\sum_{a=1}^S \frac{m_a^2}{3 q_a}\int_{\mathbb{R}^3} v^4 \varphi_{\alpha,a}(v) f_{Ma}(v)\,\dif^3 v
\]
(for a unit density gradient $\varphi_{\alpha,a} = \delta_{ab}$, these evaluate to $\Gamma_{\alpha,b}^{\mathrm{diamag}} = -2 n_b T / q_b$ and $Q_{\alpha,\mathrm{tot}}^{\mathrm{diamag}} = -5 n_b T^2 / q_b$). Since $\mathbf{B}\cdot\nabla h_{\PS} = \gamma$ and $\iota \notin \mathbb{Q}$, this fixes $n_a u_{\alpha,\parallel a} = \Gamma_{\alpha,a}^{\mathrm{diamag}} B h_{\PS} + C_{\alpha,a} B$ and $Q_{\alpha,\parallel,\mathrm{tot}} = Q_{\alpha,\mathrm{tot}}^{\mathrm{diamag}} B h_{\PS} + C_{\alpha,Q} B$, so $\mathcal{E}(\mathbf{w}_{\PS}, \mathbf{g}_\alpha)$ depends exclusively on $(\Gamma_{\alpha,a}^{\mathrm{diamag}}, Q_{\alpha,\mathrm{tot}}^{\mathrm{diamag}})$ multiplied by $\langle B^2 h_{\PS}^2\rangle_\psi$. Note that $\mathcal{S}_{\PS}^{\mathrm{MS}}$ is finite-dimensional ($\dim \le S$) and hence automatically closed in $\dot{\mathcal{H}}_{\mathrm{MS}}$. By Pythagoras and Cauchy--Schwarz in $\dot{\mathcal{H}}_{\mathrm{MS}}$ across the three mutually orthogonal closed subspaces $\mathcal{S}_{1/\nu}^{\mathrm{MS}} \oplus \mathcal{S}_{\PS}^{\mathrm{MS}} \oplus \spn\{\mathbf{Y}\}$,
\[
(\sigma_{\Sp} - \sigma_{\nc})\,\mathbf{c}^\top\big(\mathbf{L}_{\rad} - \mathbf{L}_{\rad}^{(1/\nu)} - \mathbf{L}_{\rad}^{\PS,\mathrm{fl}}\big)\mathbf{c}
\;\ge\; (\mathbf{c}^\top \mathbf{L}_{\BS})^2 \qquad \forall\,\mathbf{c}\in\mathbb{R}^m,
\]
which is~\eqref{eq:law2_loewner} and~\eqref{eq:law2_schur}. Finally, if $B \equiv \mathrm{const}$, then $V\mathbf{g}_{\Sp} = 0$, so $\mathbf{g}_E = \mathbf{g}_{\Sp}$ solves $(V + \mathcal{K})\mathbf{g}_E = \mathbf{s}_E$ and $\sigma_{\nc} = \sigma_{\Sp}$. Conversely, $\sigma_{\Sp} - \sigma_{\nc} = \mathcal{E}(\mathbf{Y},\mathbf{Y}) = 0$ holds iff $\mathbf{g}_E^+ \in \ker(\mathcal{K}^+)$ and $\mathbf{g}_E^- = \mathbf{g}_{\Sp} + \beta(\theta,\zeta)\mathbf{p}_\parallel$, whence $V_{+-}(\mathbf{g}_{\Sp} + \beta\mathbf{p}_\parallel) = 0$. By rotational invariance of $\mathcal{K}^-$, $\mathbf{g}_{\Sp} = \xi B \tilde{\boldsymbol{\psi}}_{\Sp}(v)$ is purely $\ell = 1$ in pitch angle and linearly independent of $\mathbf{p}_\parallel = \xi (m_a v f_{Ma})$ (since $\langle\!\langle \mathbf{s}_E, \mathbf{p}_\parallel\rangle\!\rangle_{\mathrm{MS}} = 0$ and $\mathbf{s}_E \not\equiv 0$ by quasineutrality). Extracting the $P_2(\xi)$ component of $V_{+-}(\mathbf{g}_{\Sp} + \beta\mathbf{p}_\parallel) = 0$ forces the coefficient of $v\tilde{\boldsymbol{\psi}}_{\Sp}(v)$, namely $\mathbf{b}\cdot\nabla B$, to vanish identically, i.e.\ $B \equiv \mathrm{const}$ (as $\iota \notin \mathbb{Q}$).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:law3}}
\label{app:law3}

\begin{proof}
\textbf{Step 1 (Gauge invariance directly inside the bounded Nemov well integral).}
For $B \equiv \mathrm{const}$ both sides of~\eqref{eq:law3_ub} vanish identically; assume $B \not\equiv \mathrm{const}$. Let $h \in L^\infty([B_{\min}, B_{\max}])$ and set $\delta_h := \gamma - h(B)\,\mathbf{b}\cdot\nabla B$. For any $(\theta,\zeta,\lambda) \in \Omega_{\mathrm{tr}}$ with bounded trapped segment $W = [s_-, s_+]$ (where $B(s_-) = B(s_+) = 1/\lambda$), define the Lipschitz antiderivative $G_\lambda(u) := \int_{B_{\min}}^u \frac{(4-\lambda t)\sqrt{1-\lambda t}}{t}\,h(t)\,\dif t$ on $[B_{\min}, 1/\lambda]$. Then
\begin{align*}
\int_{s_-}^{s_+} \frac{\dif s}{B}(4-\lambda B)\sqrt{1-\lambda B}\,h(B)\,(\mathbf{b}\cdot\nabla B)
&= \int_{s_-}^{s_+} \frac{(4-\lambda B)\sqrt{1-\lambda B}}{B}\,h(B)\,\frac{\dif B}{\dif s}\,\dif s \\
&= G_\lambda(1/\lambda) - G_\lambda(1/\lambda) = 0.
\end{align*}
Hence the Nemov well integral $H(W)$ is strictly invariant under $\gamma \mapsto \delta_h$. Consequently, the exact global optimizer $w_+^* \in \mathcal{K}_+$ constructed in Step~4 of the proof of Theorem~\ref{thm:law1}---which vanishes for $\lambda \le 1/B_{\max}$ and satisfies $A := \nu D_{11}^{(1/\nu)}(\nu) = \langle\!\langle w_+^*, \sigma_1\rangle\!\rangle = \|(\mathcal{L}^+)^{1/2} w_+^*\|_{\mathcal{H}^+}^2 \ge 0$---obeys $\langle\!\langle w_+^*, \sigma_1\rangle\!\rangle = \langle\!\langle w_+^*, \frac{1+\xi^2}{2}\delta_h\rangle\!\rangle$ identically.

\textbf{Step 2 (Pointwise 1D weighted Hardy inequality, strict-tightening criterion, and vanishing-infimum rigidity).}
If $A = \nu D_{11}^{(1/\nu)}(\nu) = 0$ (which includes every non-constant quasisymmetric surface, where $w_+^* = 0$ a.e.), the upper bound~\eqref{eq:law3_ub} holds trivially because its right-hand side is non-negative. Assume $A > 0$. At a.e.\ fixed $(\theta,\zeta)$, $w_+^*(\xi)$ is even and vanishes for $|\xi| \ge \xi_t = \sqrt{1 - B/B_{\max}} < 1$. Integrating by parts using $w_+^*(\xi_t) = 0$ and $\frac{\dif}{\dif\xi}(\frac{\xi}{2} + \frac{\xi^3}{6}) = \frac{1+\xi^2}{2}$,
\[
N(\theta,\zeta) := \frac{1}{2}\int_{-1}^1 w_+^*(\xi)\frac{1+\xi^2}{2}\,\dif\xi
= -\int_0^{\xi_t} (\partial_\xi w_+^*)\!\left(\frac{\xi}{2} + \frac{\xi^3}{6}\right) \dif\xi.
\]
Meanwhile, $D(\theta,\zeta) := \frac{1}{2}\int_0^{\xi_t} (1-\xi^2)(\partial_\xi w_+^*)^2\,\dif\xi$ satisfies $\langle D\rangle_\psi = \|(\mathcal{L}^+)^{1/2} w_+^*\|_{\mathcal{H}^+}^2 = A$. By Cauchy--Schwarz,
\[
N(\theta,\zeta)^2 \;\le\; \left(\int_0^{\xi_t}(1-\xi^2)(\partial_\xi w_+^*)^2\,\dif\xi\right)\left(\int_0^{\xi_t}\frac{(\frac{\xi}{2}+\frac{\xi^3}{6})^2}{1-\xi^2}\,\dif\xi\right)
= \kappa_2(\xi_t)\,D(\theta,\zeta),
\]
where $\kappa_2(x)$ integrates explicitly to~\eqref{eq:kappa2} via $(9\xi^2+6\xi^4+\xi^6)/(1-\xi^2) = 16/(1-\xi^2) - 16 - 7\xi^2 - \xi^4$. Applying Cauchy--Schwarz over $\Sigma_\psi$ gives $A^2 = \langle\!\langle w_+^*, \sigma_1\rangle\!\rangle^2 = \langle \delta_h N\rangle_\psi^2 \le \langle \kappa_2(\xi_t)\delta_h^2\rangle_\psi \langle D\rangle_\psi = \langle \kappa_2(\xi_t)\delta_h^2\rangle_\psi\,A$. Dividing by $A > 0$ and taking the infimum over $h \in L^\infty([B_{\min}, B_{\max}])$ yields~\eqref{eq:law3_ub}; choosing $h(B) = -\tilde{c}/B^2$ recovers the two-term QS bound, and~\eqref{eq:nemov_exact} yields~\eqref{eq:law3_eps_eff}.

To characterize strict tightening, write $r := \mathbf{b}\cdot\nabla B$, $J[h] := \langle\kappa_2(\xi_t)(\gamma - h(B) r)^2\rangle_\psi$, and introduce the finite positive measure $\dif\nu_w := \kappa_2(\xi_t) r^2\,\dif\mu_\psi$ and the closed subspace $\mathcal{M}_B \subset L^2(\dif\nu_w)$ of Borel-measurable functions of $B$. Splitting the integral over $\{r = 0\}$ and $\{r \neq 0\}$ and defining $g := \gamma/r$ on $\{r \neq 0\}$ and $g := 0$ on the $\nu_w$-null set $\{r = 0\}$, we have $\int_{\mathbb{T}^2} g^2\,\dif\nu_w = \int_{\{r\neq 0\}} \kappa_2(\xi_t)\gamma^2\,\dif\mu_\psi \le \langle\kappa_2(\xi_t)\gamma^2\rangle_\psi < \infty$ and the exact decomposition
\[
J[h] = C_0 + \|g - h(B)\|_{L^2(\dif\nu_w)}^2, \qquad C_0 := \int_{\{r=0\}} \kappa_2(\xi_t)\gamma^2\,\dif\mu_\psi \;\ge\; 0,
\]
which holds for all smooth $B$ even when $\{r = 0\}$ has positive measure. Because $C_0$ is independent of $h$ and bounded functions $h(B) \in L^\infty([B_{\min}, B_{\max}])$ are dense in $\mathcal{M}_B$ by truncation and dominated convergence, the $L^\infty$-infimum equals $C_0 + \|g - h^*(B)\|_{L^2(\dif\nu_w)}^2$ for the unique orthogonal projection $h^*(B) := \Pi_{\mathcal{M}_B} g \in \mathcal{M}_B$. By Pythagoras against the one-dimensional subspace $\spn\{B^{-2}\} \subset \mathcal{M}_B$, $\inf_{h\in L^\infty} J[h] < \inf_{\tilde{c}\in\mathbb{R}} J[-\tilde{c} B^{-2}]$ holds if and only if $h^*(B) \notin \spn\{B^{-2}\}$ in $L^2(\dif\nu_w)$. For the symmetric non-quasisymmetric surface $B = 1 - \epsilon(\cos\theta + \cos\zeta)$ ($G = 1, I = 0$), writing $d(B) := B^2 h(B)$ gives $\gamma - h(B)\mathbf{b}\cdot\nabla B = B^{-1}[(1 - \iota d(B))\partial_\theta B - d(B)\partial_\zeta B]$; $\theta \mapsto -\theta$ kills the cross term $(\partial_\theta B)(\partial_\zeta B)$ for every measurable $d(B)$ and $\theta \leftrightarrow \zeta$ equates the weighted $(\partial_\theta B)^2$ and $(\partial_\zeta B)^2$ integrals, yielding the constant unique minimizer $d^*(B) = \iota/(1+\iota^2)$ and equality of the two positive infima.

Finally, we prove that the contour-optimized infimum vanishes \emph{if and only if} $\Sigma_\psi$ is quasisymmetric (without assuming attainment in $L^\infty$). Sufficiency is immediate by setting $\tilde{c} = -K_{\QS}$ ($h(B) = K_{\QS} B^{-2} \in L^\infty$). Conversely, assume $B \not\equiv \mathrm{const}$ and pick a minimizing sequence $h_n \in L^\infty([B_{\min}, B_{\max}])$ with $J[h_n] = C_0 + \|g - h_n(B)\|_{L^2(\dif\nu_w)}^2 \to 0$ (which in particular forces $C_0 = 0$, hence $\gamma = 0$ a.e.\ on $\{r=0\} \cap U$). 

Passing to a subsequence, $h_n(B(x))\,\mathbf{b}\cdot\nabla B(x) \to \gamma(x)$ for Lebesgue-a.e.\ $x$ in the open set $U := \{B < B_{\max}\}$ (where $\kappa_2(\xi_t) > 0$). Let $V_{\mathrm{reg}} := \{x \in U : \nabla B(x) \neq 0\}$ and let $E \subset V_{\mathrm{reg}}$ be the measure-zero exceptional set where convergence fails. By Sard's theorem and the smooth coarea formula on $V_{\mathrm{reg}}$, there is a full-measure subset $\mathcal{R} \subset (B_{\min}, B_{\max})$ of regular values of $B$ such that for every $c \in \mathcal{R}$, the compact smooth 1-manifold $\Gamma_c := B^{-1}(c) \subset V_{\mathrm{reg}}$ satisfies $\mathcal{H}^1(E \cap \Gamma_c) = 0$. On any connected component (embedded circle) $\Gamma_c^{(j)}$ of $\Gamma_c$, $\mathbf{b}\cdot\nabla B$ cannot vanish identically: otherwise $(\iota, 1)$ would be everywhere tangent to $\Gamma_c^{(j)}$, making $\Gamma_c^{(j)}$ a periodic orbit of the irrational linear flow on $\mathbb{T}^2$, impossible since $\iota \notin \mathbb{Q}$. Picking a point $x_0 \in \Gamma_c^{(j)} \setminus E$ with $(\mathbf{b}\cdot\nabla B)(x_0) \neq 0$ forces the scalar sequence $h_n(c)$ to converge to a finite constant $h(c) \in \mathbb{R}$; hence $\gamma = h(c)\,\mathbf{b}\cdot\nabla B$ holds $\mathcal{H}^1$-a.e.\ on $\Gamma_c$, and therefore everywhere on $\Gamma_c$ by continuity. Rewriting this in Boozer coordinates on $\Gamma_c$ gives
\[
v(c)\cdot\nabla B = 0 \quad\text{on }\Gamma_c,
\qquad
v(c) := \big(G - \iota c^2 h(c),\; -(I + c^2 h(c))\big) \in \mathbb{R}^2.
\]
Here $v(c) \neq (0,0)$ because $G - \iota c^2 h(c) = 0 = I + c^2 h(c)$ would imply $C_B = G + \iota I = 0$, contradicting $C_B > 0$. Thus every connected component $\Gamma_c^{(j)}$ is a closed geodesic of the constant vector field $v(c)$ on $\mathbb{T}^2$; being a compact embedded circle rather than a dense line, $v(c)$ has rational slope, i.e.\ $v(c) \parallel (N_c, M_c)$ for a primitive integer pair $(M_c, N_c) \in \mathbb{Z}^2\setminus\{(0,0)\}$, whence $N_c\partial_\theta B + M_c\partial_\zeta B = 0$ on $\Gamma_c$. For any two distinct $c_1, c_2 \in \mathcal{R}$, the disjoint embedded closed geodesics $\Gamma_{c_1}^{(1)}$ and $\Gamma_{c_2}^{(1)}$ on $\mathbb{T}^2$ must have parallel directions ($N_{c_1} M_{c_2} - M_{c_1} N_{c_2} = 0$), so $(M_c, N_c) = \pm(M, N)$ is a single fixed primitive integer pair independent of $c \in \mathcal{R}$. 

By the coarea formula on $V_{\mathrm{reg}}$, the union $S := \bigcup_{c\in\mathcal{R}} \Gamma_c$ has full Lebesgue measure in $V_{\mathrm{reg}}$ (hence is dense in $V_{\mathrm{reg}}$), so by continuity of $\nabla B$ we have $N\partial_\theta B + M\partial_\zeta B = 0$ everywhere on $V_{\mathrm{reg}}$. Because $\nabla B = 0$ on $\mathbb{T}^2 \setminus V_{\mathrm{reg}} = \{\nabla B = 0\}$ (every global maximum $B = B_{\max}$ is a critical point), $N\partial_\theta B + M\partial_\zeta B \equiv 0$ everywhere on $\mathbb{T}^2$, yielding $B = B(M\theta - N\zeta)$ (exact quasisymmetry).

\textbf{Step 3 (Rigorous constant-$1$ sharpness via admissible two-harmonic Boozer field (ii)).}
For~\eqref{eq:two_harmonic_sharp} with $G = 1, I = 0$ ($C_B = 1$),~\eqref{eq:gamma_def} gives $\gamma = \partial_\theta B / B = \delta\sin\theta/B$ identically, and $B_{\max} = 1 + \epsilon + \delta$.

\emph{Upper asymptotic:} Setting $h \equiv 0$ bounds the optimized functional from above: $\inf_h\langle\kappa_2(\xi_t)\delta_h^2\rangle_\psi \le \langle\kappa_2(\xi_t)\gamma^2\rangle_\psi$. Write $\xi_t^2 = a + b$ with $a := \frac{\epsilon(1+\cos(N\zeta))}{1+\epsilon+\delta} \le 2\epsilon$ and $b := \frac{\delta(1+\cos\theta)}{1+\epsilon+\delta} \le 2\delta$. By the mean value theorem, $0 \le \xi_t^3 - a^{3/2} \le \frac{3}{2}(a+b)^{1/2} b = O(\epsilon^{1/2}\delta)$. Using $\kappa_2(x) = \frac{1}{6}x^3 + O(x^5)$, $B = 1 + O(\epsilon)$, $\frac{1}{2\pi}\int_0^{2\pi}\sin^2\theta\,\dif\theta = \frac{1}{2}$, and $\frac{1}{2\pi}\int_{-\pi}^\pi |\cos(u/2)|^3\,\dif u = \frac{4}{3\pi}$ (identical for every $N \ge 1$), we obtain
\[
\inf_h\langle\kappa_2(\xi_t)\delta_h^2\rangle_\psi
\;\le\; \langle\kappa_2(\xi_t)\gamma^2\rangle_\psi
= \frac{1}{6}\cdot (2\epsilon)^{3/2}\cdot\frac{4}{3\pi}\cdot\frac{\delta^2}{2}\big(1 + O(\epsilon + \delta/\epsilon)\big)
= \frac{2\sqrt{2}}{9\pi}\,\delta^2\epsilon^{3/2}\big(1 + O(\epsilon + \delta/\epsilon)\big).
\]

\emph{Matching lower asymptotic:} Partition $\zeta \in [0, 2\pi)$ into $N$ cells $I_j := [\zeta_j - \pi/N, \zeta_j + \pi/N]$ centered at $\zeta_j := 2\pi j/N$ ($j = 0,\dots,N-1$). On every cell boundary $\zeta = \zeta_j \pm \pi/N$, $\cos(N\zeta) = -1$ and hence $B(\theta, \zeta_j \pm \pi/N) = 1 + \epsilon - \delta\cos\theta \ge 1 + \epsilon - \delta =: B_*$. Set $\lambda_* := B_*^{-1} = (1 + \epsilon - \delta)^{-1}$, and define on each cell $I_j$ the piecewise-smooth, even trial function
\[
w_+(\theta,\zeta,\xi) := s_j(\theta,\zeta)\,\big(\lambda - \lambda_*\big)_+,
\qquad s_j(\theta,\zeta) := \sin\big(\theta - \iota(\zeta - \zeta_j)\big),
\qquad \lambda = \frac{1-\xi^2}{B(\theta,\zeta)}.
\]
Because $\lambda \le B(\theta, \zeta_j\pm\pi/N)^{-1} \le \lambda_*$ on every cell boundary, $(\lambda - \lambda_*)_+$ vanishes identically on both sides of every interface $\zeta = \zeta_j \pm \pi/N$; hence $w_+$ is globally Lipschitz on $\mathbb{T}^2\times[-1,1]$ and belongs to $H^1(\mathbb{T}^2\times[-1,1]) \subset \mathrm{Dom}((\mathcal{L}^+)^{1/2})$. Inside each open cell, $V_\parallel\lambda = 0$ and $V_\parallel(\theta - \iota(\zeta - \zeta_j)) = 0$, so $V_{-+} w_+ = 0$ a.e.\ and integration by parts with zero interface jumps gives $w_+ \in \mathcal{K}_+$. Setting $\xi_*(\theta,\zeta) := \sqrt{(1 - \lambda_* B)_+}$, on $\{|\xi| \le \xi_*\}$ we have $(\lambda - \lambda_*)_+ = (\xi_*^2 - \xi^2)/B$ and $\partial_\xi(\lambda - \lambda_*)_+ = -2\xi/B$. Direct $\xi$-integration gives
\begin{align*}
\frac{1}{2}\int_{-\xi_*}^{\xi_*} (\lambda - \lambda_*)_+\,\frac{1+\xi^2}{2}\,\dif\xi &= \frac{\xi_*^3}{3 B}\left(1 + \frac{1}{5}\xi_*^2\right), \\
\frac{1}{2}\int_{-\xi_*}^{\xi_*} \frac{1}{2}(1-\xi^2)\big(\partial_\xi(\lambda - \lambda_*)_+\big)^2\,\dif\xi &= \frac{2\xi_*^3}{3 B^2}\left(1 - \frac{3}{5}\xi_*^2\right).
\end{align*}
Since $|\zeta - \zeta_j| \le \pi/N$, we have $s_j = \sin\theta + O(|\iota|/N)$, while $\xi_*^2 = \big(\frac{\epsilon(1+\cos(N\zeta)) - \delta(1-\cos\theta)}{1+\epsilon-\delta}\big)_+$ satisfies $|\xi_*^3 - (2\epsilon)^{3/2}|\cos(N\zeta/2)|^3| = O(\epsilon^{5/2} + \epsilon^{1/2}\delta)$ pointwise by the mean value theorem. Averaging over $\mathbb{T}^2$ gives
\begin{align*}
\langle\!\langle w_+, \sigma_1\rangle\!\rangle &= \frac{1}{2}\cdot\frac{1}{3}\cdot(2\epsilon)^{3/2}\cdot\frac{4}{3\pi}\,\delta\big(1 + O(\epsilon + \delta/\epsilon + |\iota|/N)\big) = \frac{4\sqrt{2}}{9\pi}\,\delta\epsilon^{3/2}\big(1 + o(1)\big), \\
\|(\mathcal{L}^+)^{1/2} w_+\|_{\mathcal{H}^+}^2 &= \frac{1}{2}\cdot\frac{2}{3}\cdot(2\epsilon)^{3/2}\cdot\frac{4}{3\pi}\big(1 + O(\epsilon + \delta/\epsilon + |\iota|/N)\big) = \frac{8\sqrt{2}}{9\pi}\,\epsilon^{3/2}\big(1 + o(1)\big).
\end{align*}
Therefore, by~\eqref{eq:D11_1nu_var} and~\eqref{eq:law3_ub},
\begin{align*}
\frac{2\sqrt{2}}{9\pi}\,\delta^2\epsilon^{3/2}\big(1 - o(1)\big)
&= \frac{\langle\!\langle w_+, \sigma_1\rangle\!\rangle^2}{\|(\mathcal{L}^+)^{1/2} w_+\|_{\mathcal{H}^+}^2}
\;\le\; \nu D_{11}^{(1/\nu)}(\nu)
\;\le\; \inf_{h}\langle\kappa_2(\xi_t)\delta_h^2\rangle_\psi \\
&\le\; \inf_{\tilde{c}\in\mathbb{R}}\left\langle\kappa_2(\xi_t)\big(\gamma + \tilde{c} B^{-2}\mathbf{b}\cdot\nabla B\big)^2\right\rangle_\psi
\;\le\; \frac{2\sqrt{2}}{9\pi}\,\delta^2\epsilon^{3/2}\big(1 + o(1)\big),
\end{align*}
proving~\eqref{eq:sharp_asymptotic} and constant-$1$ sharpness of both upper bounds simultaneously.

\textbf{Step 4 (Closed-form two-sided non-QS bounds (iii)).}
For any $\lambda_0 \in \mathbb{R}$, define $\tilde{X}_{\lambda_0} := (g_1^+ + \lambda_0 g_3^+,\, g_1^- - w_{\PS} + \lambda_0(g_3^- - \nu^{-1}\sigma_3)) \in \mathcal{V}_+ \times \mathrm{Dom}((\mathcal{L}^-)^{1/2})$. By Step~2 of the proof of Theorem~\ref{thm:law1},
\[
\inf_{\lambda_0\in\mathbb{R}} \mathcal{E}_\nu\big(\iota_\nu(\tilde{X}_{\lambda_0}), \iota_\nu(\tilde{X}_{\lambda_0})\big)
= D_{11}(\nu) - D_{11}^{\PS,\mathrm{fl}}(\nu) - \frac{D_{31}(\nu)^2}{D_{33}^{\Sp}(\nu) - D_{33}(\nu)},
\]
and by~\eqref{eq:dke_split_1}--\eqref{eq:dke_split_3}, $\tilde{X}_{\lambda_0} = (\tilde{X}_+, \tilde{X}_-)$ satisfies
\begin{equation}
\label{eq:Xtilde_sys}
\begin{aligned}
\nu\langle\!\langle C\tilde{X}_+, C u\rangle\!\rangle - \langle\!\langle (\mathcal{L}^-)^{1/2}\tilde{X}_-, T u\rangle\!\rangle &= \langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2}(R_{\lambda_0} P_2), C u\rangle\!\rangle \qquad (\forall\,u\in\mathcal{V}_+), \\
(\mathcal{L}^-)^{1/2}\tilde{X}_- &= -\nu^{-1} T\tilde{X}_+ - (\mathcal{L}^-)^{1/2} w_{\PS},
\end{aligned}
\end{equation}
where $R_{\lambda_0} = r_0 - \frac{\lambda_0}{\nu} r_1$.

\emph{Lower bound:} Testing~\eqref{eq:Xtilde_sys} with $u := P_2(\xi)\,r_\perp(\theta,\zeta) \in \mathcal{C}_+$ gives $\langle\!\langle R_{\lambda_0} P_2, u\rangle\!\rangle = \frac{1}{5}\|r_\perp\|_{L^2(\Sigma_\psi)}^2$ (independent of $\lambda_0$ since $\langle r_1, r_\perp\rangle_\psi = 0$). Applying Cauchy--Schwarz in $\mathcal{H}_{\ge 2}^+ \oplus \mathcal{H}^-$ to the left-hand side of~\eqref{eq:Xtilde_sys} gives
\[
\frac{1}{5}\|r_\perp\|_{L^2(\Sigma_\psi)}^2
\;\le\; \mathcal{E}_\nu\big(\iota_\nu(\tilde{X}_{\lambda_0}), \iota_\nu(\tilde{X}_{\lambda_0})\big)^{1/2}\Big(\nu\|C u\|_{\mathcal{H}^+}^2 + \nu^{-1}\|T u\|_{\mathcal{H}^-}^2\Big)^{1/2}.
\]
Using $V_{-+}(\alpha P_2) = (\frac{2}{5}\mathbf{b}\cdot\nabla\alpha - \frac{3}{5}\alpha\,\mathbf{b}\cdot\nabla\ln B)P_1 + \frac{3}{5B}\mathbf{b}\cdot\nabla(B\alpha)P_3$ together with $\mathcal{L}^- P_1 = P_1$, $\mathcal{L}^- P_3 = 6 P_3$, $\|P_1\|_{L^2}^2 = \frac{1}{3}$, $\|P_3\|_{L^2}^2 = \frac{1}{7}$ gives $\|T u\|_{\mathcal{H}^-}^2 = M_2(r_\perp)$ and $\|C u\|_{\mathcal{H}^+}^2 = \frac{3}{5}\|r_\perp\|_{L^2}^2$. Squaring and taking the infimum over $\lambda_0 \in \mathbb{R}$ yields the lower bound in~\eqref{eq:law3_rperp_lb}.

\emph{Matching high-$\nu$ upper bound:} Set $\lambda_0^* := \nu\langle r_0, r_1\rangle_\psi / \langle r_1, r_1\rangle_\psi$, so $R_{\lambda_0^*} = r_\perp$. Since $\iint_{\mathbb{T}^2} h_{\PS}\,\dif\theta\,\dif\zeta = Z\langle B^2 h_{\PS}\rangle_\psi = 0$, under $(\mathsf{H}_{\mathrm{Dioph}})$ the equation $(\iota\partial_\theta + \partial_\zeta)\phi_{\PS} = -2\nu C_B h_{\PS}$ admits a unique zero-mean solution $\phi_{\PS} \in C^\infty(\mathbb{T}^2)$, satisfying $V_{-+}(\phi_{\PS} P_0) = -\nu w_{\PS}$ (hence $T(\phi_{\PS} P_0) = -\nu(\mathcal{L}^-)^{1/2} w_{\PS}$ and $C(\phi_{\PS} P_0) = 0$). Setting $\hat{X}_+ := \tilde{X}_+ - \phi_{\PS} P_0 \in \mathcal{V}_+$ preserves $C\hat{X}_+ = C\tilde{X}_+$ and yields $(\mathcal{L}^-)^{1/2}\tilde{X}_- = -\nu^{-1} T\hat{X}_+$, so $\mathcal{E}_\nu(\iota_\nu(\tilde{X}_{\lambda_0^*}), \iota_\nu(\tilde{X}_{\lambda_0^*})) = \|\hat{X}_+\|_{\mathcal{V}_+,\nu}^2$, with $\langle \hat{X}_+, u\rangle_{\mathcal{V}_+,\nu} = \langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2}(r_\perp P_2), C u\rangle\!\rangle$ for all $u \in \mathcal{V}_+$. Testing at $u = \hat{X}_+$ gives
\[
\|\hat{X}_+\|_{\mathcal{V}_+,\nu}^2
\;\le\; \frac{1}{\sqrt{\nu}}\|(\mathcal{L}_{\ge 2}^+)^{-1/2}(r_\perp P_2)\|_{\mathcal{H}^+}\,\big(\sqrt{\nu}\|C\hat{X}_+\|_{\mathcal{H}^+}\big)
\;\le\; \frac{1}{\sqrt{15\nu}}\|r_\perp\|_{L^2(\Sigma_\psi)}\,\|\hat{X}_+\|_{\mathcal{V}_+,\nu},
\]
whence $\inf_{\lambda_0}\mathcal{E}_\nu(\iota_\nu(\tilde{X}_{\lambda_0}), \iota_\nu(\tilde{X}_{\lambda_0})) \le \|\hat{X}_+\|_{\mathcal{V}_+,\nu}^2 \le \frac{1}{15\nu}\|r_\perp\|_{L^2(\Sigma_\psi)}^2$, proving the upper bound in~\eqref{eq:law3_rperp_lb}. Finally, $r_\perp \equiv 0 \iff r_0 = c r_1 \iff \mathbf{B}\cdot\nabla(B^2 h_{\PS} + \frac{c}{2}B^2) \equiv 0 \iff$ exact two-term quasisymmetry (Step~5 of the proof of Theorem~\ref{thm:law1}).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:law4}}
\label{app:law4}

\begin{proof}
\textbf{Step 1 (Unconstrained graph variational principle on $\mathcal{V}_+$).}
From~\eqref{eq:dke_split_3}, $g_3^+(\nu) \in \mathcal{V}_+$ is the unique solution of the Euler--Lagrange equation
\begin{equation}
\label{eq:g3_graph_EL}
\langle\!\langle T g_3^+(\nu), T u\rangle\!\rangle + \nu^2\langle\!\langle C g_3^+(\nu), C u\rangle\!\rangle = \langle\!\langle \sigma_3, T u\rangle\!\rangle \qquad \forall\,u \in \mathcal{V}_+,
\end{equation}
and hence is the unique minimizer over the $\nu$-independent Hilbert space $\mathcal{V}_+$ of the strictly convex quadratic functional $\mathcal{J}_\nu(u) := \|\sigma_3 - T u\|_{\mathcal{H}^-}^2 + \nu^2\|C u\|_{\mathcal{H}^+}^2$. Evaluating at the minimizer using~\eqref{eq:g3_graph_EL} and~\eqref{eq:dke_split_3} yields $\mathcal{J}_\nu(g_3^+(\nu)) = \langle\!\langle \sigma_3, \sigma_3 - T g_3^+(\nu)\rangle\!\rangle = \nu\langle\!\langle \sigma_3, g_3^-(\nu)\rangle\!\rangle = \nu D_{33}(\nu)$, so
\begin{equation}
\label{eq:sig_primal}
\hat{\sigma}(\nu) = \frac{3}{\langle B^2\rangle_\psi}\min_{u \in \mathcal{V}_+}
\Big\{\|\sigma_3 - T u\|_{\mathcal{H}^-}^2 + \nu^2\|C u\|_{\mathcal{H}^+}^2\Big\}.
\end{equation}

\textbf{Step 2 (Analyticity, exact derivative, and strict monotonicity).}
Define the bounded self-adjoint operators $A_\nu \in \mathcal{B}(\mathcal{V}_+)$ by $\langle A_\nu u, v\rangle_{\mathcal{V}_+,1} := \langle\!\langle T u, T v\rangle\!\rangle + \nu^2\langle\!\langle C u, C v\rangle\!\rangle$. On every compact subinterval $[\nu_1, \nu_2] \subset (0,\infty)$, $A_\nu$ is uniformly coercive ($\min(1,\nu_1^2)I \le A_\nu \le \max(1,\nu_2^2)I$) and depends quadratically on $\nu$, so $\nu \mapsto g_3^+(\nu) = A_\nu^{-1} b$ (where $\langle b, u\rangle_{\mathcal{V}_+,1} = \langle\!\langle \sigma_3, T u\rangle\!\rangle$) is real-analytic on $(0,\infty)$. Differentiating $\mathcal{J}_\nu(g_3^+(\nu))$ and applying~\eqref{eq:g3_graph_EL} to $u = \dot{g}_3^+(\nu)$ eliminates the $\dot{g}_3^+$ terms identically and yields~\eqref{eq:dsig_dnu}:
\[
\frac{\dif\hat{\sigma}}{\dif\nu}(\nu) = \frac{3}{\langle B^2\rangle_\psi}\cdot 2\nu\|C g_3^+(\nu)\|_{\mathcal{H}^+}^2 = \frac{6\nu}{\langle B^2\rangle_\psi}\|C g_3^+(\nu)\|_{\mathcal{H}^+}^2 \ge 0.
\]
To test strictness, suppose $C g_3^+(\nu) = 0$. Pick $u_n \in \mathcal{C}_+$ with $C_0 u_n \to 0$ in $\mathcal{H}_{\ge 2}^+$ and $T_0 u_n \to T g_3^+$ in $\mathcal{H}^-$, so $u_{n,\ge 2} = (\mathcal{L}_{\ge 2}^+)^{-1/2} C_0 u_n \to 0$ in $\mathcal{H}_{\ge 2}^+$. For every smooth $\psi(\theta,\zeta)P_{2k+1}(\xi)$ ($k \ge 1$), $V_{-+}(f P_0) = P_1\mathbf{b}\cdot\nabla f \perp P_{2k+1}$ gives $\langle\!\langle T_0 u_n, (\mathcal{L}^-)^{1/2}(\psi P_{2k+1})\rangle\!\rangle = -\langle\!\langle u_{n,\ge 2}, V_{+-}(\psi P_{2k+1})\rangle\!\rangle \to 0$; hence $T g_3^+ = \xi q(\theta,\zeta)$ is purely $P_1(\xi)$ with $q \in L^2(\Sigma_\psi)$. Similarly, $\langle\!\langle T_0 u_n, \sigma_3\rangle\!\rangle = \langle\!\langle \xi\mathbf{b}\cdot\nabla u_{n,0}, \xi B\rangle\!\rangle - \langle\!\langle u_{n,\ge 2}, P_2(\mathbf{b}\cdot\nabla B)\rangle\!\rangle \to 0$, so $\langle B q\rangle_\psi = 0$. Thus $g_3^- = \nu^{-1}(\mathcal{L}^-)^{-1/2}(\sigma_3 - T g_3^+) = \nu^{-1}\xi(B - q)$. By~\eqref{eq:dke_split_3} with $C g_3^+ = 0$, $\langle\!\langle g_3^-, V_{-+} u\rangle\!\rangle = 0$ for all $u \in \mathcal{C}_+$, so $V_{+-} g_3^- = 0$. Testing with $\phi P_0$ gives $\mathbf{B}\cdot\nabla((B - q)/B) = 0 \implies q = (1 - c)B$; then $\langle B q\rangle_\psi = 0$ forces $c = 1$, $q \equiv 0$, $g_3^- = \nu^{-1}\xi B$, and $0 = V_{+-} g_3^- = \nu^{-1} P_2(\mathbf{b}\cdot\nabla B)$, forcing $B \equiv \mathrm{const}$.

\textbf{Step 3 (Exact limits $\nu \to 0^+, \infty$ and trapped-fraction sum rule).}
For $B \equiv \mathrm{const}$, $\hat{\sigma}(\nu) \equiv 1 = f_c$ and $f_t = 0$ trivially; assume $B \not\equiv \mathrm{const}$. For the high-$\nu$ limit, the two-sided enclosure~\eqref{eq:law4_enclosure} proved in Step 4 immediately implies $\lim_{\nu\to\infty}\hat{\sigma}(\nu) = 1$. For the low-$\nu$ limit, commuting the two infima in~\eqref{eq:sig_primal} gives
\begin{align*}
\lim_{\nu\to 0^+}\hat{\sigma}(\nu)
&= \inf_{\nu > 0}\hat{\sigma}(\nu)
= \frac{3}{\langle B^2\rangle_\psi}\inf_{u \in \mathcal{V}_+}\|\sigma_3 - T u\|_{\mathcal{H}^-}^2 \\
&= \frac{3}{\langle B^2\rangle_\psi}\,\|\Pi_{\overline{\ran(T)}^\perp}\sigma_3\|_{\mathcal{H}^-}^2
= \frac{3}{\langle B^2\rangle_\psi}\sup_{w \in \overline{\ran(T)}^\perp\setminus\{0\}}\frac{\langle\!\langle \sigma_3, w\rangle\!\rangle^2}{\|w\|_{\mathcal{H}^-}^2}.
\end{align*}
Setting $v := (\mathcal{L}^-)^{-1/2} w \in \mathrm{Dom}((\mathcal{L}^-)^{1/2})$ (a bijection from $\mathcal{H}^-$), we have $w \in \overline{\ran(T)}^\perp \iff \langle\!\langle v, V_{-+} u\rangle\!\rangle = 0\;\forall\,u\in\mathcal{C}_+ \iff v \in \mathrm{Dom}((\mathcal{L}^-)^{1/2}) \cap \ker(V_\parallel)$ (since $C^\infty$ is a core of $V_\parallel$ by Lemma~\ref{lem:wellposed}(a)). By Stone's theorem, $U_\parallel(t) v = v$ for all $t \in \mathbb{R}$. 

By Fubini's theorem and one-dimensional Sard's theorem along field lines, for Lebesgue-almost-every $(\theta,\zeta,\lambda)$ in the trapped domain $\Omega_{\mathrm{tr}} = \{\lambda > 1/B_{\max}, B < 1/\lambda\}$, $1/\lambda$ is a regular value of $s \mapsto B(x(s))$ on the bounded segment $W(\theta,\zeta,\lambda)$, so the trapped trajectory reaches its simple turning points in finite time and reverses $\operatorname{sgn}(\xi)$ while $v$ is odd in $\xi$; hence $v \equiv 0$ a.e.\ on the trapped domain $\lambda > 1/B_{\max}$. 

On the passing domain $\lambda \in (0, 1/B_{\max}]$, $\operatorname{sgn}(\xi)$ is conserved and the irrational flow is ergodic on $\mathbb{T}^2$, so $v(\theta,\zeta,\xi) = \operatorname{sgn}(\xi)F(\lambda)$ a.e. Since $v(\theta,\zeta,\cdot) \in H^1_{\mathrm{loc}}(-1,1)$ for a.e.\ $(\theta,\zeta)$ and vanishes on $\{|\xi| < \xi_t\}$ (a positive-measure set when $B \not\equiv \mathrm{const}$), $F$ is \emph{locally} absolutely continuous on $(0, 1/B_{\max}]$ with $F(1/B_{\max}) = 0$, and in $\lambda$-coordinates ($|\dif\xi| = \frac{B}{2\xi}\dif\lambda$, $\partial_\xi v = -\frac{2\xi}{B} F'(\lambda)$ for $\xi > 0$),
\[
\|w\|_{\mathcal{H}^-}^2 = \langle\!\langle v, \mathcal{L}^- v\rangle\!\rangle
= \int_0^{1/B_{\max}} \lambda\,\langle\sqrt{1-\lambda B}\rangle_\psi\,|F'(\lambda)|^2\,\dif\lambda < \infty.
\]
Set $\lambda_0 := (2 B_{\max})^{-1}$. For $\lambda \in (0, \lambda_0]$, $\langle\sqrt{1-\lambda B}\rangle_\psi \ge 2^{-1/2}$, so $M := \int_0^{\lambda_0} \lambda|F'(\lambda)|^2\,\dif\lambda \le \sqrt{2}\|w\|_{\mathcal{H}^-}^2 < \infty$, and weighted Cauchy--Schwarz on $[\lambda, \lambda_0]$ gives
\[
|F(\lambda) - F(\lambda_0)| \;\le\; \int_\lambda^{\lambda_0}|F'(t)|\,\dif t
\;\le\; M^{1/2}\left(\int_\lambda^{\lambda_0}\frac{\dif t}{t}\right)^{1/2}
= M^{1/2}\sqrt{\ln(\lambda_0/\lambda)}.
\]
Thus $|F(\lambda)| = O(1 + \sqrt{|\ln\lambda|})$ as $\lambda \to 0^+$, ensuring both $F \in L^1((0, 1/B_{\max}))$ and $\lim_{\delta\to 0^+}\delta F(\delta) = 0$, while Cauchy--Schwarz with $\int_0^{1/B_{\max}} \lambda\langle\sqrt{1-\lambda B}\rangle_\psi^{-1}\dif\lambda < \infty$ ensures $\lambda F'(\lambda) \in L^1((0, 1/B_{\max}))$. Integrating by parts on the compact interval $[\delta, 1/B_{\max}]$ using $F(1/B_{\max}) = 0$ gives $\int_\delta^{1/B_{\max}} F(\lambda)\,\dif\lambda = -\delta F(\delta) - \int_\delta^{1/B_{\max}}\lambda F'(\lambda)\,\dif\lambda$; letting $\delta \to 0^+$ yields rigorously
\[
\langle\!\langle \sigma_3, w\rangle\!\rangle = \langle\!\langle \sigma_3, v\rangle\!\rangle = \frac{\langle B^2\rangle_\psi}{2}\int_0^{1/B_{\max}} F(\lambda)\,\dif\lambda = -\frac{\langle B^2\rangle_\psi}{2}\int_0^{1/B_{\max}} \lambda\,F'(\lambda)\,\dif\lambda.
\]
Weighted Cauchy--Schwarz yields
\[
\frac{\langle\!\langle \sigma_3, w\rangle\!\rangle^2}{\|w\|_{\mathcal{H}^-}^2}
\;\le\; \frac{\langle B^2\rangle_\psi^2}{4}\int_0^{1/B_{\max}}\frac{\lambda\,\dif\lambda}{\langle\sqrt{1-\lambda B}\rangle_\psi},
\]
with exact equality attained by $F(\lambda) = -\int_\lambda^{1/B_{\max}} \frac{\dif\lambda'}{\langle\sqrt{1-\lambda' B}\rangle_\psi}$ (whose norm is finite since $\langle\sqrt{1-\lambda B}\rangle_\psi \ge \sqrt{1-\lambda B_{\max}}$). Multiplying by $\frac{3}{\langle B^2\rangle_\psi}$ gives $\lim_{\nu\to 0^+}\hat{\sigma}(\nu) = f_c$, and integrating~\eqref{eq:dsig_dnu} over $(0,\infty)$ yields the sum rule~\eqref{eq:ft_sum_rule}.

\textbf{Step 4 (Two-sided geometric enclosures (ii)).}
For the lower bound in~\eqref{eq:law4_enclosure}: $\hat{\sigma}(\nu) \ge f_c$ follows from monotonicity and Step 3. Moreover, for any $v \in \mathrm{Dom}((\mathcal{L}^-)^{1/2})$ with $V_{+-} v \in \mathcal{H}_{\ge 2}^+$ and any $u \in \mathcal{V}_+$, $\langle\!\langle (\mathcal{L}^-)^{1/2} v, T u\rangle\!\rangle = -\langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2} V_{+-} v, C u\rangle\!\rangle$ gives
\begin{align*}
\langle\!\langle \sigma_3, (\mathcal{L}^-)^{1/2} v\rangle\!\rangle^2
&= \Big(\langle\!\langle \sigma_3 - T u, (\mathcal{L}^-)^{1/2} v\rangle\!\rangle - \langle\!\langle (\mathcal{L}_{\ge 2}^+)^{-1/2} V_{+-} v, C u\rangle\!\rangle\Big)^2 \\
&\le \mathcal{J}_\nu(u)\Big(\|(\mathcal{L}^-)^{1/2} v\|^2 + \nu^{-2}\|(\mathcal{L}_{\ge 2}^+)^{-1/2} V_{+-} v\|^2\Big).
\end{align*}
Choosing $v = \sigma_3 = \xi B$ (with $V_{+-}\sigma_3 = P_2(\mathbf{b}\cdot\nabla B) \in \mathcal{H}_{\ge 2}^+$, $\|(\mathcal{L}_{\ge 2}^+)^{-1/2} V_{+-}\sigma_3\|^2 = \frac{1}{15}\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi$, and $\|\sigma_3\|^2 = \frac{1}{3}\langle B^2\rangle_\psi$) and $u = g_3^+(\nu)$ yields $\hat{\sigma}(\nu) \ge [1 + \langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi / (5\nu^2\langle B^2\rangle_\psi)]^{-1}$.

For the upper bound in~\eqref{eq:law4_enclosure}: evaluate the minimum~\eqref{eq:sig_primal} along the one-parameter trial line $u = \alpha\,w$ with $w := P_2(\xi)(\mathbf{b}\cdot\nabla B) \in \mathcal{C}_+$ and $\alpha \in \mathbb{R}$. Since $\|C w\|^2 = \frac{3}{5}\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi$, $\|T w\|^2 = M_2(\mathbf{b}\cdot\nabla B)$, and $\langle\!\langle \sigma_3, T w\rangle\!\rangle = -\langle\!\langle V_{+-}\sigma_3, w\rangle\!\rangle = -\frac{1}{5}\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi$, minimizing $\mathcal{J}_\nu(\alpha w)$ over $\alpha \in \mathbb{R}$ gives
\[
\hat{\sigma}(\nu) \;\le\; \frac{3}{\langle B^2\rangle_\psi}\left(\frac{\langle B^2\rangle_\psi}{3} - \frac{\langle\!\langle \sigma_3, T w\rangle\!\rangle^2}{\|T w\|^2 + \nu^2\|C w\|^2}\right)
= 1 - \frac{\dfrac{\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi}{5\nu^2\langle B^2\rangle_\psi}}{1 + \dfrac{5\,M_2(\mathbf{b}\cdot\nabla B)}{3\nu^2\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi}}.
\]
Matching through $O(\nu^{-2})$ as $\nu\to\infty$ follows immediately by expanding both rational bounds in $\nu^{-2}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:law5}}
\label{app:law5}

\begin{proof}
\textbf{Step 1 (Onsager--Casimir and stellarator symmetry).}
Applying $J$ to $(V_{\mathrm{tot}}(-E_r) + \nu\mathcal{L})g_1(-E_r) = \sigma_1$ and using~\eqref{eq:JVtotJ} (with $-E_r$ in place of $E_r$, giving $J V_{\mathrm{tot}}(-E_r) J = V_{\mathrm{tot}}(+E_r)^*$), $J\mathcal{L}J = \mathcal{L}$, $J\sigma_1 = +\sigma_1$, and $J\sigma_3 = -\sigma_3$, we obtain $(V_{\mathrm{tot}}(+E_r) + \nu\mathcal{L})^* J g_1(-E_r) = \sigma_1$. Cross-testing with $g_3(E_r)$ yields
\begin{align*}
D_{13}(E_r) &= \langle\!\langle \sigma_1, g_3(E_r) \rangle\!\rangle
= \langle\!\langle (V_{\mathrm{tot}}(+E_r) + \nu\mathcal{L})^* J g_1(-E_r), g_3(E_r) \rangle\!\rangle \\
&= \langle\!\langle J g_1(-E_r),\, (V_{\mathrm{tot}}(+E_r) + \nu\mathcal{L}) g_3(E_r) \rangle\!\rangle \\
&= \langle\!\langle J g_1(-E_r), \sigma_3 \rangle\!\rangle
= -\langle\!\langle g_1(-E_r), \sigma_3 \rangle\!\rangle = -D_{31}(-E_r).
\end{align*}
If $B(-\theta,-\zeta) = B(\theta,\zeta)$, let $(Sf)(\theta,\zeta,\xi) := f(-\theta,-\zeta,-\xi)$; then $S V_\parallel S = +V_\parallel$, $S V_E(E_r) S = V_E(-E_r)$, $S\mathcal{L} S = \mathcal{L}$, $S\sigma_1 = -\sigma_1$, and $S\sigma_3 = -\sigma_3$. Hence $-S g_1(E_r)$ solves $(V_{\mathrm{tot}}(-E_r) + \nu\mathcal{L})\allowbreak(-S g_1(E_r)) = \sigma_1$, so $g_1(-E_r) = -S g_1(E_r)$ modulo $\ker(V_{\mathrm{tot}}(-E_r) + \nu\mathcal{L}) \allowbreak \subseteq \ker(\mathcal{L}) = \mathcal{H}_0^+$, which is strictly orthogonal to $\sigma_3 \in \mathcal{H}^-$. Therefore $D_{31}(-E_r) = \langle\!\langle \sigma_3, -S g_1(E_r)\rangle\!\rangle = \langle\!\langle \sigma_3, g_1(E_r)\rangle\!\rangle = D_{31}(E_r)$.

\textbf{Step 2 (Exact $3\times 3$ Gram matrix and orthogonalization).}
Consider the three vectors $(g_1, g_3, g_{\Sp})$ in $\dot{\mathcal{H}}_\nu$ where $g_{\Sp} := \nu^{-1}\sigma_3$. Using skew-adjointness of $V_{\mathrm{tot}}(E_r)$ and $\mathcal{L}\sigma_3 = \sigma_3$, compute all six $\mathcal{E}_\nu$-inner products:
\begin{align*}
\mathcal{E}_\nu(g_1, g_1) &= \langle\!\langle g_1, (V_{\mathrm{tot}} + \nu\mathcal{L})g_1\rangle\!\rangle = D_{11}(E_r), &
\mathcal{E}_\nu(g_3, g_3) &= D_{33}(E_r), \\
\mathcal{E}_\nu(g_{\Sp}, g_{\Sp}) &= \nu^{-1}\langle\!\langle \sigma_3, \sigma_3\rangle\!\rangle = D_{33}^{\Sp}, &
\mathcal{E}_\nu(g_1, g_{\Sp}) &= \langle\!\langle g_1, \sigma_3\rangle\!\rangle = D_{31}(E_r), \\
\mathcal{E}_\nu(g_3, g_{\Sp}) &= \langle\!\langle g_3, \sigma_3\rangle\!\rangle = D_{33}(E_r), &
\mathcal{E}_\nu(g_1, g_3) &= \frac{D_{31}(E_r) + D_{13}(E_r)}{2} = D_{31}^{\mathrm{sym}}(E_r).
\end{align*}
Set $h := g_{\Sp} - g_3$. Then $\mathcal{E}_\nu(g_3, h) = D_{33} - D_{33} = 0$, $\mathcal{E}_\nu(h, h) = D_{33}^{\Sp} - D_{33}(E_r) \ge 0$, and $\mathcal{E}_\nu(g_1, h) = D_{31} - D_{31}^{\mathrm{sym}} = D_{31}^{\mathrm{anti}}(E_r)$. Non-negativity of the $3\times 3$ Gram determinant gives~\eqref{eq:law5_mult}, and Bessel's inequality onto the orthogonal pair $\{g_3, h\}$ gives~\eqref{eq:law5_bessel}. Applying Cauchy--Schwarz directly to $D_{31}(E_r) = \mathcal{E}_\nu(g_1, g_{\Sp})$ yields $|D_{31}(E_r)| \le \sqrt{\mathcal{E}_\nu(g_{\Sp}, g_{\Sp})\,\mathcal{E}_\nu(g_1, g_1)} = \sqrt{D_{33}^{\Sp}\,D_{11}(E_r)}$ unconditionally (including when $D_{33}^{\Sp} = D_{33}$). 

In the multi-species setting of~(iv), for any $\mathbf{c}\in\mathbb{R}^m$ the dissipation norm is $\mathcal{E}(\mathbf{g}_{\mathbf{c}}, \mathbf{g}_{\mathbf{c}}) = \mathbf{c}^\top \mathbf{L}_{\rad}(E_r) \mathbf{c} = \mathbf{c}^\top \mathbf{L}_{\rad}^{\mathrm{sym}}(E_r) \mathbf{c}$ (since $\mathbf{L}_{\rad}(E_r) = \mathbf{L}_{\rad}(-E_r)^\top$ is generally non-symmetric at $E_r \neq 0$), while $\mathcal{E}(\mathbf{g}_{\mathbf{c}}, \mathbf{g}_E) = \mathbf{c}^\top \mathbf{L}_{\mathrm{sym}}(E_r)$ and $\mathcal{E}(\mathbf{g}_{\mathbf{c}}, \mathbf{g}_{\Sp} - \mathbf{g}_E) = \mathbf{c}^\top \mathbf{L}_{\mathrm{anti}}(E_r)$; the identical $3\times 3$ Gram determinant on $(\mathbf{g}_{\mathbf{c}}, \mathbf{g}_E, \mathbf{g}_{\Sp})$ yields~\eqref{eq:law5_ms_mult} and~\eqref{eq:law5_ms}.

\textbf{Step 3 (Finite-$E_r$ conductivity lower bound and monoenergetic/multi-species strictness).}
For any $u \in \mathrm{Dom}(V_{\mathrm{tot}}) \cap \mathrm{Dom}(\mathcal{L}^{1/2})$ with $V_{\mathrm{tot}} u \in \ran(\mathcal{L})$, testing $(V_{\mathrm{tot}} + \nu\mathcal{L})g_3 = \sigma_3$ against $u$ and using skew-adjointness of $V_{\mathrm{tot}}$ (so $\langle\!\langle u, V_{\mathrm{tot}} u\rangle\!\rangle = 0$) gives
\begin{align*}
\langle\!\langle \sigma_3, u \rangle\!\rangle
&= \nu\langle\!\langle \mathcal{L}^{1/2} g_3,\, \mathcal{L}^{1/2} u\rangle\!\rangle - \langle\!\langle g_3,\, V_{\mathrm{tot}} u \rangle\!\rangle
= \big\langle\!\big\langle (\nu\mathcal{L})^{1/2} g_3,\; (\nu\mathcal{L})^{1/2} u - (\nu\mathcal{L})^{-1/2} V_{\mathrm{tot}} u \big\rangle\!\big\rangle \\
&\le D_{33}(E_r)^{1/2}\Big(\nu\|\mathcal{L}^{1/2} u\|_{\mathcal{H}}^2 - 2\langle\!\langle u, V_{\mathrm{tot}} u\rangle\!\rangle + \nu^{-1}\langle\!\langle V_{\mathrm{tot}} u, \mathcal{L}^{-1} V_{\mathrm{tot}} u\rangle\!\rangle\Big)^{1/2} \\
&= D_{33}(E_r)^{1/2}\Big(\nu\|\mathcal{L}^{1/2} u\|_{\mathcal{H}}^2 + \nu^{-1}\langle\!\langle V_{\mathrm{tot}} u, \mathcal{L}^{-1} V_{\mathrm{tot}} u\rangle\!\rangle\Big)^{1/2}.
\end{align*}
Take $u = \sigma_3 = \xi B$: then $V_{\mathrm{tot}}\sigma_3 = P_2(\xi)(\mathbf{b}\cdot\nabla B) + P_1(\xi)(V_E B) \in \ran(\mathcal{L})$ (mutually orthogonal $P_1, P_2$ modes). Thus $\langle\!\langle V_{\mathrm{tot}}\sigma_3, \mathcal{L}^{-1} V_{\mathrm{tot}}\sigma_3\rangle\!\rangle = \frac{1}{15}\langle(\mathbf{b}\cdot\nabla B)^2\rangle_\psi + \frac{1}{3}\langle(V_E B)^2\rangle_\psi$, while $\langle\!\langle \sigma_3, \mathcal{L}\sigma_3\rangle\!\rangle = \langle\!\langle \sigma_3, \sigma_3\rangle\!\rangle = \frac{1}{3}\langle B^2\rangle_\psi$. Squaring and dividing by $D_{33}^{\Sp} = \frac{\langle B^2\rangle_\psi}{3\nu}$ yields~\eqref{eq:law5_cond_lb}. 

In particular, $D_{33}(E_r) > 0$ unconditionally for smooth $B > 0$. Moreover, $D_{33}^{\Sp} - D_{33}(E_r) = \mathcal{E}_\nu(h, h) = 0$ iff $h = g_{\Sp} - g_3 \in \ker(\mathcal{L})$, i.e.\ $g_3 = \nu^{-1}\sigma_3 + \phi(\theta,\zeta)P_0(\xi)$. Substituting into $(V_{\mathrm{tot}} + \nu\mathcal{L})g_3 = \sigma_3$ gives $\nu^{-1} P_2(\xi)(\mathbf{b}\cdot\nabla B) + P_1(\xi)(\nu^{-1}V_E B + \mathbf{b}\cdot\nabla\phi) + P_0(\xi)(V_E\phi) = 0$; projecting onto $P_2(\xi)$ forces $\mathbf{b}\cdot\nabla B \equiv 0$, which under irrational $\iota$ implies $B \equiv \mathrm{const}$ (conversely, if $B \equiv \mathrm{const}$, then $g_3 = \nu^{-1}\sigma_3$ gives $D_{33}(E_r) = D_{33}^{\Sp}$). In any skew-adjoint Galerkin discretization containing $\sigma_3$ with $\mathcal{L}_h\sigma_3 = \sigma_3$, the same equation gives $D_{33}(E_r) = D_{33}^{\Sp} \iff \Pi_h(V_{\mathrm{tot}}(\nu^{-1}\sigma_3 + k_h)) = 0$ for some $k_h \in \ker(\mathcal{L}_h)$, i.e.\ $\Pi_h(V_{\mathrm{tot}}\sigma_3) \in \Pi_h(V_{\mathrm{tot}}(\ker\mathcal{L}_h))$.

Finally, we prove both strict endpoints $0 < \sigma_{\nc}(E_r) < \sigma_{\Sp}$ in the multi-species continuum setting of~(iv). First, suppose $\sigma_{\nc}(E_r) = \mathcal{E}(\mathbf{g}_E, \mathbf{g}_E) = 0$. Then $\mathbf{g}_E \in \ker(\mathcal{K})$, so $\mathbf{g}_E = \sum_{b=1}^S \phi_b(\theta,\zeta)\mathbf{n}_b + \phi_E(\theta,\zeta)\mathbf{e}_{\mathrm{tot}} + \beta(\theta,\zeta)\mathbf{p}_\parallel$ and $V_{\mathrm{tot}}\mathbf{g}_E = \mathbf{s}_E$. For each species $a \in \{1,\dots,S\}$, test $V_{\mathrm{tot}}\mathbf{g}_E = \mathbf{s}_E$ against the smooth odd vector $\mathbf{u}^{(a)}$ with $b$-component $\delta_{ab}\frac{m_a}{n_a T} v_\parallel B f_{Ma}$. Because $V_\parallel\mathbf{u}^{(a)}$ is purely $P_2(\xi)$ (strictly orthogonal to $\ker(\mathcal{K}) \subset \mathcal{H}_0^+ \oplus \mathcal{H}_1^-$) and $V_E\mathbf{u}^{(a)}$ is purely $P_1(\xi)$ (picking up only $\beta\mathbf{p}_\parallel$), skew-adjointness of $V_{\mathrm{tot}}$ yields
\[
\frac{q_a}{T}\langle B^2\rangle_\psi = \langle\!\langle \mathbf{u}^{(a)}, \mathbf{s}_E\rangle\!\rangle_{\mathrm{MS}}
= -\langle\!\langle V_{\mathrm{tot}}\mathbf{u}^{(a)}, \mathbf{g}_E\rangle\!\rangle_{\mathrm{MS}}
= -m_a\,\langle (V_E B)\,\beta\rangle_\psi \qquad \forall\,a = 1,\dots,S.
\]
Dividing by $m_a > 0$ gives $\frac{q_a}{m_a}\frac{\langle B^2\rangle_\psi}{T} = -\langle (V_E B)\,\beta\rangle_\psi$ independent of $a$, contradicting quasineutrality $\sum_a q_a n_a = 0$ ($n_a > 0, q_a \neq 0$, which requires both positive and negative $q_a/m_a$). Hence $\sigma_{\nc}(E_r) > 0$ unconditionally. 

Second, suppose $\sigma_{\Sp} - \sigma_{\nc}(E_r) = \mathcal{E}(\mathbf{g}_{\Sp} - \mathbf{g}_E, \mathbf{g}_{\Sp} - \mathbf{g}_E) = 0$. Then $\mathbf{g}_E = \mathbf{g}_{\Sp} + \mathbf{k}$ with $\mathbf{k} \in \ker(\mathcal{K})$, so $V_{\mathrm{tot}}(\mathbf{g}_{\Sp} + \mathbf{k}) = 0$. Because $V_E$ preserves Legendre degree and $V_\parallel$ maps $P_0 \to P_1$, the $P_2(\xi)$ projection of $V_{\mathrm{tot}}(\mathbf{g}_{\Sp} + \mathbf{k}) = 0$ receives contributions only from $V_\parallel\mathbf{g}_{\Sp}$ (whose $P_2$ profile is $v\tilde{\boldsymbol{\psi}}_{\Sp}(v)\,\mathbf{b}\cdot\nabla B$) and from $V_\parallel(\beta\mathbf{p}_\parallel)$ (whose $P_2$ profile is proportional to $v^2 m_a f_{Ma}$, i.e.\ $\mathbf{e}_{\mathrm{tot}}$). Since $\mathcal{K}^-\mathbf{g}_{\Sp} = \mathbf{s}_E \not\equiv 0$ while $\mathcal{K}^-\mathbf{p}_\parallel = 0$, the velocity profiles $v\tilde{\boldsymbol{\psi}}_{\Sp}(v)$ and $v^2 m_a f_{Ma}$ are linearly independent; testing $V_{\mathrm{tot}}(\mathbf{g}_{\Sp} + \mathbf{k}) = 0$ against $\psi(\theta,\zeta)P_2(\xi)\boldsymbol{\eta}(v)$ with $\boldsymbol{\eta}(v)$ orthogonal to $v^2 m_a f_{Ma}$ and non-orthogonal to $v\tilde{\boldsymbol{\psi}}_{\Sp}(v)$ forces $\mathbf{b}\cdot\nabla B \equiv 0$, i.e.\ $B \equiv \mathrm{const}$ under irrational $\iota$. Conversely, if $B \equiv \mathrm{const}$, then $V_{\mathrm{tot}}\mathbf{g}_{\Sp} = 0$, giving $\mathbf{g}_E = \mathbf{g}_{\Sp}$ and $\sigma_{\nc}(E_r) = \sigma_{\Sp}$.
\end{proof}

\end{document}